\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{tikz,booktabs,enumitem,fancyhdr}\usepackage{float}
\usepackage[colorlinks=true,linkcolor=teal!55!black,citecolor=teal!55!black,urlcolor=teal!55!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Towards a conformal field theory of critical percolation. V. Planar states and conformal reconstruction},pdfauthor={Alberto Gandolfi},pdfsubject={Planar construction and protected stress products. December 19, 2026}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}

\newcommand{\E}{E^\circ}\newcommand{\C}{C_\circ}\newcommand{\bL}{\bar L}
\newcommand{\N}{\mathbb N_0}\newcommand{\Real}{\operatorname{Re}}
\newcommand{\norm}[1]{\left\|#1\right\|}\newcommand{\id}{\mathbf1}
\newcommand{\Prob}{\mathbb P}\newcommand{\Ex}{\mathbb E}
\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{2mm}
{\Large Towards a conformal field theory\\[3pt] of critical percolation. V.\par}
\vspace{6mm}
{\LARGE\bfseries Planar states and conformal\\[4pt] reconstruction\par}
\vspace{7mm}
{\large Alberto Gandolfi$^{1,2}$\par}
\vspace{5mm}
{\small $^1$Division of Science, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, United Arab Emirates.\\[4pt]
$^2$NYUAD Center for Interdisciplinary Data Science \& AI (CIDSAI),\\
NYUAD Research Institute, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, UAE.\\[5pt]
Email: \href{mailto:ag189@nyu.edu}{ag189@nyu.edu}\par}
\vspace{6mm}
{\small December 19, 2026\par}
\vspace{4mm}
\begin{minipage}{0.92\textwidth}
\small
\begin{center}\textbf{Abstract}\end{center}

We complete here the construction of a conformal field theory for critical percolation in the plane. In Papers~I--IV we obtained local fields by studying connections in critical site percolation on the triangular lattice. Here we ask, conversely, whether local fields suffice to describe how percolation inside a disk affects connections between sites outside it.

We associate to the disk a state which records what can be observed from the exterior and we prove that every such state can be approximated by finite linear combinations of products of the density field. We then show that local fields inserted at the center of the disk suffice for the same approximation. In both cases the approximation is uniform over exterior observations bounded by one.

The two components of the stress tensor give commuting Virasoro actions at central charge zero. We construct their logarithmic partners and derive the value $-5$ of the bulk logarithmic stress coupling. We prove that the joint correlations of the local fields are independent of the order in which we join the disks surrounding the insertions. This consistency, together with the completeness of the local fields, concludes the construction in the plane.

The next natural step is to solve the theory by explicitly determining its full spectrum and operator product coefficients. As first steps towards this goal, we computed the four-point function with two energy and two density insertions in Paper~II, and here we determine the coefficient of the logarithm in the four-density correlation.
\par\smallskip
{\bf Status of this version.} This is a preliminary preprint. The detailed verification of the mathematical arguments and their dependencies is ongoing and is not yet complete. The manuscript is being made public to make the arguments available for scrutiny and discussion while this verification continues. Its mathematical claims should therefore be regarded as provisional.
\end{minipage}
\vfill
\begin{minipage}{\textwidth}\small
\end{minipage}
\end{titlepage}
\pagenumbering{roman}
\hypersetup{pageanchor=true}
\begingroup\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.8em}}
\renewcommand*\l@part[2]{\addvspace{5pt}\noindent\textbf{#1}\par\nobreak}
\makeatother
\tableofcontents
\endgroup
\clearpage\pagenumbering{arabic}
\section{Introduction}

In Papers~I--IV~\cite{I,II,III,IV} we constructed several local fields
of critical site percolation on the triangular lattice and studied
their joint correlations. Here we complete the construction of a
conformal field theory in the plane by showing that local fields at
the center of a disk suffice to reproduce, to arbitrary accuracy,
the effect of its interior on exterior observations.

In Paper~II, for instance, we obtained the energy field $\E$ from the
leading change in a connection probability due to a shrinking circular
obstacle. Here we keep the radius fixed. A single finite linear combination
of fields at the center approximates the effect of the obstacle uniformly
over observations bounded by one outside a larger concentric circle. The
same holds for all the preparations of Definition~\ref{def:space}, including
conditioning on a crossing (Corollary~\ref{cor:cyl}).

\medskip
\noindent\textbf{States and local fields.}
Given the exterior configuration, the occupations on the circle and
the connections inside the disk determine which exterior sites are
connected. In Camia's construction of the density field
$\Phi$~\cite{Camia}, each open cluster carries an independent fair
sign. Since an odd power of this sign has mean zero, we also record
the parity of the number of marks in each cluster reaching the circle.

We identify two preparations of the disk if they agree on all finite
exterior observations in the scaling limit. The supremum of the
discrepancies over observations bounded in absolute value by one gives
the norm of the difference of the two states
(Proposition~\ref{prop:norm}). Completing the linear span of these states in
this norm gives the space $X$.

Finite products of $\Phi$ at distinct points in the disk have dense
linear span in $X$ (Theorem~\ref{th:gen}). The same holds for the
local fields at the center (Theorem~\ref{th:complete}). These fields
correspond to generalized eigenvectors of the generator of dilations
(Proposition~\ref{prop:puncture}). On passing from radius $r$ to
radius $R>r$, a field of dimension $\Delta$ contributes a factor
$(r/R)^\Delta$, accompanied, for logarithmic fields, by powers of
$\log(R/r)$. The proof of completeness uses estimates on the probabilities that
distinct clusters crossing the annulus join prescribed arcs of the
two circles in a given cyclic order (Section~\ref{sec:phase}).

\medskip
\noindent\textbf{Correlations and conformal covariance.}
We join the states of disjoint disks by sampling critical percolation
between them and a surrounding circle. This operation, called
\emph{sewing}, is bounded and associative. In particular, in the
four-density correlation at $0,z,1,\infty$, a cut enclosing $0,z$
and a cut enclosing $z,1$ give the same result.

The contour integrals of the two components $T,\bar T$ of the stress
tensor of Paper~I give commuting Virasoro actions at central charge
zero on a common dense domain (Theorem~\ref{th:vir}). In Paper~III
we constructed the logarithmic partner $L_\ell$ of $\E$. Here the
component of dimension two and spin two in the product of $\E$ and
$L_\ell$ gives the logarithmic partner $t$ of $T$. We thus derive
the value $b=-5$ of the bulk logarithmic stress coupling found by
Vasseur, Gainutdinov, Jacobsen and Saleur~\cite{Vasseur}
(Proposition~\ref{prop:stress}).

We obtain the operator product expansion to any finite order as the
insertion points approach one another. For $\E(z)\Phi(0)$ we also
prove convergence in order of increasing scaling dimension at
sufficiently small fixed separation (Theorem~\ref{th:mixed}).
For two densities, convergence in this order remains open.

\medskip
\noindent\textbf{From the construction to the solution.}
The local fields span a dense subspace of $X$ and sewing defines
their joint correlations consistently. This completes the construction
in the plane (Theorem~\ref{th:main}).
To solve the theory it remains to determine the full spectrum and the
operator product coefficients. In Paper~II we computed
$\langle\E(z)\E(w)\Phi(u)\Phi(v)\rangle$. Here we determine the
logarithmic coefficient $C_{\log}=\kappa C_\circ$ in the four-density
correlation (Corollary~\ref{cor:kappa-circle}). A first open problem
is to evaluate the three-point constant $C_{LLL}$ of the logarithmic field $L_\ell$.

\section{Related work}
Smirnov proved conformal invariance of crossing probabilities for critical site percolation on the triangular lattice \cite{Smirnov}. Camia introduced the cluster-sign density field and studied its conformal covariance \cite{Camia}. Camia and Feng studied operator-product asymptotics and logarithmic terms in critical percolation connectivities \cite{CF}. For the density correlations used here, Paper I sums the exact marked partitions whose blocks all have even size \cite[Theorem 10.1 and Lemma 11.1]{I}. For two obstacles the signed difference includes both successive bottlenecks and alternative connections, as \cite[Theorem~4.8 and Section~10.6]{II} explains in its comparison with \cite[Theorem~1.4]{CFEnergy}. For a single root the round one-arm ratio is \cite[(2.1)]{Camia}, with our normalization in \cite[(10.2) and (11.3)]{I}. We use the closed-disk normalization of the thermal field. Paper III determines the finite logarithmic part of a density pair by observing how its two marked clusters survive and merge across an annulus \cite[Sections 5--6]{III}.

Aizenman's bounds on the number of spanning clusters control how many distinct connections can cross an annulus \cite{Aiz}. A site is pivotal for a crossing if switching its color changes whether the crossing occurs. Garban, Pete and Schramm related this event to four disjoint paths of alternating colors, called arms, and constructed the near-critical process \cite{GPSF,GPSN}. Sections~\ref{sec:collars} and \ref{sec:thermal} use these ideas to control the whole boundary record of a local perturbation. For the annular matching problem in Section~\ref{sec:phase}, the stopped disk exploration uses Karrila's passage from local to global multiple SLE as in Paper I. Here SLE denotes Schramm--Loewner evolution, and multiple SLE describes a collection of interfaces with prescribed endpoint data \cite[Sections 3--6]{Karrila}\cite[Section 7]{I}. Zhan's annular Loewner equation gives the boundary velocities in the annular coordinate \cite[Section 2]{Zhan}.

Vasseur, Gainutdinov, Jacobsen and Saleur identified the value \(b=-5\) for the bulk logarithmic stress coupling in percolation \cite{Vasseur}. We use the scalar collision and the fixed-order Ward estimates of \cite[Sections 5, 9--10]{IV} to derive that value from a specified projection of the physical pair. The Potts four-spin amplitude studied by He, Jacobsen and Saleur \cite{HJS} and expressed in gamma functions by He \cite[(3.13)]{He} gives an independent comparison for the scalar normalization in Corollary~\ref{cor:kappa-circle}. Pappadopulo, Rychkov, Espin and Rattazzi proved convergence of the radial operator product expansion in unitary theories using positivity of the state inner product \cite{PRER}. In the boundary space studied here the norm measures variation and the generator can have Jordan blocks. For the energy--density product a differential equation supplies control on the order of the expansion.

\section{Summary of results}

We first recover states from exterior observations, then describe the local fields that prepare them and the products for which summation in dimension order is justified.

\subsection*{What the exterior can observe}

We use \(\Phi\) for the signed density mark normalized in Definition~\ref{def:space}, \(\E\) for the rescaled response to closing a small disk \cite[Theorem 4.3]{II}, and \(T,\bar T\) for the two angular coefficients of a small elliptical obstacle \cite[Theorem 9.1]{I}. An open cluster can touch the circle in several places. If we join two contacts outside, the result depends on whether they were already connected inside. The parity matters because each cluster has an independent fair sign. If the cluster closes with an odd number of marks, averaging its sign gives zero. For \(n\) open contacts on the circle, let \(v\) be the vector of weights of their partitions with a parity assigned to each block. In the matrix \(G_n\) of Section~\ref{sec:states}, a column specifies such an interior record and a row specifies how to join the contacts outside the circle and which parities to assign to the exterior blocks. The entry is one if every resulting cluster has even parity, and zero otherwise. Proposition~\ref{prop:gram} says that the responses \(c(v)=G_n v\) determine \(v\) uniquely, with \(\|G_n^{-1}\|_1\le 16n^{3n}\) for \(n\ge1\).

We use total variation for vectors of weights and its induced norm for matrices. The continuum state \(x\) on a circle belongs to the space \(X\) of Definition~\ref{def:space}. Write \(Q_Ux\) for the weights recorded by a finite exterior observation \(U\), and \(P_sx\) for the state obtained by shrinking the interior by \(e^{-s}\) and filling the intervening annulus. For the geometric preparations of Definition~\ref{def:space}, Theorem~\ref{th:core} gives the scaling limit of the finite records obtained by exploring the surrounding annulus while keeping a positive distance from the preparation. Proposition~\ref{prop:norm} and Theorem~\ref{th:nuclear} give
\[
 \|x\|_*=\sup_U\|Q_Ux\|_1,\qquad
 P_{s+t}=P_sP_t,\qquad \|P_s\|\le1,\qquad
 \lim_{s\downarrow0}\|P_sx-x\|_*=0 .
\]
For every \(s>0\), \(P_s\) is nuclear. Thus it is a sum of rank-one maps \(x\mapsto f_i(x)y_i\) with \(\sum_i\|f_i\|\,\|y_i\|_*<\infty\). The reason a positive-width annulus has this effect is that the number of clusters crossing it has a Gaussian upper tail (Lemma~\ref{lem:gaussian}). If we join several separated disks, the norm of the resulting state is at most the product of the input norms, and we obtain the same state in every order of joining. In particular, a bound in \(\|\cdot\|_*\) controls the error after we put the disk back into a larger correlation.

\subsection*{Preparing states with densities}

Can we prepare a state in which two boundary arcs are joined if all we can do is place density marks inside the disk? We may take linear combinations of the states prepared this way. Theorem~\ref{th:gen} shows that these approximate every planar state in boundary norm. Write \([\Phi(z_1)\cdots\Phi(z_n)]\) for the state of \(n\) distinct density insertions inside the unit disk, and take the empty product to be the vacuum \(\id\). The proof uses the boundary comparison of Proposition~\ref{prop:force}, the single-root normalization and the density-pair estimate~\eqref{eq:pair}. It gives
\[
 X=\overline{\operatorname{span}}\,\bigl\{[\Phi(z_1)\cdots\Phi(z_n)]:
 n\ge0,\ |z_i|<1,\ z_i\ne z_j\ \text{for }i\ne j\bigr\}.
\]

To prepare a connection, we increase the occupation probability along a region joining the chosen arcs and decrease it on either side. A mark in a small critical disk can then attach to the chosen cluster. The estimate behind this construction controls the response of the whole boundary record when several sites are biased at once. For a set \(S\) of \(k\ge1\) distinct sites in a fixed bulk region on a lattice of mesh \(a\), let \(V_a(S)\) be the expected vector of boundary records weighted by \(\prod_{v\in S}(2\omega(v)-1)\), where \(\omega(v)\) is one for an open site and zero otherwise. Fix \(0<R<1\) below the distance from this region to both the observed frontier and the physical boundary. Let \(\alpha_4^a(u,R)\) be the probability of four alternating open and closed paths from radius \(u\) to \(R\). If \(\mathcal T\) is a Euclidean minimum spanning tree on \(S\), with edge lengths \(\ell_e\), Theorem~\ref{th:tree} gives
\[
 \|V_a(S)\|_1\le C^k\alpha_4^a(a,R)^k
 \prod_{\substack{e\in\mathcal T\\ \ell_e<R}}\alpha_4^a(\ell_e,R)^{-1}.
\]
The same \(C\) works for all meshes and all finite sets \(S\). The factors for short edges account for sites close enough that their arms can travel together.

\subsection*{Local fields and their scaling dimensions}

A scaling dimension measures how quickly a field's contribution decays as we move the observing circle outward. Write \(-H\) for the generator of \(P_s\). A generalized eigenvector at \(\Delta\) is a vector killed by some power of \(H-\Delta\). We decompose each generalized eigenspace into components on which a rotation by \(\theta\) acts by multiplication by \(e^{ij\theta}\). The integer \(j\) is the spin of the component. By Theorem~\ref{th:vir}, the dense domain \(\bigcup_{s>0}P_sX\) carries two commuting, closable Virasoro actions at central charge zero. Their zero modes satisfy \(H=L_0+\bar L_0\). The modes \(L_n,\bar L_n\), defined by stress integrals in Section~\ref{sec:ward}, describe infinitesimal changes of coordinate. The thermal field \(\E\) satisfies a differential equation of order two. Write \(D=L_{-2}-\tfrac23 L_{-1}^2\) and let \(\bar D\) be its antiholomorphic counterpart. Proposition~\ref{prop:strongnull} proves that the identities \(D\E=\bar D\E=0\) hold in \(X\) and hence inside every bounded exterior observation.

A logarithmic field can mix with another field of the same dimension when the scale changes. For example, let \(L_\ell\) be the finite part of a density collision at reference length \(\ell>0\) (Section~\ref{sec:banks}). Its scaling law is \(P_sL_\ell=e^{-5s/4}(L_\ell+\kappa s\E)\), with \(\kappa>0\). When \(\E\) approaches \(L_\ell\), the spin-two part of their product gives the logarithmic partner \(t\) of the stress tensor \(T\). The two thermal null equations identify the full spin-two projection in Lemma~\ref{lem:spin}. Proposition~\ref{prop:stress} gives
\[
       L_0t=2t+T,\qquad \bar L_0t=T,\qquad L_2t=-5\id .
\]
The last identity gives the bulk stress coupling $b=-5$. Corollary~\ref{cor:kappa-circle} determines the scalar normalization $\kappa C_\circ=\tfrac13[\Gamma(3/4)/\Gamma(1/4)]^2$.

For the physical products \(tt\) and \(t\bar t\), Lemmas~\ref{lem:tt} and \ref{lem:tmixed} identify every component through dimension two. For the equal-spin pair the possible scalar terms are the vacuum and $g_{++}\E$, and the terms of spin \(2\) and \(-2\) lie in the spans of \(T,t\) and \(\bar T,\bar t\), respectively. In the opposite-spin pair only \(\E,T,\bar T\) can occur at these dimensions. Lemma~\ref{lem:tenergy} determines the logarithmic scalar coefficient of \(t\E\) by pairing with a distant \(\E\). This also determines its leading pairing with two exterior logarithmic scalars. Writing \(g_{++}\) and \(g_{+-}\) for the coefficients of \(\E\) in \(tt\) and \(t\bar t\), respectively, we obtain \(39g_{+-}=7g_{++}\) (Proposition~\ref{prop:amplitudes}). This relation allows both coefficients to vanish.

For each spectral dimension \(\Delta\), write \(\Pi_\Delta\) for the projection onto the full generalized eigenspace of \(H\) at \(\Delta\). Let \(\Pi_{\le\Lambda}\) be the sum of these projections for \(\Real\Delta\le\Lambda\). By Theorem~\ref{th:spectral}, a finite cutoff \(\Lambda\) retains only finitely many generalized eigenspaces. Each is finite dimensional, and the remainder satisfies
\[
       \|(I-\Pi_{\le\Lambda})P_s\|\le C_\Lambda e^{-\Lambda s}\qquad(s\ge1).
\]
On the \(\Delta\)-space, \(P_s\) is \(e^{-s\Delta}\) times a polynomial in \(s\). By Proposition~\ref{prop:puncture}, each vector in this space defines a local field, and we may insert finitely many such fields in separated disks. Theorem~\ref{th:stable} shows that their closed span is preserved when we insert a thermal field at a separated point. Using the stopped matching probabilities, Theorem~\ref{th:complete} gives
\[
       X=\overline{\operatorname{span}}\,\bigcup_{\Delta\in\operatorname{spec}H}\operatorname{Ran}\Pi_\Delta .
\]
The proof uses crossings between named arcs on the two circles of an annulus. Any part of \(X\) left over after taking the closed span would decay faster than every exponential in the annular width \(s\). Section~\ref{sec:phase} shows that any surviving boundary pattern would force a corresponding cyclic matching amplitude to decay just as fast. Lemma~\ref{lem:nonflat} gives an exponential lower bound on the angular \(L^2\) norm of each of these amplitudes.

\subsection*{The energy--density expansion}

Place the density at the origin and the thermal field at \(z\), inside the unit circle. We can now keep the two points fixed and ask whether adding fields in increasing order of dimension recovers the pair. The differential equation for the thermal field tells us how much we lose if we stop at a given dimension.

Using the primary transformation laws, the thermal null identities and the collar expansion of Sections~\ref{sec:ward}--\ref{sec:blocks}, Theorem~\ref{th:mixed} gives \(r_*>0\) such that the state \(F(z)=[\E(z)\Phi(0)]\) has the expansion
\[
 F(z)=\sum_{\nu=0}^1 |z|^{2u_\nu-d}
       \sum_{a,b\ge0} z^a\bar z^b V^\nu_{a,b},\qquad
 (u_0,u_1)=\bigl(\tfrac5{96},\tfrac{77}{96}\bigr),\qquad d=\tfrac{65}{48}.
\]
Here \(a,b\) are nonnegative integers and \(d\) is the sum of the dimensions of the two insertions. The series converges absolutely in \(X\), locally uniformly for \(0<|z|<r_*\). Each nonzero \(V^\nu_{a,b}\) has dimension \(2u_\nu+a+b\) and spin \(a-b\). The two sequences of possible dimensions therefore start at \(5/48\) and \(77/48\) and advance in integer steps. Keeping every term of dimension at most \(\Lambda\) gives exactly \(\Pi_{\le \Lambda}F(z)\). Write \(A_\nu(R)=\sum_{a,b\ge0}R^{a+b}\|V^\nu_{a,b}\|_*\), which is finite for \(0<R<r_*\). For \(0<r=|z|<R\) and \(\Lambda\ge77/48\),
\[
 \|(I-\Pi_{\le \Lambda})F(z)\|_*
 \le\sum_{\nu=0}^1 r^{2u_\nu-d} A_\nu(R)
                  (r/R)^{\lfloor \Lambda-2u_\nu\rfloor+1}.
\]
A bounded exterior insertion multiplies the right-hand side by at most its operator norm. The same expansion therefore recovers a correlation with further fields outside the circle.

\subsection*{Which fields do two densities see?}

Let \(v=[\Phi(-1/2)\Phi(1/2)]\) be the state this symmetric pair produces on the unit circle. Its first two contributions are the vacuum and the logarithmic scalar \(L_{\ell=1}\), taken at unit reference length. For the exponent \(\eta>0\) in the pair estimate~\eqref{eq:pair}, Section~\ref{sec:conclusion} gives the exact first cutoffs
\[
 \Pi_{\le\Lambda}v=
 \begin{cases}
   \id, & 0\le\Lambda<5/4,\\
   \id+L_{\ell=1}, & 5/4\le\Lambda<5/4+\eta .
 \end{cases}
\]
To see some of the higher dimensions, we ask how often clusters of even parity pass between the two marked clusters. Let \(v_{\rm av}\) be the rotation average of \(v\). The observation \(\ell_k\) of Section~\ref{sec:separator} asks for two distinct odd clusters with \(k\) neutral clusters passing between them, each joining its own pair of boundary arcs. With the arm estimates and arcs specified there, for each \(k\ge1\) there are \(0<c_k<C_k<\infty\) such that, for all sufficiently large \(s\),
\[
 c_k e^{-d_k s}\le\ell_k(P_sv_{\rm av})\le C_k e^{-d_k s},\qquad
 d_k=\frac{(4k+4)^2-1}{12},\qquad
 \ell_k(\Pi_{d_k}v_{\rm av})>0 .
\]
At \(k=1\) this gives a state of dimension \(21/4\) on which the separator has a strictly positive value. A different experiment joins pairs of marked clusters from three disks along the sides of a triangle. Using the charged propagation estimate \cite[Theorem~5.6]{III}, Proposition~\ref{prop:triangle} shows that it detects the nonzero primary \(\bar D D L_\ell\) of weights \((21/8,21/8)\). The first separator vanishes on this field. Thus the two experiments distinguish linearly independent states at the same dimension.

What happens when we use a local expansion inside a larger correlation? The planar construction in Section~\ref{sec:conclusion} gives a sequence of states \(w_j\), each a finite sum of local fields, and linear functionals \(a_j\) on \(X\). For every \(s_0>0\) there are numbers \(\varepsilon_m(s_0)\to0\) as \(m\to\infty\) such that, for every \(x\in X\) and \(s\ge s_0\),
\[
 P_sx=\sum_{j\ge1}a_j(x)P_sw_j,\qquad
 \sum_{j>m}|a_j(x)|\,\|P_sw_j\|_*
       \le\varepsilon_m(s_0)\|x\|_* .
\]
We can apply this estimate at every cut in a finite tree of bounded sewing operations. The expansion converges absolutely and uniformly on protected families with a positive lower bound on the annular widths. Each \(w_j\) can contain fields of several dimensions.

For four densities at \(0,z,1,\infty\), cutting around \(0,z\) or around \(z,1\) gives the same physical correlation. To recover it from both \emph{dimension-ordered} density sums near \(z=1/2\), it would suffice to show that the tails \((I-\Pi_{\le\Lambda})P_s v\) tend to zero in boundary norm, uniformly over the two families of cuts. Theorem~\ref{th:spectral} controls \(s\to\infty\) at fixed \(\Lambda\). Convergence at fixed geometry as \(\Lambda\to\infty\) remains open.

\part*{Part I. The planar state space}
\addcontentsline{toc}{part}{Part I. The planar state space}
\section{Definitions and boundary observations}\label{sec:states}
A boundary state records what an exterior observer may still learn about a sample. We first describe it on the lattice, where the boundary data form a finite set.

\subsection{Preparations and the boundary norm}
We use site percolation on the triangular lattice of mesh \(a>0\). Each site, depicted as a hexagonal cell, is independently open with probability \(1/2\). A cluster is a connected component of open cells sharing edges. Critical sampling always means this product law on cells whose values have not been prescribed. A cut is an analytic Jordan curve furnished with a parametrization and its induced lattice frontier. We use the frontier convention of \cite[Sections 3--4]{I}; two rows being compared use the same cells and the same labels. A port is an open frontier contact. A bank is a specified open boundary arc treated as a single terminal. Closed arcs between banks may be prescribed as well.

A finite record consists of the frontier occupations, the partition of its open ports according to interior connectivity, and a bit in \(\mathbb Z/2\mathbb Z\) on each block. To see the meaning of the bit, independently give each cluster a fair random sign. A density mark multiplies the observable by the sign of its cluster. A cluster's bit is its number of marks modulo two, as in the sign average of \cite[(1.8)--(1.9)]{Camia}. When we join clusters we add bits. When a cluster loses its last port, we multiply by one for an even bit and by zero for an odd bit. An empty preparation with no insertions and ordinary critical filling is the vacuum, written \(\id\). A planar input partition is one realized by disjoint connected sets in the disk, so four cyclic ports cannot be joined in alternating pairs by two distinct blocks.

A row is a complex measure on finite records, with variation \(\|\mu\|_1=\sum_\alpha|\mu(\alpha)|\). We specify the lattice sources whose completion defines the geometric state space. A regulator is a positive geometric length held fixed in the mesh limit.

\begin{definition}[Geometric preparations and their completion]\label{def:space}
Reserve a fresh annulus of positive width next to the outgoing analytic cut. In the disk inside this annulus make the following finite choices.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=3pt]
\item Choose disjoint holes or prescribed bodies with regular boundaries. A boundary may be monochromatic or have separately named open banks alternating with closed guards. On the banks prescribe a realizable planar wiring and a bit per wired block. A connected open body identifies all its contacts, including those with its critical chambers. A closed body blocks open paths. Sample the free components at criticality. Include the empty diagram.
\item Place any finite number of distinct density roots in the free region, each with a private disk disjoint from the other root disks, the boundaries and the tests away from that root. At each root require an open cell, attach one sign mark and divide by \(\pi_a\), the probability that the cell at the origin has an open arm to unit distance. Call this a unit lattice root. For the field \(\Phi\) multiply each such root by \(c_\Phi=C_\Phi^{-1/2}\), where \(C_\Phi>0\) is the plane two-root coefficient of \cite[Corollary 14.2]{I}. Thus \(\langle\Phi(z)\Phi(w)\rangle=|z-w|^{-5/24}\), as in Papers II--IV. Both root conventions generate the same linear span. The vacuum and all separated density words are allowed.
\item A bounded weight may be given by a fixed table on finitely many geometric decisions. In free sampled regions these include regular quad crossings and arm or circuit events in buffered annuli, with separated landing windows when specified. One may also record contacts and connections between separated roots, targets or named banks in specified regions, and the partitions they determine. Connectivity is read inside each specified region with its own wiring. An unwired target records incidence. The decisions may overlap and are read in the same coloring. A shared frontier is sampled once. Explicit independent repetitions take independent samples and combine their specified finite outcomes.
\end{enumerate}
All curves and targets are fixed in physical coordinates for the mesh limit. Holes carrying colors have analytic Jordan boundary, or are piecewise \(C^2\) with a fixed finite set of corners. The test domains have the regularity of \cite[Lemma 5.9]{III}. Prescribe all incidences. Unrelated pieces, successive color-change points and distinct targets of a single contact test have positive separation. In a varying family these conditions hold on compact subfamilies, angles stay away from \(0,2\pi\), and regular pieces vary in boundary charts. A root may be a terminal in more than one test, with its private disk contained in all those test domains. The root normalization is used only on surviving coordinates requiring a sampled arm across that disk.

Fill the reserved annulus and retain every outgoing port, its block and its parity. Write \(g^a\) for this row. On the finite complex span \(\mathcal G\) of these preparations set
\[
  \|g\|_*=\limsup_{a\downarrow0}\|g^a\|_1,\qquad
  X=\overline{\mathcal G/\{g:\|g\|_*=0\}}^{\,\|\cdot\|_*}.
\]
A finite observation \(Q_U\) fills a source-free exterior region \(U\) with finitely many named banks and returns the joint partition and bits. This includes marked residual domains of protected exploration obtained as limits of regular analytic cuts. The number of banks can be arbitrarily large. A scalar observation assigns a number of modulus at most one to each returned record and takes its expectation.
\end{definition}

Bounded variation alone permits fixed counting rules with no continuum amplitude. Anchor the triangular lattice at the origin and use its basis coordinates. Take two open rhombi \(A=(0,L)^2\) and \(B=(0,L)\times(3L/2,5L/2)\) well inside the source disk. Weight an unmarked sample by the indicator that \(B\) contains more open sites than \(A\). At mesh \(L/n\) both rhombi contain \((n-1)^2\) sites for even \(n\). For odd \(n\), \(B\) contains \(n(n-1)\). The two open counts are independent binomials of parameter \(1/2\). The central limit theorem for their difference gives limits \(1/2\) and \(\Phi_{\rm G}(1/\sqrt2)\) for the two subsequences, where \(\Phi_{\rm G}\) is the standard normal distribution function. Even the total mass after a fresh collar detects this difference. Definition~\ref{def:space} specifies the geometric information on which a source weight may depend.

\begin{lemma}[Joining records]\label{lem:sew}
A fresh lattice filling, followed by restriction or closure, acts by a contraction on rows. Joining separated independently prepared inputs and then filling the complement has norm at most the product of their variations. The result is independent of the order of the joins.
\end{lemma}
\begin{proof}
With the fresh cells fixed, one basis record maps to one basis record or to zero. The triangle inequality and averaging prove the first statement. For several inputs sum the absolute values of their product coefficients before filling. The final partition is the equivalence relation generated by all joins. Each final bit is the sum of the original bits in that component. A component closed halfway through has no later contact, so evaluating its parity then gives the same answer. A cell on a seam occurs once in the joint experiment. This proves the order assertion.
\end{proof}
\subsection{Recovering a finite record from closed experiments}
Figure~\ref{fig:closures} illustrates two records distinguished by closing their contacts separately.
\begin{proposition}[Finite boundary inversion]\label{prop:gram}
The closed tests determine the finite record. If \(c(v)=G_nv\) is their response vector, then \(v=G_n^{-1}c(v)\) and \(v^{\mathsf T}G_n w=c(v)^{\mathsf T}G_n^{-1}c(w)\). For \(n\ge1\), \(\|G_n^{-1}\|_1\le16 n^{3n}\), where the matrix norm is induced by \(\ell^1\).
\end{proposition}
\begin{proof}
Fourier transform the bit of each block, using vectors \(2^{-|\pi|}\sum_\epsilon\prod_{B\in\pi}\sigma_B^{\epsilon_B}v_{\pi,\epsilon}\), where each \(\sigma_B=\pm1\). Summing on a joined component gives \(1/2\) if all its signs agree and zero otherwise. Fixing the induced signs on the individual ports splits the matrix into products of matrices \(J_m(q)_{\alpha\beta}=q^{|\alpha\vee\beta|}\), one for each of the two signs, at \(q=1/2\). Put \(Z_{\alpha\gamma}=1_{\alpha\le\gamma}\) for refinement order. Group colorings of the joined partition by their equality partition. First for integer \(q>0\), and then by polynomial continuation,
\[
 J_m(q)=Z\,\operatorname{diag}\bigl(q(q-1)\cdots(q-|\gamma|+1)\bigr)_\gamma Z^{\mathsf T}.
\]
The diagonal is invertible at \(1/2\), with inverse entries of modulus at most four. The triangular matrix \(Z\) has diagonal one. Its inverse has entries \(\prod_{B\in\gamma}(-1)^{r_B-1}(r_B-1)!\) on intervals \(\alpha\le\gamma\), where \(r_B\) counts the \(\alpha\)-blocks in \(B\); this follows by counting permutations by cycles in each block (or by summing the formula on each interval). The absolute row sum is at most \(m!\) by the same cycle count. The absolute column sum is at most \(m^m m!\) by the number of partitions. Hence \(\|J_m(1/2)^{-1}\|_1\le4m^{3m}\). The normalized Fourier matrices and their transposes have column sums of absolute values one. Transforming the inverse back and multiplying the two sign-sector bounds gives the assertion, with empty sectors of size one.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.93,every node/.style={font=\small}]
\foreach \x in {0,5.4}{\draw[thick,gray!70] (\x,0) circle (1.12);}
\foreach \x in {0,5.4}{\foreach \y/\lab in {-.52/2,.52/1}{\fill[teal!70!black] (\x+.99,\y) circle(2pt);\node[right] at (\x+1.02,\y){\lab};}}
\draw[line width=2pt,teal!70!black] (.99,.52)..controls (-.65,.93) and (-.65,-.83)..(.99,-.52);
\draw[line width=2pt,teal!70!black] (6.39,.52)..controls (6.0,.83) and (5.7,.65)..(5.45,.45);
\draw[line width=2pt,teal!70!black] (6.39,-.52)..controls (5.9,-.82) and (5.6,-.6)..(5.38,-.38);
\node at (0,-1.50){one block, two marks};\node at (5.4,-1.50){two blocks, one mark each};
\end{tikzpicture}
\caption{Closing both contacts separately gives one on the left and zero on the right. Joining the contacts outside first gives one in both cases. Each contact in isolation conceals the difference.} \label{fig:closures}
\end{figure}
\section{Collars, sewing, and nuclearity}\label{sec:collars}
Attaching a thin empty annulus should change a prepared interior state only slightly. This is a statement about the complete row: the number of microscopic contacts on the outgoing circle can diverge as the mesh decreases.

An annulus of modulus \(s\) will mean \(e^{-s}<|z|<1\); thus our modulus is the logarithm of the radius ratio. Write \(P_s\) for its critical filling after rescaling the incoming disk, and \(U_\theta\) for rotation by \(\theta\). For a simply connected region about \(z\), its conformal radius is \(1/|f'(z)|\) for a conformal map \(f\) to the unit disk taking \(z\) to zero. A boundary prime end specifies an approach to the boundary from inside the region, so the two sides of a slit can have distinct names. The disk coordinate identifies prime ends with boundary angles; convergence of the normalized disk maps on compact subsets with convergence of these marks is the marked Carath\'eodory convergence used in \cite[Section 7]{I}. In protected exploration one reveals cells in a fresh annulus and stops with a buffer around the whole inner cut. A transcript consists of the revealed colors, remaining marked boundary contacts and the map restoring their labels to the outgoing record. Good transcripts have boundedly many surviving tips and separated marked boundary prime ends in normalized disk coordinates \cite[Section~8]{I}.
\begin{lemma}[Protected convergence for roots, arcs and closed holes]\label{lem:regular}
Fix a round protecting collar. In the protected disk take finitely many separated density roots and disjoint closed holes of positive size with uniformly analytic boundaries. On the remaining outer boundary give the alternating arcs the individual labels of \cite[Theorem 11.1]{III}. Keep all separations and source regulators positive. The joint partition and parity vectors converge uniformly on each good compact of marked domains. They are continuous there under small dilations, rotations and analytic changes of disk coordinate. Under transport of the whole perforated disk by a label-preserving conformal bijection that sends each hole boundary to its counterpart and extends conformally across the outer circle in disk coordinates, the vectors agree after transport of the labels and the density factors. These conclusions hold for finite linear combinations and fixed wirings. The errors in same-mesh comparisons after restoration are uniform over all contractive exterior observations.
\end{lemma}
\begin{proof}
Run the outer exploration of \cite[Section 8, Theorem 8.4]{I} once, leaving the source disk unqueried. Its transcript law and the map \(C_a(\tau)\) restoring the outgoing record are common to all changes inside that disk. On replaying the transcript only queried cells have prescribed values. The remaining cells have their fresh product law, and \(\|C_a(\tau)\|\le1\) by Lemma~\ref{lem:sew}. For a fixed collar the exhaustion in that theorem uses a middle subannulus and windows on the stopping circle. For completeness, in a collar of gap \(d\) and stopping radius \(r\), use the local scale \(d_0=\min(d,r)/8\). A fixed fraction of \(M\) surviving sides supplies disjoint sampled crossings of a middle subannulus, since a crossing bank can border at most two interfaces. Box crossing and disjoint occurrence give an upper bound \(C e^{-cM}\). Two surviving tips within distance \(\delta\) give three alternating arms in one of \(O(r/\delta)\) boundary windows from scale \(O(\delta)\) to \(d_0\), by the retained-edge construction of \cite[Section 8]{I}. The native three-arm bound gives a mesh upper limit \(C(r/\delta)(\delta/d_0)^2\). The constants may depend on the collar. They are independent of the outer word. On the complementary good family the accessible marks have separated disk angles, and the domains are compact in marked Carath\'eodory geometry by the same retained-edge argument.

Consider any sequence of good transcripts with mesh tending to zero. A subsequence has fixed cyclic labels and convergent marked geometry. The marked convergence theorem \cite[Theorem~11.1]{III} gives convergence on that sequence for every partition in which each root reaches another root or a labeled arc. An isolated root closes with odd parity and has zero contribution. Summing with the parity rule gives the conditional row \(q_a(g;\tau)\) for the preparation \(g\). The labels retain both sides of a slit. There are only finitely many coordinates at the chosen tip cutoff. Continuity of the limiting vector and sequential compactness give uniform convergence. A deterministic wiring acts on the joint vector by a contraction. The same subsequence argument with a varying inner geometry gives continuity in the stated coordinate class. The covariance identity of \cite[Theorem 11.1]{III} supplies the factor \(\prod_i |f'(q_i)|^{5/48}\) from the transported weight to the original one.

For two preparations compared on the same lattice, let \(G\) denote the good event and let \(B\) bound the variations of both conditional rows. Such a bound is uniform in the outer transcript: reserve disjoint private disks around the roots, and use the one-arm probability in each to absorb its density normalization. Contractivity before averaging gives
\[
 \|g^a-(g')^a\|_1
 \le \sup_{\tau\in G}\|q_a(g;\tau)-q_a(g';\tau)\|_1
       +2B\,\Prob_a(G^c).
\]
Every further exterior observation contracts this same estimate. Take the mesh limit with the cutoffs fixed and then exhaust the good sets. In particular the bound is uniform in the number of banks in a later observation.
\end{proof}

The lemma extends to any preparation \(g\) admitting regular approximants \(g_n\) on a common inner cut with
\[
 \lim_{n\to\infty}\limsup_{a\downarrow0}
          \|\mu_a(g)-\mu_a(g_n)\|_1=0 ,
\]
uniformly also for the coordinate changes being compared. Indeed the conditional filling from that cut contracts the approximation error on every transcript. The uniform limit on a good compact preserves continuity and the transport identity.

\begin{theorem}[Protected convergence of geometric preparations]\label{th:core}
For a generator of Definition~\ref{def:space}, keep the regulators positive and expose a fresh outer collar as in Lemma~\ref{lem:regular}. On every good compact the conditional finite vector \(q_a(g;\tau)\) has a unique limit, continuous in the marked geometry. Along any mesh sequence and any convergent sequence of good marked transcripts, the vectors converge to the vector at the limiting marked domain, uniformly on compact families in this sense. The assertion holds jointly for a compact family of regular source data with fixed incidence. Under a conformal transport of the entire diagram in the coordinate class of Lemma~\ref{lem:regular}, the original weights equal the transported weights multiplied by \(\prod_i |f'(q_i)|^{5/48}\). The conclusions extend linearly, with the density factors applied separately to each summand. Small regular perturbations of the source have vanishing same-mesh variation error after the reserved collar, uniformly over all subsequent contractive observations.
\end{theorem}
\begin{proof}
First consider a regular outer boundary, with all tests at positive length scales. Remove the prescribed bodies and, in each free component, label every terminal before making any prescribed joins. A sampled connection between two different terminals supplies an edge. Split a path at successive visits to the prescribed open sets. This identifies its wired connection with reachability in the finite terminal graph, with only wired sets available as intermediate vertices. Glue the contacts of each connected open body to its vertex. A guard blocks open paths. Read distinctness before applying any extra wiring requested by a later observation. The parity on a final block is the sum of its marks and initial bits. The same procedure in each test region reads its decisions. The number of terminal tests is finite even though a bank may have many microscopic contacts.

Here are details for a free component with several holes. For one hole they are the collar argument in \cite[Lemma 5.9]{III}. In a component with \(k\) holes, choose \(k\) disjoint smooth arcs from the holes to distinct points of the outer boundary whose removal opens the component into a disk. Two parallel copies, thickened slightly and with distinct endpoints on each boundary, give disjoint systems \(S_0,S_1\) of closed strips at positive distance from one another. Removing either system leaves a simply connected piecewise smooth domain. The interior sides of a slightly wider system around \(S_0\) form a finite family of switching arcs in the overlap, separated from both systems. Choose \(b>0\) much smaller than this separation and the terminal distances in the test. In each of the two opened domains keep the clusters of diameter at least \(b\). Record terminal incidences and the disks of an \(h\)-cover of the switching arcs met by each retained cluster. Link clusters from opposite domains when both meet a common covering disk. For a simply connected component only its own list is needed.

A connecting lattice path avoiding one strip system is read in the chart obtained by deleting that system. Otherwise group its successive strip visits by system, and switch charts on a switching arc between successive groups. Each resulting piece meets a strip and reaches a switching arc, hence has diameter greater than \(b\), including the first and last pieces. A spurious link joining distinct original components requires two distinct sampled open clusters meeting one covering disk and each extending distance \(b/3\). Away from endpoint windows of radius \(u\), they give four alternating arms to a distance depending only on \(u,b\) and the geometry. The sum over \(O(h^{-1})\) disks is at most \(C_{u,b,\xi}h^{1/4-\xi}\) in mesh upper limit, for \(0<\xi<1/4\) \cite[Theorem 4]{SW}. Inside the finitely many endpoint windows a sampled arm must reach scale \(b/3\). Its probability tends to zero with \(u\) by the circuit bound. All these checks precede wiring. For fixed \(h,u\) use slightly buffered incidence tests at continuity radii. Restricted cluster matching in the simply connected charts is \cite[Theorem 7.1]{CCK}. Contact with a smooth bank is recovered by the three-arm side comparison of \cite[Lemma 5.9]{III}, with one-arm windows at corners and bank endpoints. Take the mesh limit, then \(h\downarrow0\), then \(u\downarrow0\). The resulting vector records contacts with each named bank separately. This argument also applies to the components cut out by finitely many prescribed bodies and to critical chambers inside them.

Use the common coupling of the restricted configurations for every test domain, as in \cite[Lemma 5.9]{III}. In that coupling the regular quad, arm and circuit tests converge jointly with the buffered incidence lists. The probability of an incorrect finite list is bounded by the sum of the individual error probabilities. This proves convergence for every fixed Boolean table, including decisions on overlapping regions. Independent repetitions take products. Conformal invariance of the restricted configuration transports the buffered tests jointly \cite[Theorem 9.5]{CCK}. Removing the buffers on both sides gives invariance of the positive-scale law.

For roots, fix disjoint private disks of radii \(d_i\), and let \(A_i\) require an open arm from the root to the edge of its disk. Split the bounded table into its finitely many values. Every contributing partition requires \(A=\bigcap_i A_i\). Its normalized weight is the conditional probability given \(A\), times \(\prod_i\Prob_a(A_i)/\pi_a\). The product converges to \(\prod_i d_i^{-5/48}\). In the conditional law replace each root by a wired disk of radius \(t\ll \min_i d_i\). With the private disks fixed, the mesh upper limit of the error tends to zero as $t\downarrow0$ by \cite[Lemma~5.9]{III}. The list is finite, so the same holds for the sum of its coordinate errors. The proof there next replaces the one-arm conditioning by arms starting at positive radii \(\varepsilon\ll t\), using a common open circuit inside each \(t\)-disk. All additional decisions away from the private disks are preserved by this coupling. We have just proved joint convergence for the resulting positive-scale tests. The conformal-radius calculation of \cite[proof of Theorem 11.1]{III}, performed in these same private disks, gives the displayed product of derivative factors.

Finally consider a convergent sequence of good outer transcripts. In the normalized unperforated disk displace its outer boundary to radius \(1-\delta\), keeping windows of angular size \(v\) about its marked ends. The change of a partition outside the windows requires three sampled arms from a displaced tile. A change at a window requires one sampled arm. The tile and endpoint comparison in \cite[Lemmas 11.2--11.3 and proof of Theorem 11.1]{III} gives mesh upper error
\[
 C_{v,\zeta}\delta^{1-\zeta}+C_\zeta v^{1/3-\zeta}
 \qquad (0<\zeta<1/3).
\]
The interior diagrams are behind a common positive buffer. An error changes at least one incidence with a macroscopic terminal. Make this comparison before the finite joins, retaining the labels and the interior decisions. The sampled arms witnessing an error lie outside the private root disks, so the independent factors \(\Prob_a(A_i)/\pi_a\) give a fixed multiplier. At fixed displacement the inverse disk maps converge on a neighborhood of the trimmed disk. On that trimmed disk enclose each moving side and target between fixed offsets. The side comparison gives convergence along the sequence for each decision, after which one applies the Boolean table. Let the displacement tend to zero, then exhaust the windows. For transport the image trimmed contour is a parallel graph of depth comparable to \(\delta\) by conformal extension across the outer circle. The same tile argument applies on the two sides as in \cite[proof of Theorem 11.1]{III}. This proves the sequential assertion, and compactness gives uniformity. In a same-mesh comparison use the common restoration inequality of Lemma~\ref{lem:regular}. Its bad-transcript term is bounded by the source variation times the bad probability, uniformly in every later observation. This proves the last assertion.
\end{proof}

\begin{proposition}[Common boundary norm]\label{prop:norm}
On the space of Definition~\ref{def:space}, \(P_s\) is a strongly continuous contraction semigroup, and \(U_\theta\) a commuting strongly continuous isometric circle action. For every \(x\in X\),
\[
        \|x\|_*=\sup_U\|Q_Ux\|_1 .
\]
For a fixed core recipe \(g\), \(\lim_a\|g^a\|_1=\|g\|_*\), uniformly on compact coefficient sets in each fixed finite span. Filled-disk coordinate changes are isometries. The sewing of separated preparations extends continuously to \(X\).
\end{proposition}
\begin{proof}
Successive fresh fillings give the semigroup law at finite mesh. We apply Theorem~\ref{th:core} to the corresponding geometric recipes. To compare their limits, reserve part of the outgoing collar and sample its transcript once. On good transcripts replace the inner conditional finite vectors by their limits before restoring the common labels. The error is bounded by their uniform error. Bad transcripts cost at most their probability times the fixed bound on the source. Hence mesh filling and geometric attachment agree in upper norm. The same argument for a small deformation has error at most the supremum of the good-family differences plus twice the source bound times the bad probability. Let the deformation tend to the identity on the good compact and then exhaust the bad set. This proves strong continuity on the core and hence on the completion. Composition gives commutation with rotations. Transport the full preparation and apply the reverse change of coordinate to obtain equality of norms.

A fixed finite observation is contractive at each mesh, so \(\|Q_Ug\|_1\le\liminf_a\|g^a\|_1\). Conversely in the fresh collar the restored good part has variation at most \(\sup_U\|Q_Ug\|_1+o_a(1)\). The bad contribution has the preceding uniform bound. Exhausting it gives
\[
 \|P_sg\|_*\le\sup_U\|Q_Ug\|_1\le\liminf_a\|g^a\|_1 .
\]
Send \(s\downarrow0\) and use the definition by limsup. This proves both norm assertions, first on the core and then the observation identity by density. The mesh norms of \(\sum c_jg_j\) are equi-Lipschitz in the coefficients on a fixed finite span, since each \(\sup_a\|g_j^a\|_1\) is finite for small \(a\). A finite net gives compact-uniform convergence. Lemma~\ref{lem:sew} and multilinear continuity extend sewing and its associative law.
\end{proof}

Aizenman's spanning estimates give Gaussian decay in the number of distinct clusters crossing a fixed annulus \cite[Section 3, (3.11)--(3.12)]{Aiz}. We give the estimate with the frontier and mesh conventions used for our transfer operator.
\begin{lemma}[Transmitting components]\label{lem:gaussian}
In a fixed round annulus the number \(N_a\) of distinct open clusters joining its two circles satisfies
\(\Prob(N_a\ge n)\le C_s\exp(-c_s n^2)\), uniformly in sufficiently small meshes. The constants may depend on the modulus \(s\).
\end{lemma}
\begin{proof}
Rescale the outer radius to one. We use the box-crossing bound and the inequality for disjoint occurrences of increasing events used in the interface-count proof of \cite[Section 8]{I}. The first gives a positive lower bound for a closed circuit in a fixed-ratio annulus. The second bounds the probability of events witnessed on disjoint sets of cells by the product of their individual probabilities.

For \(q\ge1\), take \(q\) disjoint concentric strips of radial width comparable to \(1/q\), leaving gaps between them. Constants in this comparison may depend on \(s\). Cover the middle circle of each strip by \(m\le C_s q\) disks of radius \(u\asymp_s1/q\), small enough that their concentric disks of radius \(4u\) lie within the strip. A path crossing the strip visits one of the small disks and reaches radius \(3u\) about its center. For any specified disk this has probability at most \(p<1\), since a closed circuit can intervene. The bound is uniform if \(u/a\) exceeds a fixed constant. For \(n\) disjoint open paths allocate each to one disk it visits. For each vector of occupation counts the \(n\) arm events occur disjointly, including repetitions at a disk. Hence their probability is at most \(p^n\). The number of vectors is \(\binom{n+m-1}{m-1}\). Set \(q=\lfloor\epsilon n\rfloor\). For sufficiently small \(\epsilon>0\) the logarithm of this binomial coefficient is at most \(-n\log(p)/2\), uniformly for large \(n\), by \(\binom{n+m}{m}\le[e(1+n/m)]^m\). The strip events depend on disjoint cells. Their intersection has probability at most \(p^{nq/2}\). There are at most \(C_s/a\) disjoint crossers by counting frontier cells, so reducing \(\epsilon\) ensures the required lower bound on \(u/a\) throughout this range. Increasing the prefactor covers the remaining bounded \(n\). Distinct transmitting components supply disjoint paths.
\end{proof}

\begin{theorem}[Nuclear annular transfer]\label{th:nuclear}
On the geometric space \(X\), every \(P_s\), \(s>0\), is nuclear, hence compact. A nuclear map admits a sum \(x\mapsto\sum_i f_i(x)y_i\) with \(\sum_i\|f_i\|\|y_i\|<\infty\).
\end{theorem}

\begin{proof}
Condition on the full middle third. Only its \(N_a\) transmitting components can couple the two sides. On these named components the inner filling leaves a partition and one bit per block. There are at most \(D_n=\sum_{\pi}2^{|\pi|}\le(2n)^n\) choices for \(n\ge1\), with \(D_0=1\). For each choice the inner filling gives a linear functional of norm at most one; the outer filling with that choice fixed gives a row of norm at most one. Closing a vanished odd component already gives zero at this stage. Thus the finite-mesh transfer \(K_a\) is the mean of a sum of at most \(D_{N_a}\) such rank-one maps. Its nuclear norm is bounded by
\[
 M_s=1+C_s\sum_{n\ge1}\exp\{n\log(2n)-c_sn^2\}<\infty .
\]
For any finite family of incoming recipes this implies
\[
 \sum_j\|K_ag_j^a\|_1
 \le M_s\sup_{|\lambda_j|\le1}\Big\|\sum_j\lambda_jg_j^a\Big\|_1 .
\]
Indeed each rank-one functional contributes at most its norm times this supremum. Proposition~\ref{prop:norm} passes both sides to their actual limits, including the compact coefficient polydisk. Density gives the corresponding inequality for arbitrary \(x_j\in X\). By duality the supremum equals \(\sup_{\|f\|\le1}\sum_j|f(x_j)|\). This is the defining absolutely 1-summing inequality. We apply the inclusion and Pietsch factorization theorems for absolutely summing operators in the following form \cite[Chapters 2--3]{DJT}. Write \(T=P_{s/3}\), and let \(M_0\) be its 1-summing bound. Apply that inequality to \(\|Tx_j\|x_j\), then apply Cauchy--Schwarz on the dual side. After division this gives
\[
 \sum_j\|Tx_j\|^2\le M_0^2\sup_{\|f\|\le1}\sum_j|f(x_j)|^2 .
\]
There is a probability measure \(\nu\) on the weak-star compact dual unit ball for which
\(\|Tx\|^2\le M_0^2\int|f(x)|^2\,d\nu(f)\) for every \(x\). Indeed for any finite list \(x_j\) the vectors of these integrals range over a compact convex set. If no vector dominates the required coordinatewise lower bounds, separation from the translated positive orthant gives nonnegative weights violating the displayed inequality applied to the \(x_j\) multiplied by the square roots of the weights. Compactness of the probability measures gives the assertion for all lists simultaneously. Map \(x\) to \(Ax=(f\mapsto f(x))\) in \(L^2(\nu)\), and call the closure of its range \(\mathcal H\). The integral inequality extends \(Ax\mapsto Tx\) to a bounded \(B:\mathcal H\to X\). For an orthonormal family \(e_i\) in \(\mathcal H\), Bessel's inequality gives \(\sum_i|f(Be_i)|^2\le\|B\|^2\) pointwise. Thus \(AB\) is Hilbert--Schmidt and \((AB)^2\) is trace class. Composing its singular-value expansion with \(B\) and \(A\) gives a nuclear expansion of \(P_s=B(AB)^2A\).
\end{proof}

\subsection{Square-integrable source weights}
We can bound a random observable placed behind a fixed collar without expanding it into density moments. Let \(F\) be a square-integrable function of the sampled source and the signs of clusters meeting it. At finite mesh define \(JF\) by weighting the source with \(F\), averaging internal signs, and keeping the parity coefficients at the outgoing cut. If \(N\) source clusters reach that cut, then
\begin{equation}\label{eq:L2}
                        \|JF\|_1\le(\Ex 2^N)^{1/2}\|F\|_{L^2}.
\end{equation}
Indeed, given the uncolored configuration, average over the signs of the clusters missing the cut. The resulting function of the \(N\) transmitted signs has \(2^N\) parity Fourier coefficients. Their absolute sum is at most \(2^{N/2}\) times the conditional quadratic mean of \(F\), by Parseval and conditional Jensen. Average over the uncolored configuration and apply Cauchy--Schwarz. Since \(N\) is bounded by the number of transmitting components in a reserved annulus, Lemma~\ref{lem:gaussian} gives a mesh-uniform bound on \(\Ex 2^N\). For bounded finite observations whose common rows and second moments have continuum limits, the same inequality holds for differences after the limit. It gives a unique continuous extension to the \(L^2\)-closure of such observations. In particular an approximation in that \(L^2\) space controls every bounded exterior test.

For a geometric conditioning event of positive limiting probability, replacing
its lattice probability in the denominator by its limit changes the outgoing
row by $o(1)$ in variation. For a compact angular family at fixed regulators,
Theorem~\ref{th:core} gives a common modulus of continuity in mesh upper
limit after the collar. Finite Riemann sums therefore give its angular
average in the row norm. Lemma~\ref{lem:sew} extends this construction to
several separated disks by multilinearity.

\section{Thermal perturbations in a disk}\label{sec:thermal}
A small change in the occupation probability of a cell can be seen far away only if the cell has enough connections to the outside. We use this fact at many cells at once. It controls an entire boundary row before an exterior experiment is chosen.

Fix a compact source region \(K\) in the bulk and \(0<R<1\) below its distance from both the observed frontier and the physical boundary. An alternating four-arm event is the existence of four disjoint paths, alternately open and closed in cyclic order, across an annulus. Write \(\alpha_4^a(s,t)\) for its critical probability from radius \(s\) to \(t\), with the paths starting on distinct cells adjacent to the source when \(s=a\), with the microscopic convention of \cite[Sections 2 and 8]{GPSN}. Changing either endpoint by a fixed lattice factor gives comparable probabilities by arm separation and extension: one can require the four paths to land in disjoint arcs of positive relative length and continue them across a fixed-ratio end annulus at a bounded positive cost. We use quasi-multiplicativity (probabilities on successive annuli multiply up to uniform factors) and \(\alpha_4^a(s,t)\ge c_\beta(s/t)^\beta\) for \(a\le s<t\), \(5/4<\beta<2\), by the planar four-arm exponent and the annular comparison estimates \cite[Theorem 4]{SW}\cite[Sections 2 and 8]{GPSN}. Paper III uses these estimates with the same normalization \cite[Sections 4--5]{III}. Let \(\mathsf R_a\) be the full neutral boundary record, meaning no density marks are prescribed. For a finite set \(S\) of distinct sites in \(K\) put
\[
 V_a(S)=\Ex\left[\prod_{v\in S}(2\omega(v)-1)\delta_{\mathsf R_a}\right],
 \qquad r_a=a^2/\alpha_4^a(a,1),
\]
where \(\omega(v)=1\) for an open site. For a bounded profile \(f\) supported in \(K\), write \(g_a(\lambda)\) for the row with site probabilities \(1/2+\lambda r_a f(v)\). For complex \(\lambda\) use its finite polynomial extension.
\begin{theorem}[Thermal response of a complete record]\label{th:tree}
Let \(k=|S|\ge1\), let \(\mathcal T\) be a Euclidean minimum spanning tree on \(S\), and let \(\ell_e\) denote an edge length. Uniformly in \(a,k,S\),
\begin{equation}\label{eq:tree}
 \|V_a(S)\|_1\le C^k\alpha_4^a(a,R)^k
       \prod_{e\in\mathcal T:\ell_e<R}\alpha_4^a(\ell_e,R)^{-1}.
\end{equation}
The sum of the norms of the terms of degree \(k\) in the critical Taylor expansion of \(g_a(\lambda)\), with \(|\lambda|^k\) removed, is at most \(C_0 B^k\). Restriction to sets with a pair closer than \(\epsilon\) improves this to \(C_0B_1^k\epsilon^{2-\beta}\) for \(a<\epsilon\) and \(k\ge2\).
\end{theorem}
\begin{proof}
In an annulus containing no sites of \(S\), failure of four alternating arms makes the exterior neutral partition insensitive to any change strictly inside its inner boundary. We use the annular screening argument of Garban, Pete and Schramm \cite[proof of Lemma 4.3]{GPSF} on the joint partition. Indeed, if a changed filling joins two previously distinct exterior components, follow an open path from each component back to the inner boundary. In the filling without the join, the two paths are separated on both sides by dual closed arms. Exchanging the two fillings handles the loss of a join. The outer frontier occupations are fixed. If the annulus encloses a nonempty subset of \(S\), averaging its centered bits gives zero. For disjoint such annuli the norm of the remaining signed row is bounded by the product of their four-arm probabilities.

Grow the components of the graph on \(S\) whose edges have length at most \(u\), stopping at \(R\). A component \(B\) is active from its birth \(s_B\) until its merger \(t_B\); singletons start at \(a\), final components stop at \(R\), and ties have zero duration. Write \(d_B=\max(a,\operatorname{diam}B)\). About a point in \(B\) retain the annulus from \(2d_B\) to \(t_B/4\) if nonempty. Incomparable components are separated by at least the larger death scale, and a child's outer disk is inside its parent's inner disk. All retained annuli are disjoint and contain no source site. The logarithmic width lost per component is \(\int_{s_B}^{t_B}1_{\{u\le8d_B\}}\,du/u\). Active components partition \(S\); each diameter is bounded by the total length of its internal tree edges, with \(a\) allowed for a singleton. The total loss is at most
\[
  8ka\int_a^R u^{-2}\,du+
  8\sum_{\ell_e<R}\ell_e\int_{\ell_e}^R u^{-2}\,du\le16k .
\]
The lower arm estimate and quasi-multiplicativity cost at most \(C^k\) when replacing the retained annuli by these ideal intervals: there are at most \(2k-1\) intervals and the exponential of the total lost modulus is bounded exponentially in \(k\). Writing each ideal factor as a ratio \(\alpha_4^a(a,t_B)/\alpha_4^a(a,s_B)\) up to a constant and telescoping at every merger gives \eqref{eq:tree}.

The degree \(k\) terms are \((2r_a)^k\prod_{v\in S} f(v)V_a(S)\), by expanding the product measure. The reciprocal arm factor on an edge is bounded by \(C\max(a,\ell_e)^{-\beta}\) at distances below \(R\), and we use the constant one above \(R\). The lattice sum of this kernel against cell area is uniformly bounded since \(\beta<2\). Bound the selected tree by the sum over all \(k^{k-2}\) labeled trees for \(k\ge2\). Summing leaf by leaf costs only \(C^k\), with a final bounded area factor. Conversion to subsets divides by \(k!\), and \(k^{k-2}/k!\le e^k\). The case \(k=1\) follows from the single-arm-factor bound in \eqref{eq:tree}. A close pair forces a short edge in the minimum spanning tree. Distinguish that edge, sum all other leaves, and sum its displacement over \(|z|<\epsilon\); this costs \(C\epsilon^{2-\beta}\). The choice of edge is absorbed in \(B_1^k\).
\end{proof}
\begin{lemma}[Near-critical crossings and pivotal calibration]\label{lem:near}
For \(T<\infty\), mark the sites independently with probability \(1-e^{-Tr_a}\). The probability that some recoloring of the marked sites permits four alternating arms in a bulk annulus is at most \(C_T\alpha_4^a(s,t)\), for \(a\le s<t\le1\). In a rectangle of fixed dimensions inside a region of constant bias \(+Lr_a\), the mesh upper limit of the probability of a closed crossing tends to zero as \(L\to\infty\). The colors are interchanged for bias \(-Lr_a\).

Take a fixed dyadic square \(Q\) and a nonnegative \(f\in C_c^\infty(Q^\circ)\) positive on an interior disk. Write \(p_a(\lambda)\) for the probability of a left--right crossing under site probabilities \(1/2+\lambda r_a f(v)\). For each fixed real \(\lambda\), \(p_a(\lambda)\) has a unique mesh limit, and \(p_a'(0)\) converges to a strictly positive number.
\end{lemma}
\begin{proof}
We first compare the two four-arm normalizations. Write \(s_a\) for the standard square four-arm probability \(\alpha_{4,\mathrm{sq}}^a(a,1)\) of \cite[Section 4.5]{GPSP}, \(\beta_a(R)\) for the site-to-circle probability of this paper and \(h_a(R)=\beta_a(R)/s_a\). The arms from a site start at its neighboring cells with no condition on the color of the site itself. Arm separation gives upper and strictly positive lower bounds for \(h_a\) on compact subintervals of \((0,\infty)\). These functions are decreasing in \(R\).

Fix \(R\) and average the probability, divided by \(s_a\), of arms from \(v\) to the fixed circle \(\partial B(0,R)\) over lattice sites with nonnegative smooth weights supported in \(B(0,\delta)\), divided by the sum of those weights. For \(\delta<R/4\) use the proper annulus with boundaries of radii \(R/2,R\). The sites counted are precisely the annulus-important sites of \cite[Definition~4.1 and the paragraph after Definition~4.2, (4.2)]{GPSP}. The normalized average has a unique limit by \cite[Theorem 4.3]{GPSP}: its numerator multiplied by \(a^2\) is the expected weighted important measure and its denominator multiplied by \(a^2\) is a Riemann sum. The interior second-moment estimate in the proof of that theorem gives uniform integrability. The two inclusions of centered disks bound the average below by \(h_a(R+\delta+Ca)\) and above by \(h_a(R-\delta-Ca)\).

From any mesh sequence one can extract a monotone subsequential limit at its continuity radii. Any two such limits agree at their common continuity radii by the preceding bounds, first taking the mesh limit and then shrinking \(\delta\) through common continuity radii of the two endpoints. These radii form a dense set, so at each continuity radius \(R_*\) of one limiting profile every subsequence gives the same value by monotonicity. Thus \(h_a(R_*)\) converges there. Lattice scaling and \cite[Proposition 4.9, (4.28)]{GPSP} give
\[
 h_a(R_*)=h_{a/R_*}(1)\,s_{a/R_*}/s_a,\qquad
 s_{a/R_*}/s_a\longrightarrow R_*^{-5/4}.
\]
Consequently \(\beta_a(1)/s_a\to c_4\in(0,\infty)\). Put \(\widehat r_a=a^2/s_a\), so \(r_a/\widehat r_a\to c_4^{-1}\).

The marks of the lemma are dominated by the homogeneous marks of \cite[Definition 8.3 and Lemma 8.4]{GPSN} with a fixed enlarged time. That lemma gives the first assertion at dyadic scales. Moving the inner radius up and the outer radius down to comparable dyadic scales, and using arm extension, gives the stated range, with comparable radii covered by the fixed-ratio lower bound. For the rectangle apply the correlation-length comparison of \cite[Section 10.2]{GPSN} to the minority color at parameter \(1/2-Lr_a\). At any fixed physical scale \(u>0\), the quantity \(Lr_a(u/a)^2\alpha_{4,\mathrm{sq}}^a(a,u)\) tends to \(L u^{3/4}/c_4\). The comparison therefore makes the physical correlation length arbitrarily small by first choosing \(u\) small and then \(L\) large. The uniform subcritical crossing estimate \cite[Lemma 39 and its block argument]{Nolin} gives the rectangle assertion. Color symmetry gives the other sign.

For the spatial bias let \(K=\operatorname{supp}f\) and choose \(0<d<\min(1,\operatorname{dist}(K,\partial Q))/4\). At each site use a homogeneous independent proposal of probability \(q_a=1-e^{-T\widehat r_a}\), with \(T\) large enough that \(q_a\ge 2|\lambda|r_a\|f\|_\infty\) for fine meshes. Accept a proposal at \(v\) with probability \(2|\lambda|r_a f(v)/q_a\), independently given its site. Set accepted sites open for positive \(\lambda\) and closed for negative \(\lambda\). Starting from critical percolation gives exactly the stated affine marginals.

Fix a dyadic \(\epsilon\ll d\) and first use only proposals at initially important sites in the \(\epsilon\)-tiling of \cite[Sections 6--7]{GPSN}. The finite marked pivotal process and the crossing network for \(Q\) converge jointly at this cutoff \cite[Theorem 6.14 and Sections 7.3--7.6]{GPSN}. The network determines the crossing for every assignment to the marked sites. To implement the thinning, attach independent uniform labels to the proposals. The acceptance thresholds converge uniformly to \(2|\lambda|f/(Tc_4)\), and almost surely none of the finitely many limiting labels equals its threshold. Thus the truncated crossing probability converges. Multiple proposals at an individual important site in the equivalent Poisson construction have probability tending to zero in total: the expected number of important proposals is bounded for fixed \(\epsilon\), and a second proposal costs \(O(\widehat r_a)\).

If the truncated and full crossings differ, inserting the omitted accepted proposals one at a time produces a pivotal site \(v\in K\). Some recoloring of the homogeneous proposals then gives four arms from \(v\) to distance \(d\), although its initial arms did not reach \(C\epsilon\). The latter follows because an arm configuration reaching \(C\epsilon\) meets the outer boundary of the site's tiling annulus. These arm events ignore the proposal at \(v\). Summing \cite[Lemma 8.5]{GPSN} over \(O_K(a^{-2})\) sites, with the additional independent factor \(q_a\), bounds the error by
\[
 C_{K,d,T} a^{-2}q_a\epsilon^2\alpha_{4,\mathrm{sq}}^a(a,C\epsilon)
 \le C'_{K,d,T}\,\epsilon^2/\alpha_4^a(\epsilon,1).
\]
The right side is \(O(\epsilon^{2-\beta})\) for the exponent \(\beta<2\) fixed above. Removing the cutoff gives the unique limit for each \(\lambda\).

Finally Russo's formula gives \(p_a'(0)=(r_a/\widehat r_a)\Ex\mu_a^Q(f)\), where \(\mu_a^Q\) assigns \(\widehat r_a\) to each site pivotal for the crossing of \(Q\). The interior second-moment bound and \cite[Theorem 1.1]{GPSP} give the limit \(c_4^{-1}\Ex\mu^Q(f)\). It is positive: on a smaller disk where \(f\) is bounded below, separated four arms extend to their designated sides at a uniformly positive cost. Summation over its sites gives a strictly positive lower bound for the derivative.
\end{proof}

\begin{corollary}\label{cor:bias}
The Taylor series has a mesh-uniform positive complex radius. About any real center \(|\lambda_0|\le L\), the same conclusions hold with constants depending on \(L\) and \(f\).
\end{corollary}
\begin{proof}
At zero the geometric bound gives a tail \(C_0(B|\lambda|)^{m+1}/(1-B|\lambda|)\) through degree \(m\). At a real center the coefficient uses the \(k\)-fold alternating filling difference on \(S\), bounded by \(2^k\). Screening still applies on disjoint annuli. Couple the biased product law to critical sampling by independently marking each cell with probability \(1-e^{-Tr_a}\ge2Lr_a\|f\|_\infty\) for small \(a\), then choosing its new occupation probability to achieve the desired marginal. The probability that some recoloring of marked sites gives four arms is bounded by \(C_T\alpha_4^a(s,t)\) by the marked-site estimate in \cite[Lemma 8.4]{GPSN}, with the normalization of Lemma~\ref{lem:near}. Disjoint annuli are independent in the biased product measure. Thus the preceding proof changes only the exponential constants.
\end{proof}
\section{Density generation and planar boundary conditions}\label{sec:banks}
To prescribe a connection we can draw an open region between the banks and surround it with closed regions. The remaining task is to produce that experiment using density insertions. We start with the two scalar fields that change a local occupation law.

Write \(x=5/48\) and \(y=5/4\) for the density and thermal dimensions. The scalar \(\E\) is the normalized small closed-disk response of \cite[Theorems~4.3--4.5]{II}. The scalar \(L_\ell\) is the finite part of a density collision at reference length \(\ell>0\) constructed in \cite[Theorem~5.1]{III}. With midpoint zero, a fixed unit direction \(e\), protecting radius \(d\), and \(r<d\), \cite[(5.8)]{III} gives
\begin{equation}\label{eq:pair}
 \begin{aligned}
 Q_r&:=r^{2x-y}\{\Phi(-re/2)\Phi(re/2)-r^{-2x}\id\}
 =\kappa\log(d/r)\E+L_d+\epsilon_r,\\
 \|\epsilon_r\|_{d,*}&\le C d^{-y}(r/d)^\eta(1+|\log(r/d)|),
 \end{aligned}
\end{equation}
for some \(\eta>0\), with \(\kappa>0\) and the indicated fixed-cut norm. In what follows \(W\) is the closed span in \(X\) of all density words with support strictly inside the cut.
\begin{lemma}\label{lem:genE}
Both \(\E\) and \(L_\ell\) are limits of density words. Their products in disjoint protected disks belong to \(W\).
\end{lemma}
\begin{proof}
Take \(A_r=(Q_{r/2}-Q_r)/(\kappa\log2)\). Subtraction in \eqref{eq:pair} bounds \(\|A_r-\E\|_{d,*}\) by a constant times the same error. Then \(Q_r-\kappa\log(d/r)A_r\) tends to \(L_d\), since any fixed power of the logarithm times \((r/d)^\eta\) tends to zero. The reference rule \(L_\ell=L_d-\kappa\log(\ell/d)\E\) gives every \(\ell\). At disjoint cuts use Lemma~\ref{lem:sew} on the telescoping difference of products of the approximants.
\end{proof}

\subsection{From one biased cell to a thermal insertion}
We first determine the field that the exterior sees if the probability at a single cell is changed. A distant connection between two marked sites measures the strength of that field.

\begin{proposition}[Single-site calibration]\label{prop:alignment}
There is a constant \(c_{\rm th}>0\) such that, for \(k\) distinct sites tending to \(z_1,\dots,z_k\),
\[
 \alpha_4^a(a,1)^{-k}V_a(S)
     \longrightarrow c_{\rm th}^{\,k}[\E(z_1)\cdots\E(z_k)] .
\]
Convergence is in the protected boundary norm and is uniform on compact separated configurations. The assertion holds with finitely many fixed density roots in disjoint protective disks away from the bias.
\end{proposition}
\begin{proof}
Write \(u_{a,z}^r\) for the signed row at radius \(r\) about \(z\) obtained by weighting one critical cell by \(2\omega-1\). Its total mass is zero. Screening gives \(\|u_{a,z}^r\|\le C\alpha_4^a(a,r)\). For two fixed radii \(r<d\) use the neutral part of \cite[Theorem 5.6]{III}. In its notation the normalized transfer on zero-mass rows is the rank-one map \(\ell_r^a\otimes e_d^a\) plus an operator of norm \(C(r/d)^{\delta_E}\), for some \(\delta_E>0\); its scalar factor is \(\alpha_4^a(a,d)/\alpha_4^a(a,r)\). The scalar alignment identifies the output direction \(e_d^a\) by its response to the normalized two-density probe \(\phi_d\) with roots at \(z\pm2d\). Its value on \(\E\) is \(2^{-5/12}\C d^{-5/4}>0\), where \(\C=|w-z|^{5/2}\langle\E(z)L_\ell(w)\rangle\) is the scalar amplitude of \cite[(5.85)]{III}. Thus after division by \(\alpha_4^a(a,1)\) and calibration against this probe the error has mesh upper limit bounded by \(C_d(r/d)^{\delta_E}\). We keep \(d\) fixed and apply mixing only after the source has reached the mesoscopic radius \(r\).

Fix one reference cut and use the ratio of the probe values there as the coefficient \(c_a\). At any two fixed cuts, propagate first to a common larger cut and apply the same probe. Exact propagation of the source and compatibility of the thermal representatives give coefficients differing by \(o(1)\), upon taking the mesh upper limit and then \(r\downarrow0\). Translation of the reference configuration handles sites in the bulk. The upper bound on \(c_a\) follows from screening and the positive denominator. For a lower bound, require two open arms of the cell to reach the private disks of the two probe roots, and two closed arms to keep their components distinct up to that cell. Four separated landing gates and corridors at fixed scales have a positive extension probability by the box-crossing bounds used in \cite[Sections 5--6]{III}. In each private disk a one-arm event attaches the root. Its probability cancels the density normalization up to a fixed positive factor. On this event the cell is pivotal for the two-root connection. All other pivotal contributions have the same sign by monotonicity. Hence \(0<c\le c_a\le C\).

For separated sources apply this estimate in disjoint disks at a common positive radius and telescope the product, using Lemma~\ref{lem:sew}. Compactness of the center configurations and the uniform local estimates give uniformity. A further density root contributes at most \(c_\Phi\Prob(A_j)/\pi_a\) in its private disk, where \(A_j\) is attachment to the disk boundary and \(\pi_a\) is the one-arm normalization of Section~\ref{sec:states}. These disks can be reserved before screening: if a root fails to attach its odd component closes and contributes zero. On attachment its boundary row has mass one before the factor \(\Prob(A_j)/\pi_a\). Independence of the private disks gives a bounded product of factors. The same argument applies to the tree and collision-strip bounds by decreasing \(R\) below the common buffer.

Take the square \(Q\) and the bulk weight \(f\) of Lemma~\ref{lem:near}. On a subsequence with \(c_a\to c'\), the one-site estimate just proved and the Riemann sum on the compact support of \(f\) give
\[
 \lim_{a\downarrow0}p_a'(0)=
     2\rho c'\int_Q f(z)\E(z)(Q)\,d^2z ,
\]
where \(\rho\) is the number of lattice sites per unit area at mesh one. The factor two comes from differentiating the Bernoulli weight at \(1/2\). The left side has the same strictly positive value on every subsequence by Lemma~\ref{lem:near}. Since \(0<c\le c_a\le C\), the fixed integral is positive. Thus $c_a$ converges to $c_{\rm th}$.
\end{proof}

\subsection{Prescribed colors and exploration at a boundary}
A region biased strongly toward one color can carry a macroscopic connection. To compare this experiment with a prescribed boundary condition we must keep track of every connection that changes near an edge of the region.

A prime end specifies the side from which a boundary contact is approached. In particular the two banks of a slit keep separate identifiers. We use a fresh protecting collar so that the boundary to be moved is separated from every incoming or outgoing cut on which a record will be attached or read.

\begin{lemma}[Boundary comparison before attaching the input]\label{lem:chart}
Fix a good compact of the marked domains of Lemma~\ref{lem:regular}, with a bound on the number of boundary color changes and a positive lower bound on their angular separation. Use disk coordinates for the simply connected domain before removing its protected interior holes. Keep all incident bank labels. At fixed finite starts the joint geometric terminal observations have the marked limits of Theorem~\ref{th:core}. In a boundary half-annulus missing the protected data, the mesh upper probabilities for a sampled arm and for three alternating sampled arms between chart scales \(s<t\) are at most
\[
        C_\zeta(s/t)^{1/3-\zeta},\qquad C_\zeta(s/t)^{2-\zeta},
            \qquad 0<\zeta<1/3 .
\]
At a round protecting circle in the original lattice coordinates the three-arm upper bound is \(C(s/t)^2\) in the fixed-scale mesh limit.

Carry the boundary word to the parallel contour of disk radius \(1-h\). Set aside disjoint endpoint windows of angular radius \(u\) and take \(h\) sufficiently small at fixed \(u\). Couple the two fillings on their common cells. Let \(\mathcal K_a\) denote the marked data at mesh \(a\) in this compact family. For \(\tau\in\mathcal K_a\), write \(K_a^\tau,K_{a,h}^\tau\) for the corresponding record kernels on the same protected cuts, with corresponding displaced banks given the same identifiers. An incoming cut may have arbitrarily many lattice ports. Uniformly on the good compact,
\begin{equation}\label{eq:chart-kernel}
  \limsup_{a\downarrow0}\ \sup_{\tau\in\mathcal K_a}
        \|K_a^\tau-K_{a,h}^\tau\|_{1\to1}
  \ \le\ 2\bigl(C_{u,\zeta}h^{1-\zeta}
                   + C_\zeta u^{1/3-\zeta}\bigr).
\end{equation}
Here the constants may depend on the compact and the protective gaps. The window term is absent on a monochromatic boundary. The same estimate holds for a regular parallel graph at depth comparable to \(h\), using tiles with comparable width and depth as in \cite[proof of Theorem 11.1]{III}. The estimate holds for ordered intermediate fillings of a constant-color strip under the monotone coupling. It persists after attaching any contractive exterior on the outgoing cut.
\end{lemma}
\begin{proof}
\emph{Local arm probabilities.}
Fix a complete protected transcript. Its unexplored cells have their critical product law by \cite[Lemma 8.1 and Theorem 8.4]{I}. Fill the incoming holes solely to define the coordinate. Every half-annulus used for the arm estimate is disjoint from those holes. Its sampled arm event has the same marginal as in the unperforated domain, since its paths are required to stay inside the half-annulus. In a simply connected chart use \cite[Lemma 11.2]{III}. That lemma bounds crossings on the original lattice by cutting a quadrilateral out of the chart with radial margins. The one-arm estimate uses its crossing probability. For three arms the exploration in this auxiliary quadrilateral has ordered visits to its outer, inner and outer sides. The marked disk-coordinate convergence of \cite[Theorem 7.2 and Lemma 7.3]{I} and the comparison with a regular half-annulus in \cite[Lemma 11.2]{III} give the stated exponents \cite[Theorem 3]{SW}. For the finite list of fixed geometric observations, Theorem~\ref{th:core} applies with the named hole and all banks kept separate.

For the outward exploration in Proposition~\ref{prop:force}(c), the chart is based at infinity in the exterior of the revealed hull. The required arm events can be tested in bounded domains on the original lattice. The hull contains a fixed disk about zero and lies in another fixed disk. Inversion consequently puts the geometric domain in a bounded disk with a protected reference disk about zero. The images of its original cells have diameter \(O(a)\), since the inversion pole is in the hull. The cell-diameter and filled-cap construction in \cite[proof of Lemma 7.1, (7.4)]{II} applies to this geometric embedding because the length--area bound uses only the maximal cell diameter, the protected reference disk and the area of the unit disk. Thus the chart images of the cells have vanishing diameter. Cap frontiers drawn along actual cell edges approximate fixed crosscuts with their corner prime ends, using the angular margins in that proof. Work in a larger chart cap about the boundary point, disjoint from the image of infinity. To bound its physical extent, suppose the hull is in \(B(0,R_*)\) and write \(F_a\) for the disk map based at infinity. Schwarz's lemma applied to \(w\mapsto F_a(R_*/w)\) gives \(|F_a(z)|\le R_*/|z|\) for \(|z|>R_*\). At fixed \(s,t\) the buffered quadrilateral contains an interior reference disk along a subsequence by local convergence and nondegeneracy of the inverse maps there. The quadrilateral cut out by these edges is therefore a bounded marked domain on the original triangular lattice. Its limiting conformal shape is the chosen chart quadrilateral by the cap construction. Applying the preceding one- and three-arm argument to this physical quadrilateral proves the same estimates. This uses inversion for the marked geometry alone. For a native round circle the fixed-scale flattening and the half-plane three-arm estimate with exponent exactly two are \cite[Sections 4.2 and 8.2, derivation of (8.4)]{I} and \cite[Proposition 17, Section 4.6 and Theorem 24(2)]{Nolin}, on either sampled side.

\emph{A change in the entire partition.}
On a common sample retain the individual active banks and every open contact facing a protected cut. At a hole awaiting an input, retain each incident contact on the sampled side separately, together with its incidence at the seam. Include the outgoing contacts in the same way when an outgoing cut is present. Occupations at these cuts are shared in the coupling. Form the connection partition of this entire list before attaching the input or any exterior wiring. Its size at a fixed mesh is finite.

Use the lattice tile moves of \cite[Lemma 11.3]{III}, with a common divider for neighboring tiles. Away from the endpoint windows choose a local outer scale smaller than the distance to all other color changes and protected cuts. It may depend on \(u\). Suppose an open move changes the partition. The material added to the open bank has joined it to a component carrying a terminal previously disconnected from that bank. Follow that component's sampled branch out of the tile neighborhood. In the local quadrilateral its two sides face the open flanks of the bank. An open crossing from either side to the corresponding flank would already have joined the terminal to the bank. Duality gives a sampled closed arm on each side of the sampled open branch. For a closed move that breaks a connection, use the two surviving terminal branches in the configuration after the move. A sampled closed arm separates them, since an open crossing between them would preserve the connection. This gives the other three-arm order. The two transverse cuts and the fixed radial margins of \cite[Lemma 11.3]{III} keep these three arms in the sampled cells. For an ordered intermediate filling on a constant-color piece its partition lies between the two extremal partitions in refinement order. Agreement of the extrema gives agreement throughout.

At a window there is just one incident open bank. A change visible away from the window requires a component to reach it through sampled cells from a fixed positive distance. Repeated attachment to that same bank gives the same terminal identifier. Other bank changes and the protected cuts are separated from the window at this scale. This is the one-arm event in \cite[Lemma 11.3]{III}. Thus a discrepancy \emph{anywhere} in the retained partition implies an arm event in one of \(O(h^{-1})\) tiles or in one of the bounded number of windows. The two transverse cuts are reached before a witness can use a protected port, so the implication holds with every port present. Its probability bound involves the number of tiles and windows alone. Summing their arm probabilities gives \(C_{u,\zeta}h^{1-\zeta}+C_\zeta u^{1/3-\zeta}\). Uniformity at fixed \(h,u\) follows by extracting a marked-convergent subsequence from any violating sequence and applying the local quadrilateral comparison there. This proves the asserted mesh upper bound with the supremum inside the limit.

\emph{Attaching records.}
If the retained partitions agree, identifying ports according to any given input, adding its bits modulo two, and evaluating closed blocks of odd parity give identical outputs in the two experiments. On disagreement the two output basis rows, each possibly zero, differ by at most two in variation. Thus each column difference has norm at most twice the probability of a partition discrepancy. The induced \(\ell^1\) norm is the supremum of the column norms, proving \eqref{eq:chart-kernel}. A subsequent restoration or observation is contractive by Lemma~\ref{lem:sew}. The arm events in the tile and window estimates use cells outside the private root disks. Independence gives the fixed multiplicative factor of Proposition~\ref{prop:alignment} when separated normalized roots are included.
\end{proof}

There is a corresponding finite-net statement for regular boundary geometries on common protected input and output cuts. Fix a compact family of marked analytic contours with uniform boundary charts, positive separations and fixed incidence. For any \(\epsilon>0\) there are finitely many geometries \(\gamma_j\) in the family such that
\[
 \limsup_{a\downarrow0}\sup_\gamma\min_j
       \|K_a(\gamma)-K_a(\gamma_j)\|_{1\to1}\le\epsilon .
\]
Indeed, in a tubular chart, sufficiently close contours are normal graphs between two parallel offsets of depth \(b\) on either side of a reference contour. Enclose corresponding endpoints in common \(u\)-windows. On each remaining open arc, force the inner and outer envelopes to obtain the two extremal partitions under the common coupling. Inclusion reverses for a closed arc. Treat one arc at a time, with common transverse dividers ending inside the windows. A discrepancy between the envelopes has the three-arm witness of the proof, with tiles of width \(O(b)\). In each window a change needs the same single sampled arm, since the two endpoint positions are within that window. For fixed incidence there are only finitely many arcs and contours to compare. Choose \(u\) and then \(b\) to make the summed error smaller than \(\epsilon\), and choose the marked neighborhoods to fit these offsets and windows. Compactness gives a finite subcover. The estimates are uniform there by the same subsequence argument. For moving local coordinates take the common input cut inside its protective buffer before comparing the two kernels.

Here and below an outer shield is a reserved fresh collar together with its protected exploration. On its good transcripts the number of active banks on the boundary being moved is bounded at the chosen cutoff. Formula~\eqref{eq:chart-kernel} allows any number of ports on the separate protected input.

\begin{proposition}[Boundary forcing and outward exploration]\label{prop:force}
The following estimates hold for the critical model and the cell biases of Proposition~\ref{prop:alignment}.
\begin{enumerate}[label=(\alph*),nosep]
\item The normalized response of finitely many biased sites with separated limits is given by Proposition~\ref{prop:alignment}, including its protected-root extension.
\item Biases of magnitude \(L\) on finitely many separated smooth bodies of designated signs approximate the prescribed colors in complete-record variation. At fixed boundary displacement \(h\), endpoint window \(u\), and outer good cutoffs the mesh upper error is at most
\[
 2q_L(h)+2b_{\rm out}+C_{u}h^{1-\zeta}+C u^{1/3-\zeta}.
\]
Here \(q_L(h)\to0\) at fixed \(h\), \(b_{\rm out}\) is the outer bad probability, and the constants may depend on the fixed geometry and good cutoffs. The window term is absent for a closed monochromatic boundary. The estimate also applies to finitely connected bodies with separated boundary components.
\item For fixed radii \(r_0<r_1\), the outward exploration from arbitrary planar records at \(r_0\), protected at \(r_1\), has probability at most \(Ce^{-cm}+Cd/L_*+o_a(1)\) of more than \(m\) tips or of a pair closer than \(d\), with \(L_*=\min((r_1-r_0)/4,r_1/4)\). After a further fixed collar its good outputs are uniformly approximated by finitely many regular colored preparations. With a named incoming hole the approximation holds before attaching the input, as an estimate on maps acting on the planar records.
\end{enumerate}
\end{proposition}
\begin{proof}
For (b), erode each body by \(h\). In the intervening shell require circuits of the designated color, one along each boundary component. In a body with holes also require a connected network of that color joining the circuits, using overlapping rectangles in the body of widths fixed at this \(h\). Failure entails an opposite-color crossing of one of finitely many fixed rectangles by planar duality; Lemma~\ref{lem:near} makes its probability at most \(q_L(h)\). For a closed body the circuits shield its core. For an open body, reroute any exterior connection using the core through the surrounding open circuit or, with holes, through the connected network. Forcing the remaining core to the designated color therefore preserves the record on this event, including root terminals in separate critical chambers.

Charge the failure of the shielding circuits and their joins before making the shell comparison. With the cores forced, use the unconditioned common uniform cell variables in the shells. Then vary the shells one at a time, holding other bodies fixed. The intermediate open partition is between the partitions for a critical shell and a wholly forced shell in refinement order, with the order reversed for a closed body. On a constant-color arc a discrepancy at a distant terminal requires three arms from the moving strip, two of one color kept apart by one of the other. This follows by following the two newly joined paths to their last contacts with the strip; a path of the complementary color lies between them in the configuration with the join removed. Duality handles a lost join. Cover the arc away from endpoints by \(O(1/h)\) intervals of length \(h\). At a color change a discrepancy needs at least one path from its \(u\)-window to the protected terminals. In smooth boundary charts the physical offsets are regular parallel graphs of comparable depth. Apply the tile and window estimates of Lemma~\ref{lem:chart} in a finite cover, with a buffer from the other bodies and cuts. This gives the two powers in (b). Use the common good outer shield to restore full records and charge at most twice the bad probability. Private root disks contribute the bounded factors in Proposition~\ref{prop:alignment}. The one-site derivative estimate at biases bounded by \(L\) also gives
\[
 \|g_a(\lambda;f)-g_a(\lambda;\tilde f)\|_1
       \le C_{L,K}|\lambda|\|f-\tilde f\|_{L^1}
\]
for cell averages of uniformly bounded profiles with protected supports. Indeed interpolate the profiles, sum the absolute single-cell derivatives, and use \(r_a\alpha_4^a(a,1)=a^2\). This permits indicators of bodies and bounded Borel profiles by smooth approximation; a rooted comparison multiplies the bound by a fixed constant.

For (c), start every color change at the inner circle with its own label. Follow an interface by revealing the next cell only when its color is needed. Freeze its final edge just before the next query would enter the protected exterior. When a traced prefix cuts off a bounded component, reveal that component and add its actual connections to the partition. Retire paired starts and continue in the component containing the exterior. There are finitely many sites and no traced oriented edge is traced twice. Each cut adjoins the known hull and each discarded complementary component is filled, so the exterior remains simply connected on the sphere. Replay of any transcript imposes conditions only on the queried cells; all the others are independent and fair. Take equivalence closure with the source partition, sum bits within each block, and kill precisely the odd blocks that disappear. Attaching the residual exterior with this information gives the original row exactly by Lemma~\ref{lem:sew}.

Each surviving interface crosses a fixed intermediate annulus. Its sampled open bank can be shared by at most two neighboring boundary interfaces when the crossing bank paths are chosen along their sides as in \cite[Section 8]{I}. A fixed fraction of the starts thus supplies disjoint open paths. The box-crossing bound and the disjoint-occurrence inequality give \(Ce^{-cm}\). Two final tips less than \(d\) apart have distinct backward prefixes through a half-annulus between scales \(Cd\) and \(cL_*\) on the inner side of the protecting circle. The two exposed sides and an intervening opposite bank give three disjoint alternating arms there, all sampled beyond the source. The \(O(r_1/d)\) possible windows and the native three-arm bound give \(Cd/L_*\), with the radii fixed. The estimates are independent of the inner partition.

Invert around the center solely to describe the remaining geometry. The inverted domains contain a common disk and lie in a fixed larger disk. Each surviving end has a microscopic access path from the protecting circle; on the good set the accessible-mark estimate of \cite[Section 8]{I} separates their normalized prime ends. Normalized inverse disk maps are compact on smaller disks. Trim at disk radius \(1-h\), leaving angular windows of radius \(u\) about the marks. Keep the outgoing cut behind a further fixed collar. Apply \eqref{eq:chart-kernel} on the good family to the original and trimmed boundaries, retaining the same identifiers on both. Its bound already controls the outgoing variation and also applies after common outer restoration. We first take this comparison at fixed \(h,u\); conformal change of coordinates does not transport a finite triangular lattice. At fixed trimming the resulting analytic curves form a compact family, and there are finitely many color words, partitions and parity assignments. The regular finite-net consequence of Lemma~\ref{lem:chart} applies at these fixed cutoffs, also in operator norm if a protected hole remains unfilled. For decorated states its representatives are fixed geometric generators by Definition~\ref{def:space}, with mesh limits given by Theorem~\ref{th:core}. For an arbitrary initial word, run the outward exploration for its basis record first. Only the active labels on the residual boundary enter the good-family cutoff. Retain their induced partition and bits, including the bit of a single open bank on a monochromatic boundary. Every original contact still relevant to a subsequent join is accounted for by the transcript or by its incident active bank. If a separate input hole is left open, keep its protected seam contacts separate as in Lemma~\ref{lem:chart}. For each basis input the two bad-event probabilities and the trimming error have the same upper bounds. Assign each good output to a representative of the finite net. The coefficient of that representative is a subprobability weight and may depend on the basis input. Linear extension of these coefficients gives a common finite-rank approximation on signed rows. For a signed input \(\mu\) both the error and the sum of absolute mixture coefficients are consequently bounded by their unit bounds times \(\|\mu\|_1\). In particular for the annular transfer \(K_a\), given \(\epsilon>0\) the fixed net rows \(G_1,\ldots,G_J\) and their linear coefficient maps satisfy
\[
  \left\|K_a\mu-\sum_{j=1}^J\ell_{j,a}(\mu)G_j^a\right\|_1
       \le(\epsilon+o_a(1))\|\mu\|_1,\qquad
  \sum_j|\ell_{j,a}(\mu)|\le\|\mu\|_1 .
\]
The same mesh and the same finite list work for every planar input.
\end{proof}

\paragraph{A criterion for incoming lattice rows.}
Let \(\sup_a\|\mu_a\|_1<\infty\), put \(y^a=K_a\mu_a\) after a fixed positive collar, and suppose that \(Q_U^a y^a\) has a limit for each fixed norming observation \(U\) of Proposition~\ref{prop:norm}. Then these limits specify a unique \(x\in X\). For every \(g\in\mathcal G\),
\[
                 \lim_{a\downarrow0}\|y^a-g^a\|_1=\|x-g\|_* .
\]
In particular, choosing \(g\) close to \(x\) approximates the lattice rows in their full outgoing norm.

To prove this, choose a finite net in Proposition~\ref{prop:force}(c) for each error \(2^{-j}\), allowing for the uniform input bound. From any sequence of meshes extract a common subsequence along which all its coefficient vectors converge, using their boundedness in finite dimension at each accuracy. Let \(w_j\in\mathcal G\) be the combination with the limiting coefficients of the \(j\)th net. Along the subsequence \(\limsup\|y^a-w_j^a\|_1\le 2^{-j}\). Since mesh norms of fixed core combinations converge by Proposition~\ref{prop:norm}, \(\|w_j-w_l\|_*\le2^{-j}+2^{-l}\). Their limit \(x\) has the prescribed observations by contraction, and these determine \(x\) by the norm formula. For any fixed \(g\), the mesh distance to \(g^a\) differs in upper limit along this subsequence from the distance of \(w_j^a\) to \(g^a\) by at most \(2^{-j}\), with the same bound for the lower limit. Let \(j\) tend to infinity. Every initial mesh sequence has such a subsequence and yields the same answer, proving the claim.

\begin{proposition}\label{prop:thermalgen}
Every finite real thermal bias with a bounded Borel bulk profile, taken by cell averages, gives a state in \(W\). Its dependence on the bias parameter is real analytic. The limiting colored bodies also give states in \(W\), including the prescribed protected roots.
\end{proposition}
\begin{proof}
First take \(f\) smooth. At fixed degree \(k\), remove configurations of sites closer than \(\epsilon\). The remaining Riemann sum converges on compact sets by Proposition~\ref{prop:alignment}, and the omitted part is \(O(B_1^k\epsilon^{2-\beta})\). If \(\rho\) is the lattice-site density at mesh one, the limiting coefficient of \(\lambda^k\) is
\[
 \frac{(2\rho c_{\rm th})^k}{k!}
 \int_{K^k}\prod_i f(z_i)\,[\E(z_1)\cdots\E(z_k)]\,d^2z_1\cdots d^2z_k .
\]
This is an improper norm integral of separated states in \(W\) by Lemma~\ref{lem:genE}. The geometric degree bound passes the sum to the limit near zero. To continue along a finite real interval, Corollary~\ref{cor:bias} supplies a common positive radius about all real centers. At an interior center of a disk already reached, Cauchy's formula on a smaller circle passes each Taylor coefficient to its limit in the common-row comparison (equivalently use uniform difference quotients and the uniform next-derivative bound). Its derivatives are limits of differences of states in \(W\). Use the new uniform Taylor tail to extend by a fixed fraction of the radius and take finitely many steps. For a bounded Borel profile use the \(L^1\) comparison in Proposition~\ref{prop:force} at real parameters. On the quotient of bounded mesh-row families by families tending to zero in norm, Corollary~\ref{cor:bias} gives a uniformly convergent Taylor expansion at every real center. Its values on the real interval lie in the closed embedded copy of \(W\), so its derivatives there also lie in \(W\). The same argument applies with protected roots by Proposition~\ref{prop:alignment}. For the forcing limit take the mesh limit first. Hold the good cutoffs and windows fixed while \(L\to\infty\), then send the strip width \(h\) to zero with the windows fixed, shrink their width \(u\) to zero, and exhaust the outer shield. Closedness and (b) give the assertion.
\end{proof}

\begin{theorem}[Planar generation]\label{th:gen}
The closed span \(W\) of the finite density words equals \(X\).
\end{theorem}
\begin{proof}
For a single unit lattice root at \(z^a\), the round one-arm ratio gives
\(\Prob_a(z^a\leftrightarrow\partial B(z,s))/\pi_a\to s^{-5/48}\) for fixed \(s>0\) \cite[(11.3)]{I}. For the field \(\Phi\) multiply this limit by \(c_\Phi>0\). The pair estimate used to generate the thermal sources is \eqref{eq:pair}, and Proposition~\ref{prop:force} provides the boundary comparison.

Realize a prescribed planar bank partition by disjoint open trees thickened to smooth bodies, separated by closed guards. To construct the trees, join the ports of each block by a plane tree in its complementary face; the noncrossing condition permits this recursively, starting with innermost blocks. Keep a positive endpoint window until after forcing. Put a small critical circular chamber of radius \(s_B>0\) inside the open body of each block \(B\) required to have odd parity, with one unit lattice root at its center. Figure~\ref{fig:chamber} shows one such chamber. If its root fails to attach it closes as an odd component and the row is zero. If it attaches it adds exactly one bit to that body. All contacts of a chamber already lie in the same open body. Independence in disjoint chambers gives the desired decorated state multiplied by the product of the attachment probabilities divided by \(\pi_a\), one factor per chamber. The lattice contact convention places each probability between one-arm probabilities at radii \(s_B\pm O(a)\); squeezing first between fixed radii \(s_B\pm h\) gives the positive limit \(s_B^{-5/48}\). Divide by the finite product of these limits. Proposition~\ref{prop:thermalgen} and endpoint regularization in Proposition~\ref{prop:force} give the finite decorated preparations in \(W\).

For a core input row \(\mu_a\) with \(\limsup_a\|\mu_a\|_1\le B\), fix an error \(\delta>0\). Explore the fresh annulus outward. On good transcripts use a finite \(\delta\)-net of the collared decorated preparations furnished by Proposition~\ref{prop:force}(c); for each geometry the number of partitions and bit assignments is finite. Assign a transcript its net representative, and discard the bad transcripts. For a basis input the coefficients are probabilities of disjoint events with sum at most one; for a complex input their absolute sum is at most \(\|\mu_a\|_1\). Choose the two shielding cutoffs, then the endpoint windows, then the trimming displacement and finally the mesh, so that the final error is at most \((2\delta+o_a(1))\|\mu_a\|_1\). The finite net therefore admits a subsequence along which all its coefficients converge. Each fixed finite observation of the core state then differs from the same finite linear combination in \(W\) by at most \(2\delta B\). Proposition~\ref{prop:norm} gives this bound in \(X\); let \(\delta\downarrow0\). Density of the core proves the theorem.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\fill[teal!17] (0,0) circle(1.05);
\fill[teal!17] (.55,-.19) rectangle (3,.19);
\draw[teal!60!black] (1.02,.19)--(3,.19) (1.02,-.19)--(3,-.19);
\filldraw[fill=white,draw=teal!60!black] (0,0) circle (.52);
\fill (0,0) circle(2pt);
\draw[->] (.05,.02)--(.46,.08);
\draw[thick] (3,-.72)--(3,.72);
\draw[teal!70!black,line width=3pt] (3,-.19)--(3,.19);
\node[left] at (-1.13,0){critical chamber};
\node at (1.8,.55){forced open body};
\node[right] at (3.16,0){bank};
\end{tikzpicture}
\caption{One density in a critical chamber prescribes odd parity on a chosen open block. The attachment probability gives a scalar factor that can be divided out before sewing.} \label{fig:chamber}
\end{figure}

\subsection{Circuit, quadrilateral and sign observations}
Conditioning on a crossing changes the whole boundary law. Its probability alone gives only one number. The approximation above recovers the law that can subsequently be joined to any exterior.

\begin{corollary}\label{cor:cyl}
Let an uncolored event of positive limiting probability in an unmarked critical sample be determined by a finite family of regular crossing and connection experiments strictly behind the outer collar, as in Definition~\ref{def:space}. Its conditional outgoing law belongs to \(W\) and can be approximated within \(\epsilon\) by a density combination of norm at most \(1+\epsilon\). Uncolored local weights extend by \(L^1\) completion. Local sign weights with the joint second-moment limits of \eqref{eq:L2} extend by \(L^2\) completion.
\end{corollary}
\begin{proof}
For a closed circuit surrounding a fixed hole in a buffered annulus, explore from the hole up to the innermost such circuit. On success all queries are on or inside the selected circuit, so conditional on its transcript the exterior is fresh. Replacing its hull by a closed body preserves every exterior connection. At mesh \(a\) the conditional law is therefore the convex combination of these hull rows with their conditional transcript probabilities. The good outer shield is independent of the inside exploration. In an inverted normalized disk trim each hull at radius \(1-h\), using the no-endpoint case of Proposition~\ref{prop:force}. At fixed \(h\) choose a finite net of analytic hulls before passing to the mesh limit. Their mixture weights lie in a compact simplex. Every limiting convex combination belongs to \(W\), and its error is bounded by the trimming and net errors. Averaging a bound uniform in the selected circuit uses weights of sum one. If \(p\) is the probability of the circuit, the complementary open radial crossing has row \((\id-pg)/(1-p)\), where \(g\) denotes the circuit-conditioned state and the vacuum has the same outer collar.

For several quadrilaterals, read the uncolored source in a common inner disk, evaluate their joint Boolean event there, and use the actual inherited partition in the outward exploration. This works for overlapping quadrilaterals as well. On each successful transcript the preceding net construction again has nonnegative coefficients of sum at most one. Equivalently one can apply the uniform kernel of Proposition~\ref{prop:force}(c) to the conditioned source law. The target is a probability row; its norm and the triangle inequality give the claimed bound on approximants. At finite mesh \(\|JF-JG\|_1\le\Ex|F-G|\) for uncolored weights, which proves the first extension on the sigma-field generated by the admitted local cylinder events.

For \(m\) named signs any finite function has the expansion \(f(s)=\sum_{\epsilon}\widehat f(\epsilon)\prod_{i=1}^m s_i^{\epsilon_i}\), where \(\epsilon_i\in\{0,1\}\) and \(\widehat f(\epsilon)=2^{-m}\sum_s f(s)\prod_i s_i^{\epsilon_i}\). Upon a later merger, exponents add modulo two. Each term is a decorated preparation by Theorem~\ref{th:gen}. Finite sums with geometric cylinder coefficients give the simple sign weights; \eqref{eq:L2} gives the extension to their quadratic-mean closure. Even positive normalized sign weights can have variation exceeding one. For a single designated cluster the weight \(2\mathbf1_{\{s=+1\}}=1+s\) gives an even row of mass one and an odd row of mass equal to the probability of reaching the cut. They have disjoint support.
\end{proof}
The local support of the approximating words can be kept in any fixed neighborhood containing the explored hulls and their buffers. In particular, given an interior preparation \(x\) and a collar \(s>0\), apply Theorem~\ref{th:gen} on the intermediate circle after the first half of that collar. The remaining \(P_{s/2}\) propagates its approximants contractively to \(P_sx\); their norms on the intermediate circle can be chosen at most \(\|x\|+\epsilon\).

\part*{Part II. Conformal structure and completeness}
\addcontentsline{toc}{part}{Part II. Conformal structure and completeness}
\section{Ward identities on a circle}\label{sec:ward}
A small change of shape can be measured by inserting the stress tensor around the part of the sample that moves. To change shape twice, we must keep the boundary record after the first insertion. We recover that record by varying the planar closure of each finite set of marked banks.

The stress fields \(T,\bar T\) are the two spin-two angular coefficients of a small closed ellipse, normalized as in \cite[Theorem~9.1 and Appendix~A]{I}. The odd thermal--density coefficient \(\Psi\) is the subleading angularly averaged mixed collision field of Papers II and III \cite[Theorems 4.10--4.11]{II}\cite[Theorem 18.1]{III}. A Ward identity specifies the change of a correlation under a local holomorphic vector field by integration of \(T\) against that vector field, and likewise for \(\bar T\). A primary of weights \((h,\bar h)\) has singular stress terms \(hF/(w-z)^2+\partial F/(w-z)\) and their barred counterparts. These terms fix our conventions for modes below.
\begin{theorem}[Finite-boundary Ward identities]\label{th:ward}
Use the local field prescriptions of Papers~I--IV, with fixed ellipse parameter, and the geometric space of Definition~\ref{def:space}. Let \(F=[\prod_i A_i(z_i)]\) be a separated word in \(\Phi,\E,L_\ell,T,\bar T\) inside a protected cut. Its holomorphic weights in this order are \(5/96,5/8,5/8,2,0\). The barred weights interchange the last two entries. If \(\Gamma\) is a positively oriented interior contour separated from the sources and \(v\) is holomorphic on and inside it, then in \(X\)
\[
 \frac{1}{2\pi i}\oint_\Gamma v(w)[T(w)F]\,dw
  =\sum_{z_i\,{\rm inside}\,\Gamma}
       \bigl(v(z_i)\partial_{z_i} F+h_i v'(z_i)F\bigr)
    -\frac{\kappa}{2}
      \sum_{\substack{z_i\,{\rm inside}\,\Gamma\\ A_i=L_\ell}}
             v'(z_i) F_i^{\E}.
\]
Here \(F_i^{\E}\) replaces the indicated slot by \(\E\). The conjugate formula holds on the same record. These are the infinitesimal Ward deformations of density words. They hold after every finite joint observation and fixed exterior wiring, and may be iterated with any fixed finite number of separated stress insertions.

The stress amplitude is holomorphic in its insertion point on a source-free patch. The singular part of \(T(w)T(z)\) is \(2T(z)/(w-z)^2+\partial T(z)/(w-z)\), and \(T(w)\bar T(z)\) is regular. A stress disk of separation \(d\) gives a norm-continuous insertion of operator norm at most \(Cd^{-2}\), with the separated derivative bounds of \cite[Proposition 5.1 and Lemma 5.2]{IV}. In a closed sphere observation with finite source positions and an empty neighborhood of infinity, the stress amplitude is \(O(|w|^{-4})\) there. These statements include bounded connectivity readouts compatible with moving the protecting cuts.
\end{theorem}

\begin{proof}
\emph{Separation by exterior densities.}
We first prove that an identity on a protected disk can be tested against ordinary plane density words in its exterior, including the empty word. Two facts are required, since the norm in Proposition~\ref{prop:norm} retains every boundary label.

First fix a cyclic list of \(n\) open banks with its intervening colors fixed. In the closed pairing of Proposition~\ref{prop:gram}, restrict \emph{both} partitions to those realizable in a disk. Fourier transform the bits on both sides as in that proposition. Each sector is indexed by a sign at each bank. Within a sector its rows and columns run over the same set of noncrossing partitions, namely those constant in sign on each block. The entry at \((\pi,\rho)\) is \(2^{-|\pi\vee\rho|}\), since each joined block contributes one factor \(1/2\). Scale row \(\pi\) by \(2^{|\pi|}\). The new matrix is integral and
\[
  2^{|\pi|-|\pi\vee\rho|}\equiv
  \mathbf1_{\{\rho\text{ refines }\pi\}}\pmod 2 .
\]
Indeed a join leaves the block count of \(\pi\) unchanged exactly when it leaves \(\pi\) unchanged. In any linear extension of refinement the matrix on the right is triangular with diagonal one. The scaled determinant is odd in each sector. Thus the planar closures with all choices of bits separate every planar row at these banks. The empty list gives the scalar pairing.

Second, let \(S\) be a signed source on a round private cut \(C\). Suppose its plane evaluations against all finite separated exterior density words vanish. Consider a regular marked residual disk containing \(C\) with a positive gap, as in the proof of Proposition~\ref{prop:norm}. Its boundary has the cyclic list just considered. For each planar closure join the specified banks on the far side of the boundary by disjoint prescribed open trees, with closed guards and a bit on each tree. Retain the given colors on the near side. Prescribing these joins behind the banks changes their identification only upon closure. The construction in the proof of Theorem~\ref{th:gen} realizes each such decoration. Endpoint regularizations converge by Lemma~\ref{lem:chart}. The closure of the residual row is now a sphere sewing of \(S\) with an exterior geometric preparation: draw a second circle in the gap, put the boundary data and the trees on its far side, and leave a fresh collar at that circle. Its far side is a disk in the coordinate \(u=1/(z-c)\), \(c\) inside \(C\).

We detail the sewing across these two circles. Choose a sphere chart with its pole in the gap, so that both closed input disks are bounded. On geometric regulators transport each whole diagram by Theorem~\ref{th:core}, fill the intervening region and close in the critical plane. The latter closure is obtained by putting a closed circle at radius \(R\) and sending \(R\) to infinity. Changing the cap has no effect inside a separating closed circuit. Disjoint fixed-ratio annuli give failure probability tending to zero, uniformly for unit input rows by Lemma~\ref{lem:sew}. The resulting bilinear form is bounded by the product of the two input norms. It agrees in two choices of chart: first excise small disks at their two poles, away from the regulated data. The remaining region is bounded in both charts, even if the map interchanges the boundary components. On its free sampled part the law of the restricted quad and loop configuration transports by \cite[Theorem 9.5]{CCK}. With buffers in place the finite connectivity tests are read in this joint configuration. The strip, endpoint and private-root-disk comparisons in the proof of Theorem~\ref{th:core} remove the buffers on either side, preserving every prescribed label and supplying the root factors. Thus this comparison applies also when the two charts have different outer boundary components. Refilling the disks has vanishing error by the same circuit estimate in collars about their centers. This proves agreement on regulators, then on their norm limits by bounded sewing and the filled-disk isometry of Proposition~\ref{prop:norm}.

Apply Theorem~\ref{th:gen} in the complementary disk. Finite sums of its density words approximate the exterior preparation in its own boundary norm. Their points may be chosen away from \(u=0\) by continuity on separated configurations (Theorem~\ref{th:core}). In the original plane they are ordinary exterior density words multiplied by the root covariance factors. Bounded sewing and the vanishing of its density evaluations give zero for each planar closure. The finite matrix argument now gives zero for the entire residual vector.

On any additional collar of positive width, apply the inward exploration in Proposition~\ref{prop:norm}, with the original cut protected. Each good residual vector has just been shown to vanish. Marked residuals are obtained as limits of regular ones by the trimming and endpoint estimates of Theorem~\ref{th:core} and Lemma~\ref{lem:chart}, before restoration of the labels. All actual partitions on the cyclic residual boundary are planar. Any later joins, including formal joins, are applied to its already reconstructed row. The restoration maps have norm at most one. At fixed cutoffs the good family is compact, and outside it the error is bounded by the raw source bound times the bad-transcript probability, as in Lemma~\ref{lem:regular}. For a norm-limit source, make this argument first on common-cut approximants with error \(\epsilon\): their conditional residual vectors differ from those of the limit by at most \(\epsilon\) in mesh upper norm, since the inner cut is untouched and the residual filling is contractive. Exhaust the good compacts and then take \(\epsilon\downarrow0\). This gives \(P_s S=0\) for each \(s>0\), and strong continuity gives \(S=0\).

\emph{The local Ward identity.}
Choose a cut enclosing the sources and the contour with a spare collar. The strong local constructions and disjoint-cut bounds of \cite[Theorem 9.1, (9.8)]{I}, \cite[Theorem 4.3]{II} and \cite[Proposition 5.1]{IV} place each term before differentiation in the common row space. Use the compensated source for \(L_\ell\). The complete-row center estimate in \cite[estimate preceding Proposition~5.1]{IV} bounds a displacement \(b\) of the stress by \(Cd^{-2}(|b|/d)^{5/41}\) on a protected patch. By Lemma~\ref{lem:sew} it also bounds the change of the insertion operator there. Thus the contour is a norm Riemann integral. Telescoping in the separated disks permits independent removal of all the local regulators.

Test the displayed identity against a smooth function of the interior positions supported on a separated compact. Move each derivative onto this test and its coefficient. The integrated difference is now a source \(S\) of the preceding kind. Attach any finite word of exterior densities. The Ward identity of \cite[Theorem~4.4]{II} gives the plane mixed stress hierarchy, and \cite[Theorem 6.1]{III} gives this hierarchy with any finite number of logarithmic slots. To use a contour in the distributional identity, first average nearby contours with a smooth transverse mollifier in a source-free annulus. The residue is independent of this displacement and norm-continuity gives the integral on the original contour as the mollifier shrinks. The derivative and weight terms at all exterior positions have kernels holomorphic inside \(\Gamma\), and each enclosed logarithmic slot contributes \(-\kappa v'(z_i)F_i^{\E}/2\). These identities initially hold as distributions. The exterior roots may first be smeared in disjoint disks and then localized, by their strong continuity and bounded sewing. Thus the plane tests annihilate \(S\), and separation gives the distributional equality in \(X\).

With no enclosed source the same reasoning gives zero on every small closed contour, so norm-continuity and Morera's theorem give holomorphy on a source-free patch. More explicitly one may apply scalar Morera to each continuous linear functional and use the norm Cauchy integral formula. Taking \(v=1\) on a circle about a single slot identifies its first distributional derivative with a continuous row. Reflected contours give the other derivative. Iterating on disjoint nested contours yields the strong derivatives, with one inverse separation per derivative by the stress bound and the contour length, as in \cite[Lemma 5.2]{IV}. This also applies to the compensated logarithmic row, whose local bound is \(Cd^{-5/4}(1+|\log(\ell/d)|)\). The identities therefore hold at separated positions. Testing with \(v(w)=(w-z)^k\) for \(k\ge0\) gives all negative Laurent coefficients. At a \(T\) slot only the double and simple poles survive. At a \(\bar T\) slot both the holomorphic weight and \(\partial_z\bar T\) vanish, the latter by reflected holomorphy. In a half-plane chart in which boundary tips are also moved, their terms are \((w-x_j)^{-1}\partial_{x_j}\) on the labeled vector, as in \cite[Section 12.1]{III}. They are holomorphic inside an interior source contour.

For a smooth path \(f_t\) of holomorphic embeddings of a filled disk, transport the disk and fill its complement. On a density word Theorem~\ref{th:core} gives the word at \(f_t(z_i)\) multiplied by \(\prod_i|f_t'(z_i)|^{5/48}\). Differentiating gives the contour action just proved and its conjugate, transported from the initial disk with velocity \(\dot f_t/f_t'\). The integrated identity extends to a collared input by approximating on the inner cut by Theorem~\ref{th:gen} and using the uniform contour bound on a spare collar. This proves the asserted deformation formula.

\emph{The point at infinity.}
For a M\"obius map \(f\) regular on a stress disk, the transported local stress row equals \(f'(z)^2T(f(z))\) in the target chart. To see this, pair the two rows with exterior density words there. Transport the regulated ellipse and the exterior roots in the sphere sewing above, then take the complete-row ellipse limit. The resulting equality on these tests is the plane M\"obius law for one stress and densities. For completeness, write \(f(x)=(a x+b)/(c x+d)\). In pulling back the plane Ward operator of \cite[Theorem 4.4]{II}, the difference of the two vector fields acting on a density at \(x\) is
\[
 \frac{1}{z-x}-\frac{f'(z)^2}{f'(x)(f(z)-f(x))}
   =\frac{1-((cx+d)/(cz+d))^3}{z-x}.
\]
This is a polynomial in \(x\) of degree at most two. Differentiating the density multipliers gives the corresponding \(h_\Phi\) times its derivative. The three global Ward identities for \(1,x,x^2\), obtained by differentiating the plane M\"obius covariance of the density word, annihilate this difference. Exterior roots at the exceptional point of the chart change are recovered by continuity. Separation in the target chart proves equality of the local rows. Consequently the change of chart commutes with every bounded exterior completion of this disk, including one retaining the separate origins of marks at the other source disks.

Choose \(c\) away from all sources and use \(u=1/(w-c)\) near infinity. In a fixed disk about \(u=0\) the other sources and their readout give a fixed bounded completion. The local stress is holomorphic and bounded on a smaller disk by its positive cut separation. Multiplication by \((du/dw)^2=(w-c)^{-4}\) gives the asserted decay. Holomorphy on other source-free patches follows from the local result and compatibility of the observation on overlapping cuts.
\end{proof}

\begin{proposition}[The thermal null identity in the boundary norm]\label{prop:strongnull}
The insertion
\[
 \frac1{2\pi i}\oint\frac{T(w)\E(z)}{w-z}\,dw
             -\frac23\partial_z^2\E(z)
\]
on a fixed circle enclosing \(z\) in a source-free neighborhood is zero in \(X\). The conjugate assertion also holds. Both identities persist after any bounded separated sewing.
\end{proposition}
\begin{proof}
Let \(\psi\) be a smooth test supported at distance \(d>0\) from the outgoing cut. At scale \(R\ll d\) use a bounded-overlap partition of unity \(\{\chi_j\}\) on disks of radius \(R\), with derivatives of order \(i\le2\) bounded by \(C_iR^{-i}\). On each patch keep the larger disk of radius \(4R\) unqueried and use the contour of radius \(2R\) about the patch center. Both the transcript law and its restoration are independent of the insertion point on this patch. The finite-tip response and the restoration estimates are \cite[Propositions 8.2--8.3 and proof of Theorem 9.1, (9.2)--(9.7)]{II}. On a separated compact of transcripts with at most six tips, the integrated conditional defect tends to zero in variation before restoration, by \cite[(9.2)--(9.3)]{II}. In particular a norm-one readout of the restored row costs no constant depending on that readout. The uniform local bounds on the other transcripts are \(CR^{-5/4}\) for \(\E\) and \(CR^{-13/4}\) for \(T\E\); see \cite[(9.4)]{II}. The contour kernel has uniformly bounded absolute integral. At fixed \(R\), take the mesh limit, remove the scalar and stress regulators, then exhaust the separation cutoff. This removes all contributions with at most six tips. More tips require eight polychromatic arms to fixed distance and have probability at most \(C_\zeta(R/d)^{21/4-\zeta}\), uniformly in the outer colors \cite[(9.5)]{II}.

For the derivative term integrate by parts against \(\psi\chi_j\); summation over \(j\) costs at most \(C(\|\nabla^2\psi\|_1+R^{-1}\|\nabla\psi\|_1+R^{-2}\|\psi\|_1)\). For the contour term the corresponding sum is bounded by \(C\|\psi\|_1\). On the bad event both estimates are multiplied by its probability before the norm-one readout is applied. Thus every readout of the integrated defect is at most \(C_{\psi,d,\zeta} R^{21/4-13/4-\zeta}\), with the same constant. By Proposition~\ref{prop:norm} this is a bound in \(X\). Let \(R\downarrow0\), taking \(0<\zeta<2\). The state-valued distribution vanishes; its protected pointwise representative is continuous by the separated contour and Ward derivative bounds, so it vanishes at each interior point. A bounded exterior sends the zero row to zero, including when another input is one of the puncture fields constructed in Section~\ref{sec:blocks}. Reflection proves the barred relation.
\end{proof}

\begin{theorem}[Two Virasoro actions]\label{th:vir}
The common dense domain \(\mathcal D=\bigcup_{s>0}P_sX\) carries two commuting, closable Virasoro actions at central charge zero. In particular, for all integers \(m,n\),
\[
 [L_m,L_n]=(m-n)L_{m+n},\qquad
 [\bar L_m,\bar L_n]=(m-n)\bar L_{m+n},\qquad [L_m,\bar L_n]=0 .
\]
If \(-H\) and \(iJ\) are the infinitesimal generators of \(P_s\) and \(U_\theta\), then on \(\mathcal D\),
\(H=L_0+\bar L_0\) and \(J=L_0-\bar L_0\).
\end{theorem}
\begin{proof}
In the empty annulus integrate \(w^{n+1}T(w)\,dw/(2\pi i)\) on the positively oriented circle \(|w|=e^{-s/2}\) about the inner input. Denote the operation by \(B_{n,s}\). For the barred mode conjugate the weight and reverse the normalization of the differential. These are norm Riemann integrals. The estimates on stress disks of radius comparable to \(e^{-s/2}(1-e^{-s/2})\) give
\begin{equation}\label{eq:mode}
 \|B_{n,s}\|,\ \|\bar B_{n,s}\|\le C(1-e^{-s/2})^{-2} e^{-ns/2}.
\end{equation}
The contour lies inside the intermediate circle \(e^{-s/4}\), so its output actually factors through a remaining positive collar. Theorem~\ref{th:ward} gives Cauchy deformation on density words. On a protected annulus it extends to each collared input by Theorem~\ref{th:gen} and the stress bound. If \(P_sx=0\), move the contour into an extra outgoing collar of width \(u\). It now acts on zero. Thus \(P_u B_{n,s}x=0\) and continuity at zero gives \(B_{n,s}x=0\). Reduce any two collar presentations to a smaller common width and deform the contour. Consequently \(L_n(P_sx)=B_{n,s}x\) is well defined and preserves \(\mathcal D\). The ranges are nested, and their union is dense. Dilation gives \(P_uL_n=e^{nu}L_nP_u\) there. If \(x_k\to0\) and \(L_n x_k\to y\), \eqref{eq:mode} gives \(P_u y=0\) for all \(u>0\), hence \(y=0\). This proves closability.

Exchange two nested contours and take the residues of the stated two poles. For \(f=w^{m+1}\), \(g=w^{n+1}\), the integrand is \(2f'gT+fg\,\partial T\); integration by parts gives \((f'g-fg')T\). The mixed contours commute because they cross no pole. Finally on a word with \(k\) densities a collar gives \(e^{-kxs}\) times the word at \(e^{-s}z_i\), and rotation rotates each \(z_i\). The Ward derivatives give precisely the two zero-mode identities. Approximate an arbitrary input \(x\) by density words before applying \(P_s\). The bound \eqref{eq:mode} passes the zero modes to the limit; closedness of the two group or semigroup generators passes their derivatives.
\end{proof}
\section{Scaling dimensions and puncture fields}\label{sec:blocks}
We now look at a fixed state from farther and farther away. A compact collar makes the contributions above any fixed scaling dimension small at large distance. Its spectrum need not have orthogonal eigenspaces.

For an isolated spectral point \(\Delta\) of \(H\), let \(\Pi_\Delta=(2\pi i)^{-1}\int_\gamma(\zeta-H)^{-1}\,d\zeta\), where \(\gamma\) is a small positively oriented circle containing \(\Delta\) alone. This operator is the Riesz projection \cite[Chapter III, Section 6]{Kato}. A root vector at \(\Delta\) is a vector killed by some power of \(H-\Delta\); \(\Delta\) is its scaling dimension. Set \(\Pi_{\le\Lambda}=\sum_{\Real\Delta\le\Lambda}\Pi_\Delta\) when this is a finite sum. By an OPE through order \(\Lambda\) we mean the expansion in these finitely many root spaces as the separation shrinks relative to the observing cut.
\begin{theorem}[Finite-order expansion]\label{th:spectral}
For the compact contraction semigroup of Theorem~\ref{th:nuclear}, every finite-real-part strip \(\Real\Delta\le\Lambda\) contains only finitely many spectral points, each of finite algebraic multiplicity. For \(s\ge1\),
\begin{equation}\label{eq:finite}
 \left\|P_s-
 \sum_{\Real\Delta\le\Lambda}e^{-s\Delta}
 \sum_{k=0}^{m_\Delta-1}\frac{(-s)^k}{k!}
 (H-\Delta)^k\Pi_\Delta\right\|\le C_\Lambda e^{-\Lambda s},
\end{equation}
where \(m_\Delta\) is the nilpotence index on the block. This is an operator-norm estimate at fixed \(\Lambda\).
\end{theorem}
\begin{proof}
Strong continuity is uniform on the compact image of the unit ball under any fixed positive collar. Factoring by this collar gives norm continuity at positive times. The Laplace integral for \((a+H)^{-1}\), \(a>0\), is a norm limit of compact integrals on \([\epsilon,A]\), so the resolvent is compact. Spectral values are isolated eigenvalues, and contraction gives \(\Real\Delta\ge0\). Each nonzero Riesz block of \(P_1\) is finite dimensional, invariant under every \(P_s\) and carries a matrix semigroup \(e^{-sH_\mu}\). Its eigenvalues at \(s=1\) are \(e^{-\Delta}\), where \(\Delta\) ranges over that matrix's generator dimensions. Conversely each \(H\)-root lies in the corresponding \(P_1\)-block. Only finitely many eigenvalues of a compact operator have modulus at least \(e^{-\Lambda}\). On the complementary invariant subspace the spectral radius of \(P_1\) is strictly less than \(e^{-\Lambda}\). The spectral radius formula bounds its \(n\)-th power by \(C_\Lambda e^{-\Lambda n}\); a fractional collar of width less than one is contractive. On the retained blocks the matrix exponential gives the displayed polynomials.
\end{proof}
\begin{proposition}[Punctures]\label{prop:puncture}
Each finite root vector \(v\) gives a local puncture field. Its state on a circle of radius \(r\) centered at the puncture, in the rescaled unit chart, is \(v(r)=r^{-H}v\) on its finite block. These fields are faithful, covariant under analytic changes of local coordinate, and may be inserted simultaneously at finitely many separated punctures.
\end{proposition}
\begin{proof}
Finite matrix exponentials give \(P_{\log(R/r)}v(r)=v(R)\) for \(r<R\). Every block therefore belongs to every positive collar range. On a finite block the periodic rotation group is diagonalizable with integer spins \(j\), by Fourier averaging over one period. On a spin-\(j\) block \(J=jI\), so \(L_0=(H+j)/2,\ \bar L_0=(H-j)/2\): their nilpotent parts agree. This accounts for radial logarithms. Faithfulness follows by observing the radius-one state; sewing gives simultaneous insertions, independently of the intermediate radii.

For a coordinate germ \(f\) fixing zero, restrict to a disk on which it is univalent. A sufficiently small \(\rho>0\) makes \(f_t(z)=\rho f(tz)/t\), with its linear value at \(t=0\), uniformly inward on that disk for \(0\le t\le1\). Transport the filled disk and fill its complement; denote this map by \(F_{f_t}\). For a path of such maps the Ward formula differentiates \(F_{f_t}\) by the modes of its pulled-back vector field \(\dot f_t/f'_t\) and their conjugates. This extends from words to a collared input by integrating the identity in \(t\) and using the uniform contour bound on a spare collar. The Taylor series of the vector field starts at degree one. On the positive-mode orbit of \(v\), counting zero modes, it acts by a finite matrix: each positive index \(n\) lowers \(\Real\Delta\) by \(n\), and each lower block is finite. The transported columns on this finite-dimensional space obey the corresponding linear ordinary differential equation, with their initial values given by a dilation and rotation. Uniqueness gives the finite-jet action and its composition law. Remove \(\rho\) on these blocks by the inverse matrix exponential. Compatibility of \(v(r)\) makes the result independent of the small disk used to represent the germ.
\end{proof}
Positive modes lower dimension, so every subquotient generated below a fixed initial real dimension has a vector killed by all positive modes whenever one selects a minimal nonzero dimension in its downward integer orbit. Iterating on root blocks yields generalized highest-weight quotients, allowing a Jordan action of the zero modes. A Verma module is generated by a highest-weight vector (a zero-mode eigenvector killed by all positive modes), freely under the negative modes subject to the Virasoro commutators. For the primary density this module is irreducible. Indeed the \(c=0\) Kac determinant vanishes only at \(h=((3r-2s)^2-1)/24\), \(r,s\) positive integers \cite[Chapter 7]{DFMS}. At \(h=5/96\), \(24h+1=9/4\) is not an integer square. The two determinant forms are nondegenerate at each bidegree, so a relation among two-chirality descendants would give, upon application of positive modes, a nonzero multiple of the nonzero density equal to zero. Thus the descendants of this one primary realize the product of the two Verma modules.

\section{Logarithmic fields and the stress coupling}\label{sec:stress}
The change of reference length in a logarithmic field mixes it with another field. In a collision of two scalar insertions this mixing can determine the normalization of a spin-two field. The argument uses the projection of the actual collision in the boundary norm.

The scalar Ward law reads \(L_0L_\ell=(5/8)L_\ell-(\kappa/2)\E\), with the same barred action; positive modes kill both scalars. Hence \(P_sL_\ell=e^{-5s/4}(L_\ell+\kappa s\E)\). Set \(D=L_{-2}-(2/3)L_{-1}^2\), and define \(\bar D\) by conjugation. Write \(\C>0\) for \(\langle\E(z)L_\ell(0)\rangle |z|^{5/2}\) in \cite[(5.85)]{III}. The two-point function of \(\E\) with itself vanishes by \cite[Section~14.3]{II}.
\begin{proposition}\label{prop:defect}
The state \(S=DL_\ell-(8\kappa/27)L_{-1}^2\E\) is a nonzero eigenvector of weights \((21/8,5/8)\). It satisfies \(L_1 S=0\) and \(L_2 S=-(10\kappa/9)\E\).
\end{proposition}
\begin{proof}
The Jordan term in the action of either zero mode on \(DL_\ell\) vanishes since \(D\E=0\). Use \([L_1,L_{-2}]=3L_{-1}\) and \([L_2,L_{-2}]=4L_0\) at \(c=0\). Acting on \(L_\ell\) gives \(L_1DL_\ell=(4\kappa/3)L_{-1}\E\) and \(L_2DL_\ell=0\). On \(L_{-1}^2\E\) the two modes give \((9/2)L_{-1}\E\) and \((15/4)\E\), respectively. Substitution proves the two identities and nonvanishing.
\end{proof}

\subsection{Three logarithmic insertions}
An exterior experiment can distinguish a logarithmic descendant from every neutral source. For this experiment we keep the origin of each odd mark until all three source disks have been joined.

Write \(\mathcal F_j\) for the closed linear span of protected planar preparations with at most \(j\) odd blocks on an incoming cut, propagated through a positive collar. Neutral operations (those adding no odd marks) preserve these spaces: a merger can only decrease the count. The logarithmic source is in \(\mathcal F_2\), by \eqref{eq:pair}. At a finite cut we can retain just the part with two distinct odd blocks when forming a bounded observation.
\begin{proposition}[The triangular connection]\label{prop:triangle}
Neither \(DL_\ell\) nor \(\bar D L_\ell\) belongs to \(\mathcal F_0\). The field \(\bar DDL_\ell\) is a nonzero primary of weights \((21/8,21/8)\).
\end{proposition}
\begin{proof}
Choose disjoint disks at \(z,u,v\). Require exactly two odd blocks at each source. Of the global components that meet these six blocks, require one for each unordered pair of sources, each containing exactly one mark from both of those sources. Other neutral blocks may attach in any way consistent with this condition. With the six origins retained this is a bounded observation of norm at most one. It vanishes on a neutral replacement at any of the three disks.

The charged coordinate of \(L_\ell\) is a positive, nonzero row by \cite[Theorem 5.6, (5.78)--(5.81)]{III}. Indeed the vacuum and \(\E\) are neutral, and the charged projection of the rescaled pair in \eqref{eq:pair} is positive. Its normalized leading direction and mass are given by the two-odd propagation formula of \cite[Theorem~5.6 and (5.81)]{III}. Its amplitude $b_\Phi$ is positive because its product with the positive conversion factor from charged to neutral mass is $\kappa$. At each input cut one tests the marked ancestors for mutual connection inside their disk and for contact with its frontier. The subsequent joint test retains the disk of origin of each odd block. Moving a protecting circle outward preserves the triangle observation. If one odd block closes, evaluation gives zero. If the two from a source merge, that global component has the wrong origins and both evaluations give zero. Otherwise both blocks survive distinctly and joining outside tests exactly the same event. This proves compatibility through changes of the protecting cuts at finite mesh and after the strong source limits. At fixed scale the separated-arm extension of the charged row gives positive mass to two designated open gates at each disk. Join the gates in three disjoint corridors along the sides of a triangle and use closed guards between the corridors. Each of the finitely many extensions has fixed positive cost. Positivity of the charged rows makes the resulting amplitude strictly positive.

Under a M\"obius transformation every logarithmic replacement is neutral. Transport the cuts with the source and use the preceding compatibility to return to fixed cuts. The three-point amplitude consequently has the primary three-point law
\[
    G=C_\triangle |z-u|^{-5/4}|z-v|^{-5/4}|u-v|^{-5/4},
    \qquad C_\triangle>0 .
\]
Indeed the product of distances has the required three derivative factors and the ratio is invariant on ordered triples of distinct points. \(C_\triangle\) refers to this particular connectivity. For a stress insertion at a fourth point the same finite record argument applies to each neutral stress regulator and passes to its limit by bounded sewing. The resulting stress amplitude is holomorphic off the three disks and continues across their seams by compatibility. The sphere Ward bound at infinity and the Laurent principal parts at the three points therefore determine it. Derivatives of source positions can be taken with the disks fixed; the bounded triangle observation commutes with the protected derivative limits. Inserting \(D\) at \(z\) gives
\[
 \left\{\sum_{w=u,v}\left[\frac{5}{8(z-w)^2}
        +\frac{\partial_w}{z-w}\right]-\frac23\partial_z^2\right\}G
    =\frac{55}{96}\left(\frac{1}{z-u}-\frac{1}{z-v}\right)^2G .
\]
Reflection gives the barred formula. Applying both gives the absolute square of the rational multiplier times \(G\), which is strictly positive. This also excludes neutral membership for each single descendant. By the commutators in Proposition~\ref{prop:defect}, \(L_1DL_\ell=(4\kappa/3)L_{-1}\E\) and all \(L_nDL_\ell\), \(n\ge2\), vanish. The first term is killed by \(\bar D\), and the two zero-mode mixing terms by \(D\E=\bar D\E=0\). Reflection gives the remaining positive-mode identities. Thus the double descendant is primary in the full space.
\end{proof}

The triangle also tests higher singular vectors. We spell out the two classical algebraic inputs in the following consequence. In a Verma module (Section~\ref{sec:blocks}), a singular vector is a homogeneous descendant killed by every positive mode. In \(\mathcal F_2/\mathcal F_0\) let \(c\) be the image of \(L_\ell\). Its neutral admixture disappears, so it has weights \((5/8,5/8)\).

\begin{corollary}[The charged descendant module]\label{cor:vermacharged}
With the Feigin--Fuchs singular-vector and three-point projection identities specified below, the algebraic module generated by \(c\) is the product of the two chiral Verma modules at \(c_{\rm Vir}=0,\ h=5/8\).
\end{corollary}
\begin{proof}
The Feigin--Fuchs embedding theorem, in the form of \cite[Proposition~2.2.1, Theorem~2.2.4 and Corollary~2.2.5]{CJORY}, gives one-dimensional singular spaces in positive degrees \(rs\) with \(r=2k,\ s=3k\pm2,\ k\ge1\), and zero in the other positive degrees. Normalize a singular vector by giving \(L_{-1}^{rs}\) coefficient one. Its squared three-point projection on two spectator weights \(5/8\), relative to the top coefficient, is
\[
 \prod_{\substack{i=1-r,\,3-r,\ldots,r-1\\ j=1-s,\,3-s,\ldots,s-1}}
       \frac{(3i-2j)^2\big((3i-2j)^2-64\big)}{576}.
\]
This is the Feigin--Fuchs projection formula in Kent's normalization \cite[Section 3, (25), (27)--(28)]{Kent}, in the convention in which \(L_{-n}\) acts on a three-point coefficient at level \(l\) by \(5/8+l+(n-1)5/8\) (spectators at \(1,\infty\)). Since \(r\) is even, every \(i\) is odd and each factor is nonzero. At level two the normalized vector is \(-3D/2\), and the signed projection is \(-55/64\) by Proposition~\ref{prop:triangle}.

A nonzero kernel of the map from the product of Verma modules would have a homogeneous element of least total degree. All positive modes kill this element. In its bidegree the common kernel of the two chiral sets of modes is the tensor product of the two singular spaces, counting the top as degree zero. Each factor has dimension at most one. The triangle on such a tensor is the product of its two nonzero projections and \(C_\triangle\), a contradiction. In each chiral factor the quotient by \(C_1=\sum_{n\ge2}L_{-n}V\) consequently has infinite dimension: the ordered-monomial basis leaves the independent classes \(L_{-1}^j c,\ j\ge0\).
\end{proof}

\subsection{The logarithmic partner of the stress tensor}
We now use a scalar collision to normalize the field paired with the stress tensor. The normalization requires information about the entire low-dimensional projection of that collision.

Let \(\Pi_{\Delta,j}\) restrict \(\Pi_\Delta\) to spin \(j\) by rotation averaging. Thus the two subscripts give dimension and spin. The vacuum translates trivially and \(L_{-2}\id=T\).
\begin{lemma}[Low scalar collision components]\label{lem:spin}
In the boundary space of Proposition~\ref{prop:norm}, put \(F(z)=[\E(z)\E(0)]\) and \(G(z)=[\E(z)L_\ell(0)]\) with the two sources strictly inside the cut. Then
\[
 \Pi_{0,0}F(z)=0,\qquad
 \Pi_{0,0}G(z)=\C |z|^{-5/2}\id .
\]
Both products have zero projection at dimension one. At dimension two and spin two,
\[
 \Pi_{2,2} F(z)=z^2|z|^{-5/2}\frac{\C}{\kappa}T .
\]
Reflection gives the spin-minus-two identity with \(\bar z^2\bar T\). All equalities hold in \(X\).
\end{lemma}
\begin{proof}
Let \(A(x)\) be the scalar obtained by closing a prepared disk in independent critical percolation on the plane. This is a bounded functional of norm at most one, with \(A(\id)=1\). Indeed first cap at finite radius with closed outer boundary, a zero-terminal observation in Proposition~\ref{prop:norm}. Two caps coupled inside their common radius agree on the input closure if a closed circuit surrounds it there. The box-crossing bound in disjoint fixed-ratio annuli makes the error tend to zero uniformly on unit input rows as the common radius increases. This constructs \(A\) on the core and then on \(X\). Filling a collar before taking the plane cap gives \(AP_s=A\) by critical sampling and dilation.

In fact for \(s\ge1\)
\[
 \|P_s x-A(x)\id\|_*\le C e^{-\gamma s}\|x\|_* .
\]
To see this at mesh \(a\), split the fresh collar into inner and outer halves of modulus \(s/2\). In each half ask for a separating closed circuit. There are at least \(c s-O(1)\) disjoint fixed-ratio trial annuli in each half, with success probability bounded below for all sufficiently fine meshes at this fixed \(s\). The probability that either half fails is at most \(C e^{-\gamma s}\). Couple the actual transfer to two independent fillings. In the first, keep the actual inner half and use fresh cells beyond it to close the input in the plane. In the second, keep the actual outer half and use an independent critical interior to produce a vacuum row. Use disjoint cells for the two auxiliary fillings. On joint success the cells on the inner side of the first circuit determine which input blocks close together and their total parities. The cells on the outer side of the second determine all connections between outgoing ports. Thus for each basis input the actual row equals the product of the first closure indicator and the second outgoing record. On failure the variation of the difference is at most two. Integrate against the signed input row, take the mesh limit at fixed \(s\), and extend by continuity. This proves the estimate. The finite generalized zero block has trivial nilpotent part, since a nonconstant polynomial orbit there would contradict contractivity. Every vector in it is therefore fixed, and the estimate puts it in \(\mathbb C\id\). Since \(AP_s=A\), the vacuum projection is \(x\mapsto A(x)\id\). The plane two-point values \(A(F)=0\) and \(A(G)=\C |z|^{-5/2}\) are those of \cite[Section~14.3]{II} and \cite[(5.85)]{III}. This identifies the whole zero block of both products.

Write \(S=z\partial_z\) and \(P_{\rm ind}(S)=\tfrac23 S^2+\tfrac13 S-\tfrac58\). Applying the thermal null equation at \(z\) and moving the stress contour around the pair gives
\begin{align*}
 P_{\rm ind}(S)F &= \sum_{m\ge1}z^m L_{-m}F,\\
 P_{\rm ind}(S)G &= \sum_{m\ge1}z^m L_{-m}G-\tfrac{\kappa}{2}F .
\end{align*}
The conjugate equations have the same last term. Indeed the inner contour at the origin contributes the double-pole coefficient \(5/8\) and, for \(L_\ell\), its replacement \(-\kappa\E/2\). Its simple pole gives the derivative at zero, equal to the total translation minus \(\partial_z\). Expansion of the outer contour in powers of \(z\) gives the indicated negative modes. All contours have a spare collar. The commutation of a collared negative mode with dilations and rotations shifts \((\Delta,j)\) by \((m,m)\), or \((m,-m)\) in the barred equation. Equivalently one can integrate the shifted resolvent around the input block, as in Section~\ref{sec:mixed}. Projection in these identities uses only finitely many terms, since contractivity excludes dimensions of negative real part.

On a block of dimension \(\Delta\) and spin \(j\), set \(h=(\Delta+j)/2\), \(\bar h=(\Delta-j)/2\). After removing \(z^{h-5/4}\bar z^{\bar h-5/4}\), both components are vector polynomials in \(l=\log(|z|^2/\ell^2)\) by the finite-block dilation law, including the triangular action on the pair of inputs \((L_\ell,\E)\). On these polynomials \(S=h-5/4+\partial_l\), and likewise for \(\bar S\). At dimension one the only possible lower terms are translations of the vacuum and vanish. The two roots of \(P_{\rm ind}\) are \(-5/4,3/4\). Since \(h+\bar h=1\), at least one of \(h,\bar h\) lies outside \(\{0,2\}\). The corresponding polynomial differential operator has nonzero constant term and is invertible on polynomials of bounded degree. Apply it first to \(F\), then to \(G\) after the replacement term has vanished. This proves the dimension-one assertion at every spin.

At \((\Delta,j)=(2,2)\) write \(u(l),w(l)\) for the polynomials of \(F,G\), respectively, after removing \(z^2|z|^{-5/2}\). In the holomorphic equation for \(G\) only \(L_{-2}\Pi_{0,0}G\) survives from the lower blocks. In the barred equation the potential dimension-zero input has spin four, and the zero block is scalar. The dimension-one terms vanish on both sides. Since \(P_{\rm ind}'(3/4)=4/3\) and \(P_{\rm ind}'(-5/4)=-4/3\), the two equations are
\[
 \tfrac23 w''+\tfrac43 w'=\C T-\tfrac{\kappa}{2}u,\qquad
 \tfrac23 w''-\tfrac43 w'=-\tfrac{\kappa}{2}u .
\]
Subtracting gives \(w'=3\C T/8\). Thus \(w''=0\), and substitution gives \(u=(\C/\kappa)T\) throughout the full projected space. Reflection exchanges the two chiralities.
\end{proof}
\begin{proposition}[The spectral stress partner]\label{prop:stress}
The dimension-two spin-two component of \(\E(z)L_\ell(0)\) defines a state \(t\) with
\[
 (H-2)t=2T,\quad L_0t=2t+T,\quad \bar L_0t=T,\quad L_2t=-5\id.
\]
Reflection gives \(\bar t\). In particular the stress coupling, defined by \(L_2t=b\id\), is \(b=-5\).
\end{proposition}
\begin{proof}
Set \(u=(\C/\kappa)T\). With the factor \(z^2|z|^{-5/2}\) removed, Lemma~\ref{lem:spin} gives the mixed coefficient \(w(l)=w_0+w_1l\), where \(l=\log(|z|^2/\ell^2)\) and \(w_1=3\C T/8\). On the other hand
\[
 P_s[\E(z)L_\ell(0)]=e^{-5s/2}
 [\E(e^{-s}z)(L_\ell+\kappa s\E)(0)].
\]
Differentiating the projected identity at \(s=0,l=0\) gives \((H-2)w_0=2w_1-\kappa u=-\C T/4\). For \(L_2w_0\), apply the Ward vector field \(w^3\) to the product and project the output onto the vacuum. At the origin the positive mode on \(L_\ell\) vanishes. At \(z\) the action is \(z^3\partial_z+3(5/8)z^2\), giving \(L_2w_0=(-5/4+15/8)\C\id=5\C\id/8\); \(L_2T=0\). Put \(t=-8w_0/\C\). The zero-mode identities follow from \(Jt=2t\). At reference length \(\ell'\) the input changes by \(-\kappa\log(\ell'/\ell)\E\) and the origin of \(l\) changes by \(-2\log(\ell'/\ell)\). Therefore \(w_0\) changes by \((2w_1-\kappa u)\log(\ell'/\ell)\), giving \(t_{\ell'}=t_\ell+2\log(\ell'/\ell)T\). An additional constant multiple of \(T\) preserves \(b\).
\end{proof}
\subsection{Stress products through dimension two}
We work at a fixed protecting circle. We write \(O_X(r^\alpha)\) for a remainder with boundary norm at most a constant times \(r^\alpha\). The dimension of a component means the eigenvalue of the dilation generator \(H\), and a cutoff retains the whole generalized eigenspace, including all logarithmic partners. Put \(y=5/4\). In this subsection \(L_\ell\) denotes the logarithmic scalar at reference length \(\ell\). A subscript on the Virasoro operator \(L_n\) is an integer mode index.

\begin{lemma}[Protected products and the scalar projection]\label{lem:even-scalar}
Let \(Y_j\), for \(j=2,4\), be the closed linear span in \(X\) of the regular sources of \cite[Definition 9.1]{IV} with even total parity and at most \(j\) odd blocks. Then
\[
 t,\bar t,[t\E]\in Y_2,\qquad [tt],[t\bar t]\in Y_4
\]
at separated insertions. On either space the range through dimension \(y\) is contained in
\(\operatorname{span}\{\id,L_{\ell=1},\E\}\). The only component below \(y\) is the vacuum.
\end{lemma}
\begin{proof}
A regular source here is a finite linear combination of percolation samples with finitely many marked points, separated cuts and specified connections. Its parity is read on the actual boundary partition. Filling an unmarked annulus or transporting such a source in a disk preserves the upper bound on the number of odd blocks. On joining two disjoint sources their bounds add. These assertions pass to the closed spans by Lemma~\ref{lem:sew} and \cite[Lemma 9.7]{IV}. In particular \(L_\ell\) is in \(Y_2\) by \eqref{eq:pair}. The closed-disk approximants to \(\E\) and the ellipse approximants to \(T,\bar T\) are neutral. Thus \(G(u)=[\E(u)L_\ell(0)]\) belongs to \(Y_2\).

Dilation and rotation preserve each \(Y_j\). For \(x\in Y_j\) the image of \((\lambda+H)^{-1}x\) in \(X/Y_j\) is zero for \(\Real\lambda>0\) by the Laplace integral. The resolvent set is connected, since the spectrum is discrete by Theorem~\ref{th:spectral}. Analytic continuation and contour integration show that every Riesz projection preserves \(Y_j\). A spin projection does so by rotation averaging. In Proposition~\ref{prop:stress}, \(t\) is a multiple of the spin-two projection of \(G(u)\) at matched reference length, up to addition of \(T\). The same argument works for \(\bar t\). On a smaller private circle their representatives are obtained by a matrix exponential on the same finite block. Sewing these representatives proves the product assertions.

For a fixed regular source \(S\) on a unit cut, \cite[Proposition 9.2 and Theorem 9.4]{IV}, with the cuts identified by Proposition~\ref{prop:norm}, give constants \(v,c_L,c_E\), a number \(\eta>0\), and
\[
 S_0=v\id+c_LL_{\ell=1}+c_E\E,\qquad
 \|P_s(S-S_0)\|_*\le C_S(1+s)e^{-(y+\eta)s}\quad(s\ge1).
\]
Project onto any finite block with \(\Real\Delta\le y\). Its orbit is \(e^{-s\Delta}\) times a vector polynomial, so the displayed estimate forces every coefficient to vanish. Consequently \(\Pi_{\le y}S=S_0\). The projection is bounded and its stated target is finite dimensional, so the inclusion extends to \(Y_j\). The vacuum identification is that of Lemma~\ref{lem:spin}.
\end{proof}

We next keep track of the connections on both sides of the first cut with four tips. A tip is a change between an open and a closed arc on the boundary of the component containing the source. Two surviving open arcs have separate names even when the exterior already connects them.

\begin{lemma}[Even boundary records through dimension two]\label{lem:four-even}
For \(0<\sigma<1/4\),
\[
 \Pi_{\le2+\sigma}Y_4
 \ \subset\
 \operatorname{span}\{\id,\E,L_{\ell=1},T,t,\bar T,\bar t\}.
\]
The dimension-two blocks in this space have spins \(2,-2\), and each has dimension two.
\end{lemma}
\begin{proof}
\emph{Separating the two kinds of row.}
For a regular source take the upper mesh limit of the variation of its restriction to records with at least one odd block at its outgoing cut. This seminorm is bounded by \(\|\cdot\|_*\) and therefore extends to \(Y_4\). Write \(N\) for the kernel of this seminorm and \(N^0\) for the kernel on \(N\) of the plane closure \(A\) of Lemma~\ref{lem:spin}. On neutral rows \(A\) is simply total mass. We use \(Y_4/N\) to read the part carrying odd blocks, and \(N^0\) to read neutral rows of total mass zero. The nested spaces \(N^0\subset N\subset Y_4\) form an invariant filtration, that is, a sequence of subspaces preserved by the fillings. The remaining quotient \(N/N^0\) has dimension one and is represented by the vacuum. Fresh fillings preserve this filtration. So do inward analytic embeddings: on native neutral rows their kernels preserve total mass, and on all rows they can only decrease the number of odd blocks. Bounded extension gives these facts on the closures. Differentiating the embeddings with a spare collar, as in Proposition~\ref{prop:puncture}, gives invariance under the positive modes on finite blocks. Real and imaginary variations give both chiral actions.

Fix a generalized eigenspace of \(H\) with \(\Real\Delta<y+1\) and restrict it to spin \(m\). We call this finite-dimensional subspace a block. Work on its image in \(Y_4/N\) or its intersection with \(N^0\). All positive modes vanish on this block in both spaces. Each mode lowers dimension by a positive integer, and Lemma~\ref{lem:even-scalar} leaves only the vacuum below \(y\). That vacuum has zero image in \(Y_4/N\) and has mass one in \(N\). The resolvent argument just given applies also to \(N,N^0\), so these claims may be checked using representatives on the same finite block. In these spaces a change of chart at the puncture therefore acts only by its derivative, with dilation matrix generated by \(H\) and rotation given by the spin.

\emph{Reading a reduced component.}
Explore inward from an observation circle of scale \(d\), leaving the source and a private circle at scale \(\varrho\) protected, as in \cite[proof of Theorem 8.1, reconstruction at the observation circle]{IV}. Stop at the first reduction to at most four active tips. With four tips, name the two open arcs \(A,B\) before applying any exterior wiring. The three possible even records are the separate neutral banks, the joined neutral banks, and the separate odd banks. Denote their unit rows respectively by \(n_s,n_j,c\). On \(Y_4/N\) read the coefficient of \(c\), which vanishes on \(N\). On \(N^0\) the row is a multiple of \(n_j-n_s\), and we read that multiple. Indeed the sampling of a disk with these two boundary banks preserves all neutral mass. The recorded exterior may subsequently wire the arcs together. Both readings are invariant under exchanging the names \(A,B\). We denote the appropriate reading of a block vector \(x\) by \(F_x(\theta)\), where the ordered angles \(\theta\) are those of the tips in the disk coordinate at the puncture.

While the four tips survive, each of these three basis records is carried to the corresponding record on the original two banks. An interior join of the banks cuts off at least one intervening closed side and ends this evolution. On loss the source component has at most one open bank. Its output is neutral, and a neutral input there contributes precisely its mass. Thus loss gives zero in the two respective quotient calculations. In the neutral calculation the single possible record has coefficient equal to the total mass, which vanishes. A merger of two odd blocks can contribute to the neutral row of a general input. That transfer is retained by the filtration. The far-side wiring acts after the three basis records have been transported, by the contraction saved by the exploration.

On the unresolved event at least six tips reach scale \(\varrho\). The fresh cells contain six polychromatic arms across a buffered annulus from \(\varrho\) to \(d\). Each row sum of this restricted kernel is \(O((\varrho/d)^{35/12-\xi})\), for any fixed \(\xi>0\), by \cite[Theorem 4]{SW} and the cut construction in \cite[proof of Theorem 8.1]{IV}. In the unit chart at scale \(\varrho\), the puncture representative is \(\varrho^{-H}x\). Hence the norm of the unresolved term is at most
\[
 C_{x,d}\,\varrho^{-\Real\Delta}(1+|\log \varrho|)^k(\varrho/d)^{35/12-\xi}.
\]
Here \(k\) is at most the Jordan block size minus one and a representative on the block is used in the quotient. The estimate first applies at a fixed protected cut to regular representatives, since the event is determined outside it and the completion contracts every input row. Approximation in the norm at that cut gives the estimate for the puncture. For \(\Real\Delta<9/4\) take \(\xi<35/12-9/4\). The unresolved contribution then tends to zero. In particular, if all four-tip readings of the rotations and dilations of \(x\) vanish, reconstruction at \(d\) gives a neutral output in the quotient case and the zero row in the mass-zero case. In the former case the variation restricted to odd records is bounded by the same six-arm estimate even before any exterior test. Thus \(x=0\) in the respective space. This argument retains every exterior label when a history has already entered the sector with zero or two odd blocks.

\emph{Angular equation and its boundary condition.}
Lift the four cyclic angles to \(\theta_1<\cdots<\theta_4<\theta_1+2\pi\). Normalize the disk map to have positive derivative at the source in a fixed frame. Growing tip \(i\) under the original percolation law changes conformal radius by \(e^{-t}\). The generator on the tips and the positive function \(G\) from \cite[(8.6)--(8.8)]{IV} are
\[
 \mathcal L_i=3\partial_i^2+
   \sum_{j\ne i}\cot\frac{\theta_j-\theta_i}{2}\,\partial_j,\qquad
 G=\left(16^{-1}\prod_{i<j}|e^{i\theta_i}-e^{i\theta_j}|\right)^{1/3},
 \qquad \mathcal L_iG=-yG.
\]
The domain Markov identity resamples the unexplored region with its inherited boundary conditions. If \(\tau\) is a bounded stopping time before the angles leave a compact region of distinct tips, this gives
\(F_x(\theta)=\Ex_\theta F_{\exp(\tau H)x}(\theta_\tau)\). The normalized germ has derivative one and acts trivially on the two spaces under consideration. Thus \(\mathcal L_i F_x=-F_{Hx}\). One may take this identity weakly: start with a smooth compactly supported density of initial angles, stop short of collision, and use the adjoint diffusion generator in the difference quotient at time zero. The readings are locally bounded by the private-cut norm. The sum of the four equations is elliptic in the interior, and interior elliptic regularity on the finite system gives smooth representatives. The original readings are continuous on separated configurations by the protected comparison of Section~\ref{sec:collars}, applied first to regular sources at a smaller private cut. In particular the kernel of \(x\mapsto F_x\) is invariant under \(H\), so reconstruction gives injectivity on each of the two finite spaces.

We need the behavior at a collision of tips to use this equation. First take configurations with two opposite target tips, called balanced configurations in \cite[Section 14]{III}. The raw readings there are uniformly bounded by sampling outside a fixed private circle, independently of the tip gaps. The probability-weighted change of measure \cite[(14.6)]{III} writes the surviving response at time one as \(e^{-y}G\) times the expectation under the transformed angular law of the terminal response divided by the terminal \(G\). This formula applies to either reading: the row on survival is the same function of the remaining geometry for both initial link patterns. The dilation matrix \(e^H\) is bounded on the finite block and the frame rotation has modulus one. The time-one density is bounded by a constant times the stationary density \(\pi\), and \(\int G^{-1}\,d\pi<\infty\), including at the corners, by \cite[(14.8)--(14.11)]{III}. Thus \(|F_x|\le C_x G\) on balanced configurations. From arbitrary angles use the growth to balanced targets in \cite[proof of Theorem 8.1]{IV}. It reaches balance or loss at time \(\tau\le\pi/2\), and
\(G(\theta)=\Ex_\theta[e^{y\tau}G(\theta_\tau);\,\text{balance}]\).
Loss gives zero in the chosen reading. Boundedness of \(e^{\tau H}\) on the block extends \(|F_x|\le C_xG\) to the whole chamber. The same bound holds for \(Hx\).

\emph{The first angular eigenvalues.}
Write \(\mathcal A=\sum_i\mathcal L_i/4\), \(\rho=G^4\) and \(u_x=F_x/G\). Direct logarithmic differentiation yields
\[
 G^{-1}(\mathcal A+y)(Gu)=\tfrac34\rho^{-1}
       \operatorname{div}(\rho\nabla u),\qquad
 -\tfrac34\rho^{-1}\operatorname{div}(\rho\nabla u_x)=u_{(H-y)x}.
\]
Both \(u_x\) and the forcing term \(u_{(H-y)x}\) are bounded by the preceding estimate. To integrate by parts, cut off each collision gap at \(\epsilon\), using a transition on \([\epsilon,2\epsilon]\). There \(\rho\le C\epsilon^{4/3}\), so the integral of the squared cutoff gradient against \(\rho\) is \(O(\epsilon^{1/3})\). Testing with the squared cutoff times \(\overline{u_x}\), and absorbing the cross term by Cauchy's inequality, gives finite weighted Dirichlet energy. The cross terms then tend to zero when testing two readings against each other. There is no boundary term at simultaneous collisions. The angular operator is consequently Hermitian on the finite invariant image, with energy \(\tfrac34\int|\nabla u|^2\rho\). In particular its eigenvalues are real and its Jordan part vanishes there.

Set \(\phi=(\theta_1+\cdots+\theta_4)/4\). In spin \(m\) a reading has the factor \(e^{im\phi}\) (reversing the frame convention changes the sign of \(m\)). The energy of the common angle per unit squared norm is \(3m^2/16\). The relative angles range over the bounded convex chamber in \(\sum\theta_i=0\) cut out by the four cyclic inequalities. For a tangent vector \(q\) with \(\sum_iq_i=0\),
\[
 D^2(-\log\rho)[q,q]=
 \tfrac13\sum_{i<j}\csc^2\!\frac{\theta_i-\theta_j}{2}(q_i-q_j)^2
 \ \ge\ \tfrac43|q|^2 .
\]
The Brascamp--Lieb variance inequality \cite{BL} bounds the variance of a relative-angle function by \(3/4\) times its gradient energy with weight \(\rho\). It applies first on convex subchambers with all gaps at least \(\epsilon\), then on the full chamber by exhaustion and finite energy. The relative-angle spectral gap in our time convention is therefore at least one. More explicitly, averaging the weak equation over the relative angles shows that the constant part has eigenvalue \(y+3m^2/16\). Testing the mean-zero part against itself puts its eigenvalue at least one higher. Thus every nonzero reading below \(y+1\) is a multiple of \(G e^{im\phi}\) and has dimension \(y+3m^2/16\). A cyclic shift by two places exchanges the two open banks, leaves their reading unchanged and increases \(\phi\) by \(\pi\). Consequently \(m\) is even.

In each of \(Y_4/N\) and \(N^0\) injectivity gives at most one dimension for each of \((y,0),(2,2),(2,-2)\) below \(y+1\). The intervening quotient \(N/N^0\) contains only the vacuum. Lemma~\ref{lem:even-scalar} identifies the scalar range. Proposition~\ref{prop:stress} gives two independent vectors \(T,t\) at \((2,2)\), since \(L_2t=b\id\ne0\), \(L_2T=0\), and \(T\ne0\) by its Ward action on \(\Phi\). Reflection supplies the other two. This exhausts the possibilities in the filtration, including extensions between its parts.
\end{proof}

\begin{lemma}[Ward pairings for separated stress partners]\label{lem:partner-ward}
At separated punctures the singular terms at a \(t_\ell(z)\) insertion are
\[
\begin{aligned}
 T(w)t_\ell(z)&\sim\frac{b\id}{(w-z)^4}
       +\frac{2t_\ell(z)+T(z)}{(w-z)^2}
       +\frac{\partial t_\ell(z)}{w-z},\\
 \bar T(w)t_\ell(z)&\sim\frac{T(z)}{(\bar w-\bar z)^2}
       +\frac{\bar\partial t_\ell(z)}{\bar w-\bar z}.
\end{aligned}
\]
Reflection gives the formulas for \(\bar t_\ell\). On the sphere
\[
 \langle t\bar t\rangle=0,\qquad
 \langle \E tt\rangle=\langle \E t\bar t\rangle=0
\]
for all reference lengths.
\end{lemma}
\begin{proof}
Apply the Ward vector field \(w^2\) about zero to \(G(u)=[\E(u)L_\ell(0)]\), holding \(\ell\) fixed. Its action is \((u^2\partial_u+2h_Eu)G(u)\), with \(h_E=5/8\). Lemma~\ref{lem:spin} gives \(\Pi_1G(u)=0\) identically in \(u\), hence also after differentiating. Since \(L_1\) lowers dimension by one and spin by one, the dimension-one, spin-one projection of this Ward identity gives \(L_1\Pi_{2,2}G(u)=0\). The barred equation with the appropriate spin projection gives \(\bar L_1\Pi_{2,2}G(u)=0\). We may now put \(\ell=|u|\). Also \(L_1T=\bar L_1T=0\). The mode \(\bar L_2t\) would have dimension zero and spin four, whereas the zero block is scalar. Higher positive modes have targets of negative real dimension. Proposition~\ref{prop:stress} gives the remaining modes, and translation gives the simple poles. The formulas hold with another puncture present: represent that puncture on a smaller private circle, approximate there in \(X\), and sew to the fixed contour. Lemma~\ref{lem:sew}, the estimate \eqref{eq:mode} and Proposition~\ref{prop:puncture} pass the Ward identity to the limit. The sphere bound at infinity in Theorem~\ref{th:ward} then determines the separated stress correlation from its poles.

The two-point Ward identities first give zero for \(\langle\E T\rangle,\langle\E t\rangle\) and their reflections by unequal weights. They also give zero for the opposite-spin two-point functions of the stress cells. First apply the identities to \(T,\bar T\), then to one partner, then to both; at each step the inhomogeneous terms are the preceding zero two-point functions. In particular \(\langle t\bar t\rangle=0\). A stress replacement in either three-point function of the statement likewise gives zero: move the stress contour to the remaining two fields, using these two-point values and \(\langle\E\rangle=0\) for a possible fourth pole. The three-point functions consequently obey the ordinary global covariance equations.

Put the thermal insertion at \(z\) and \(t\) at zero. With \(t\) at infinity, the possible three-point power is \(z^{-5/8}\bar z^{-5/8}\). With \(\bar t\) at infinity it is \(z^{-21/8}\bar z^{11/8}\). The barred null operator at \(z\), after moving its contour to zero and infinity, acts on either power by
\(-\bar z^{-1}\partial_{\bar z}-\tfrac23\partial_{\bar z}^2\). The barred weight of \(t(0)\) is zero, its stress replacement has just vanished, and a fourth pole multiplies a zero two-point function. On the two barred powers the respective multipliers, after removing \(\bar z^{-2}\), are \(-5/96\) and \(-55/32\). Proposition~\ref{prop:strongnull} therefore forces both three-point coefficients to vanish.
\end{proof}

Write \(r=|\delta|\), \(\theta=\arg\delta\), and choose reference length \(r\) for the two incoming partners. In the following formulas a field on the right is at the midpoint. Define
\[
 \begin{aligned}
 J_0&=\langle t_1(1)t_1(0)\rangle,\\
 A_3&=4\langle t_2(0)t_{1/2}(1)t_2(2)\rangle,\qquad
 B_3=4\langle t_1(0)t_1(1)\bar t_2(2)\rangle .
 \end{aligned}
\]
An insertion at infinity uses the local coordinate \(1/z\) there. These choices fix the finite parts of the logarithmic three-point correlations. The coefficients \(g_{++},g_{+-}\) below are the coefficients of \(\E\) on the real unit pair in the two products.

\begin{lemma}[The equal-spin product]\label{lem:tt}
On a fixed unit cut about the midpoint, for any \(0<\sigma<1/4\),
\[
\begin{aligned}
 r^4[t_r(\delta/2)t_r(-\delta/2)]
 ={}&e^{-4i\theta}\bigl(J_0\id+r^{5/4}g_{++}\E\bigr)\\
 &+r^2e^{-2i\theta}(c_t\,t_r+c_T T)
   +r^2e^{-6i\theta}(\bar t_r+q_0\bar T)
   +O_X(r^{2+\sigma}),
\end{aligned}
\]
where \(c_t b=2J_0+b,\ c_t J_0+c_T b=A_3,\ J_0+q_0b=B_3\).
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:even-scalar} and \ref{lem:four-even} to the physical unit pair. Its plane closure is \(J_0\). In the scalar block a distant \(\E\) pairs to zero with \(\E\) and to \(\C>0\) with \(L_\ell\). The vanishing of \(\langle \E tt\rangle\) in Lemma~\ref{lem:partner-ward} therefore removes the \(L_\ell\) component.

For the spin components, first put \(T\) or \(\bar T\) at infinity. At unit reference the two global zero-mode Ward identities give \(F(z)=\langle t_1(z)t_1(0)\rangle=z^{-4}(J_0-2b\log|z|^2)\), since replacing either partner by \(T\) gives \(bz^{-4}\). Thus \(\partial_zF(1)=-4J_0-2b\) and \(\partial_{\bar z}F(1)=-2b\). At endpoints \(\pm1/2\) the coefficient at infinity comes from the Ward vector field \(w^3\). The simple poles contribute one quarter of the corresponding derivative, the double poles contribute \(3(2J_0+b)/2\) and \(3b/2\), respectively, and the fourth poles multiply zero one-point functions. This gives \(2J_0+b\) and \(b\). Since \(\langle Tt\rangle\) has coefficient \(b\) and \(\langle TT\rangle=0\), the coefficients of \(t,\bar t\) are \((2J_0+b)/b\) and one.

For an exterior partner use \(f(z)=2/(z+3/2)\). It sends \(\infty,1/2,-1/2\) to \(0,1,2\). In the specified charts the absolute derivatives are \(2,1/2,2\). For these real derivatives, three spin-two fields give the factor four and the transported reference lengths in \(A_3\). For the test with a barred field at infinity, the map \(2-f(z)\) sends that field to \(2\) and the two unbarred fields to \(0,1\), with the same absolute derivatives. In this configuration the reference lengths of the two unbarred fields may be changed to one, since their stress replacements are zero by the mixed Ward identity. This gives \(B_3\). Pairing the two stress cells with exterior partners gives the remaining two equations. Rotation supplies the three displayed phases. Finally, propagate the unit pair with its reference lengths carried along by dilation. Lemma~\ref{lem:four-even} and \eqref{eq:finite}, applied at any cutoff strictly between \(2+\sigma\) and \(9/4\), give the error in \(X\), including the effect of a fixed power of \(\log r\).
\end{proof}

\begin{lemma}[The opposite-spin product]\label{lem:tmixed}
On the same cut and in the same range of \(\sigma\),
\[
 r^4[t_r(\delta/2)\bar t_r(-\delta/2)]
  =g_{+-}r^{5/4}\E+\frac{B_3}{b}r^2
       (e^{2i\theta}T+e^{-2i\theta}\bar T)+O_X(r^{2+\sigma}).
\]
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:even-scalar} and \ref{lem:four-even} apply to the mixed unit pair. Its plane closure is zero by \(\langle t\bar t\rangle=0\); its pairing with a distant \(\E\) is zero by \(\langle\E t\bar t\rangle=0\). These remove respectively the vacuum and \(L_\ell\). Inserting \(T\) or \(\bar T\) in the exterior gives zero by Lemma~\ref{lem:partner-ward}, since the opposite-spin two-point function, its replacements and the one-point functions all vanish. As \(b\ne0\), both partner coefficients vanish. With an exterior \(t\), the map \(2/(z+3/2)\) gives \(4\langle t_2(0)t_{1/2}(1)\bar t_2(2)\rangle=B_3\). Only the finite part of the lone barred field matters for this reference change. Reflection in the imaginary axis interchanges the stress cells and the two endpoints, giving the same coefficient for \(\bar T\). Finally rotate the unit pair and apply the collar remainder as in Lemma~\ref{lem:tt}.
\end{proof}

\subsection{The thermal projection and the relation between stress amplitudes}
We use the thermal null equation for a four-point function with a stress partner at infinity. Let \(C_{Ltt}\) and \(C_{L\bar t t}\) be the reduced three-point coefficients in the two spin-two channels, normalized by the mixed two-point coefficient \(\C\), so that the scalar exchange coefficients are \(g_{++}=C_{Ltt}/\C,\ g_{+-}=C_{L\bar t t}/\C\). Let \(C_{LLL}\) denote the reduced three-\(L\) coefficient of \cite[Proposition~10.1]{IV}, in the same reference convention. Equivalently the local mixed branch coefficients of \(\langle\E(z)L_1(0)L_1(1)t(\infty)\rangle\) are \(-\C C_{Ltt}/8,-\C C_{L\bar t t}/8\). The equality with the branch coefficients follows by pairing the spin projections of \([\E L]\) in Proposition~\ref{prop:stress} with the other two fields. Any \(T\) replacement gives zero by their Ward identities.

\begin{lemma}[The scalar part of the stress--thermal product]\label{lem:tenergy}
For \(z\ne0\) inside a protected disk there is a scalar coefficient \(d_\ell(z)\) such that
\[
 \Pi_{\le y}[t_\ell(z)\E(0)]
    =\frac{b}{\kappa z^2}L_\ell(0)+d_\ell(z)\E(0).
\]
For fixed distinct \(u,v\ne0\) and any fixed reference lengths at the exterior points,
\[
 \lim_{z\to0} z^2\langle t_\ell(z)\E(0)L(u)L(v)\rangle
 =\frac{b\,C_{LLL}}{\kappa |u|^y|v|^y|u-v|^y}.
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem:even-scalar} places this physical product in \(Y_2\) and identifies the entire range through \(y\). Its vacuum value \(\langle t_\ell\E\rangle\) vanishes by the two-point Ward identity. To determine its \(L_\ell\) coefficient, first insert \(t\) at infinity against two thermal fields. Rotation and dilation select the dimension-two spin-two block there, since the replacement at infinity gives \(\langle T\E\E\rangle=0\) by the stress Ward identity. Lemma~\ref{lem:spin} gives the vector \((\C/\kappa)u^2|u|^{-5/2}T\) for that block of \([\E(u)\E(0)]\). Pairing with \(t\) gives the reduced three-point coefficient \(b\C/\kappa\). By Lemma~\ref{lem:partner-ward}, \(t\) has no third pole, and its replacement under a M\"obius change of chart again gives \(\langle T\E\E\rangle=0\). Moving one thermal field to infinity therefore gives
\[
 \langle\E(\infty)t_\ell(z)\E(0)\rangle
     =b\C/(\kappa z^2).
\]
Since \(\langle\E(\infty)L_\ell(0)\rangle=\C\) and \(\langle\E\E\rangle=0\), this proves the first formula.

Now close the product with \(L(u),L(v)\) on fixed disjoint disks. The scalar table in \cite[Proposition~10.1]{IV} shows that \(\langle\E LL\rangle=0\) and that the ordinary three-\(L\) correlation is \(C_{LLL}/(|u|^y|v|^y|u-v|^y)\) with the third point at zero. The \(d_\ell(z)\) term consequently gives zero. By Theorem~\ref{th:spectral} one can choose \(\epsilon>0\) so that \((y,y+\epsilon]\) contains no spectral real part. Apply \eqref{eq:finite} at \(y+\epsilon\) to the unit-separation pair. After multiplication by \(z^2\) the error is \(O(|z|^\epsilon(1+|\log |z||)^k)\) for some fixed \(k\). The logarithm allows for the reference change of the incoming partner; its lower field \(T\) is covered by the same estimate. Bounded sewing gives the asserted limit. Thus a test by two exterior logarithmic fields has no additional scalar at this order.
\end{proof}

\begin{proposition}[The two scalar stress amplitudes]\label{prop:amplitudes}
The scalar exchange coefficients satisfy
\begin{equation}\label{eq:amp}
 g_{++}=-\frac{65b}{112\kappa\C^2}
 \left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2 C_{LLL},
 \qquad 39g_{+-}=7g_{++}.
\end{equation}
Here \(\Gamma\) is Euler's gamma function.
\end{proposition}
\begin{proof}
The scalar table \cite[Proposition~10.1]{IV} gives \(\langle\E\E\E\rangle=\langle\E\E L\rangle=\langle\E LL\rangle=0\). The two-point Ward laws give \(\langle\E t\rangle=\langle Lt\rangle=\langle \E T\rangle=\langle LT\rangle=0\) by unequal weights, successively removing the lower partners. Moving a stress contour to the separated insertions shows that each corresponding single-stress replacement vanishes.

For the auxiliary four-point functions with entries \((\E,\E,\E,t)\) and \((\E,\E,L,t)\), put the first three at \(z,0,1\) and the last at infinity. In that order the lower logarithmic replacements vanish. Eliminating the second derivative between the two chiral null equations at \(z,0\) gives the first-order relation
\[
 (H_\infty-5/8)\left[-\tfrac43(z-1)f'
       +\left(\tfrac{2H_\infty}3-\tfrac34-\tfrac1z\right)f\right]=0 .
\]
Here \(H_\infty\) denotes the chiral weight, equal to \(2\) or \(0\). At \(1\) a nonzero solution would have exponent \(-5/16\) or \(-21/16\), respectively. The indicial roots of the null equation there are \(-5/4,3/4\), so neither auxiliary amplitude survives. It follows that both null equations on the desired four-point function are homogeneous. The fourth pole of the \(t\) Ward law multiplies \(\langle \E LL\rangle=0\). The vacuum product at zero is absent by \(\langle Lt\rangle=0\). Its chiral equation is
\[
 \frac23 f''+\frac{2z-1}{z(z-1)}f'
 -\left(\frac5{8z^2}+\frac5{8(z-1)^2}
       -\frac{15/8-H_\infty}{z(z-1)}\right)f=0 .
\]
Inverting at infinity sends the thermal point to \(1/z\) and multiplies its correlation by \(|z|^{-5/2}\). Lemma~\ref{lem:tenergy}, with the remaining two \(L\)'s at unit separation in the three-point normalization, therefore fixes the leading term to be \(K_\infty z^{3/4}\bar z^{-5/4}\), with \(K_\infty=b C_{LLL}/\kappa\).

After removing \([z(1-z)]^{3/4}\) the two chiral equations are the Gauss equations with \((A,B;c)=(17/4,3/4;3)\) and \((11/4,9/4;3)\). In each let \(u\) be the regular solution and \(v\) the solution with irregular leading coefficient one, with the prefactor restored. The coefficient of \(u\log z\) in \(v\) is \(-(A-2)(A-1)(B-2)(B-1)/2\) by the resonant two-step recurrence. It equals \(-585/512\) and \(-105/512\), respectively. The product of the two irregular branches would have the excluded vacuum power. Hence the single-valued correlation near zero has the form \(a_0u_h v_a+b_0v_h u_a+c_0u_hu_a\), where \(a_0=-\C^2g_{++}/8\) and \(b_0=-\C^2g_{+-}/8\) are the mixed branch coefficients. A positive circuit around zero adds opposite increments to \(\log z\) and \(\log\bar z\). Its \(u_hu_a\) coefficient therefore gives \(585b_0=105a_0\), or \(39b_0=7a_0\), without division. Here the subscript \(a\) denotes the antiholomorphic solution. On the negative real axis the two regular solutions have connection coefficients
\[
 \gamma_h=\frac{2\Gamma(7/2)}{\Gamma(17/4)\Gamma(9/4)},\qquad
 \gamma_a=\frac{2\Gamma(1/2)}{\Gamma(11/4)\Gamma(3/4)}
\]
for their larger power at infinity. These are the Gauss connection coefficients \cite[Section 15.8]{DLMF}. To obtain them directly from Euler's integral \cite[Section 15.6]{DLMF}, take the smaller upper parameter \(B\) and write
\[
 {}_2F_1(A,B;3;-x)
 =\frac{\Gamma(3)}{\Gamma(B)\Gamma(3-B)}
 \int_0^1 t^{B-1}(1-t)^{2-B}(1+xt)^{-A}\,dt .
\]
Here \(0<B<3\) and \(A>B\). Split at \(t=1/2\), rescale \(t=u/x\) on the first half, and use dominated convergence. The other half is \(O(x^{-A})\); the first gives \(x^{-B}\) times \(\Gamma(3)\Gamma(A-B)/[\Gamma(A)\Gamma(3-B)]\) to leading order. The antiholomorphic Wronskians of regular/irregular branches at zero and the two ordered infinity branches have leading constants \(-2\) and \(1/2\) in the common factor \([x(1+x)]^{-3/2}\), \(x=-z>0\). To compare coefficients, denote the two antiholomorphic infinity solutions by \(p,q\), with leading powers \(x^{-3/4},x^{-5/4}\), respectively. Writing \(W(f,g)=fg'-f'g\), the coefficient of \(v_a\) in \(q\) is \(W(u_a,q)/W(u_a,v_a)=\gamma_a/4\), by the two Wronskians. The coefficient of the larger holomorphic infinity branch multiplying \(v_a\) is \(a_0\gamma_h\) at zero and \(K_\infty\gamma_a/4\) at infinity. The product with \(p\) at that same holomorphic power has half-integer spin and is excluded by single-valuedness. Thus \(K_\infty=4\gamma_h a_0/\gamma_a=(896/65)[\Gamma(3/4)/\Gamma(1/4)]^2a_0\). Substituting \(a_0=-\C^2g_{++}/8\) gives \eqref{eq:amp}. \end{proof}

Since \(b=-5\), \(\kappa>0\) and \(\C>0\), equation~\eqref{eq:amp} shows that \(g_{++}\ne0\) is equivalent to \(C_{LLL}\ne0\). The positive triangular connection in Proposition~\ref{prop:triangle} selects one wiring of six marked roots. The ordinary \(C_{LLL}\) also includes the other wirings and the subtractions defining the finite parts. For a direct expression in the ordinary density correlation, let \(Q_r^{(i)}\) be the centered density pair in \eqref{eq:pair} at \(z_i\), \(i=1,2,3\), with fixed disjoint protecting disks. Then
\[
 \lim_{r\downarrow0}\Big\langle\prod_{i=1}^3 Q_r^{(i)}\Big\rangle
     =\frac{C_{LLL}}{\prod_{i<j}|z_i-z_j|^{5/4}} .
\]
Indeed \eqref{eq:pair} and bounded sewing give a remainder \(O(r^\eta(1+|\log r|)^3)\). Every main term containing \(\E\) vanishes by \cite[Proposition 10.1]{IV}. The one remaining term is the ordinary three-\(L\) correlation. Whether this limit is nonzero remains open. Equation~\eqref{eq:amp} and Theorem~\ref{th:main} hold for either value.

\begin{corollary}[The scalar logarithmic normalization]\label{cor:kappa-circle}
In the disk normalization of Paper~II, with the density two-point function
normalized to $|u-v|^{-5/24}$,
\[
 \kappa C_\circ=\frac13\left(\frac{\Gamma(3/4)}{\Gamma(1/4)}\right)^2
       =\frac{5}{36\mathfrak k}=0.0380788817537053021\ldots,
 \qquad
 \mathfrak k=\frac5{12}\left(\frac{\Gamma(1/4)}{\Gamma(3/4)}\right)^2.
\]
\end{corollary}
\begin{proof}
Write $R_\Gamma=\Gamma(1/4)/\Gamma(3/4)$. Test the dimension-two,
spin-two projection of $\E(w)\E(z)$ against two separated densities.
Lemma~\ref{lem:spin} gives $C_\circ/\kappa$ as the multiplier of
$(w-z)^2|w-z|^{-5/2}\langle T(z)\Phi(u)\Phi(v)\rangle$.
The same coefficient in \cite[Proposition~14.2, (14.16)]{II} is
$3R_\Gamma^2 C_\circ^2$. The Ward identity gives a nonzero test:
the stress three-point function divided by the density two-point function is
$\tfrac5{96}(u-v)^2/[(z-u)^2(z-v)^2]$. Equating the multipliers and
using $C_\circ>0$ proves the formula.

One can also obtain the normalization from the scalar equation of Papers~II--III.
Use $z=-x$, $x>0$, and the functions
\[
 F_0=\langle\E(\infty)\Phi(1)\E(z)\Phi(0)\rangle,\qquad
 G=\langle L_1(\infty)\Phi(1)\E(z)\Phi(0)\rangle
\]
in the inversion chart of \cite[Section~10]{III}. Dilating by $1/x$ brings
the two densities to separation $1/x$ and the thermal insertion to $-1$.
The leading density-pair term is the vacuum, with coefficient one after
including the density multipliers. By \cite[Theorem~5.1, (5.8) and (5.85)]{III},
the remaining normalized pair is $O(x^{-5/4}(1+\log x))$ on a fixed cut.
The change of reference at infinity adds a multiple of $\log x$ times the
thermal field. Its vacuum-pair contribution vanishes by
\cite[Section~14.3]{II}, and the additional logarithm still leaves a vanishing
error. Thus $F_0(-x)\to0$ and $G(-x)\to C_\circ$.

The Gauss parameters of the auxiliary solution $F_\delta$ in
\cite[(10.6)--(10.11)]{III} are denoted there by $a,b,c$. Here we write
$\alpha=-1/4-\sqrt{1+3\delta/2}$, $\beta=-1/2-\alpha$ and $\gamma=1/4$,
respectively. Set
\[
 b_\Gamma(\delta)=\frac{\Gamma(\gamma)\Gamma(\beta-\alpha)}{\Gamma(\beta)\Gamma(\gamma-\alpha)},\qquad
 s_\pi(\delta)=\frac{\sin(\pi \alpha)\sin(\pi(\gamma-\beta))}
         {\sin(\pi \beta)\sin(\pi(\gamma-\alpha))}.
\]
The larger power at infinity has coefficient
$m_\infty(\delta)=b_\Gamma(\delta)^2(1-s_\pi(\delta))$ in $F_\delta/C_\circ^2$.
Indeed the second zero-basis block has leading magnitude
$\Gamma(2-\gamma)\Gamma(\beta-\alpha)/[\Gamma(\beta-\gamma+1)\Gamma(1-\alpha)]$.
Multiplying its square by the relative coefficient in \cite[(10.9)]{III}
and applying Euler's reflection formula gives $-b_\Gamma^2s_\pi$.
At $\delta=0$, $b_\Gamma(0)=2R_\Gamma/\sqrt\pi$, $s_\pi(0)=1$, and logarithmic differentiation
of the sine quotient gives $s_\pi'(0)=3\pi/2$. Hence $m_\infty(0)=0$ and
$m_\infty'(0)=-6R_\Gamma^2$.

To justify differentiation at the resonance, take $|\delta|=\epsilon$ sufficiently small.
On this circle the two exponents at
infinity have nonintegral difference. The Gauss connection formula
\cite[Section~15.8]{DLMF} gives
$F_\delta(-x)/C_\circ^2=m_\infty(\delta)x^{-5/2-2\alpha}+O(x^{-1/2})$ uniformly
on the circle. Here the real-axis block products are continued analytically
in $\delta$ by multiplying the upper and lower boundary values. The next
term of the leading branch loses one power of $x$, and the other branch
loses $\beta-\alpha$, close to two. Cauchy's formula therefore bounds the derivative
of the remainder at zero by $O_\epsilon(x^{-1/2})$. Since $m_\infty(0)=0$, the
derivative of the exponent contributes no logarithm. Letting $x\to\infty$
in $G=(C_{LL}/C_\circ)F_0-(\kappa/2)\partial_\delta F_\delta|_0$ now gives
$C_\circ=3\kappa C_\circ^2R_\Gamma^2$.
\end{proof}

\paragraph{Comparison with the Potts amplitude.}
Parameterize the critical Potts continuation by $Q=4\cos^2(\pi/p)$ near
$p=3/2$, the value corresponding to $Q=1$. Here $p$ is the reciprocal of the parameter $\beta^2$ of \cite[(1.1)--(1.3)]{He}. Normalize both two-point functions
to one in their standard frames. Then $C_{\sigma\sigma\varepsilon}^2$
is the energy-channel amplitude relative to the identity in the four-spin
function. The interchiral bootstrap of \cite[Section~4.1.1]{HJS}, in the
form \cite[(3.12)--(3.14)]{He}, gives at index $i=1$
\[
 C_{\sigma\sigma\varepsilon}^2
 =2^{4-6p}
 \frac{\Gamma((1-p)/2)\Gamma(3/2-p)\Gamma(p/2)\Gamma(p)}
 {\Gamma(1-p/2)\Gamma((1+p)/2)\Gamma(1-p)\Gamma(p-1/2)}.
\]
Only $\Gamma(3/2-p)$ has a pole there. The remaining factors at $p=3/2$
give $1/(8R_\Gamma^2)$ by the gamma recurrence. Since
$Q'(3/2)=-8\pi/(3\sqrt3)$, the residue with respect to $Q$ is
\[
 \operatorname*{Res}_{Q=1} C_{\sigma\sigma\varepsilon}^2
   =\frac{\pi}{3\sqrt3\,R_\Gamma^2}.
\]
The Kac weights in \cite[(1.3)]{He} give the energy and two-hull scaling dimensions
\[
 x_\varepsilon=2h_{2,1}=\frac{3p-2}{2},\qquad
 x_{0,2}=2h_{0,2}=\frac{3/p+2-p}{2}.
\]
They coincide at $p=3/2$, where their difference has derivative $8/3$
with respect to $p$. Dividing by $Q'(3/2)$ gives
\[
 -\left.\frac{d(x_\varepsilon-x_{0,2})}{dQ}\right|_{Q=1}
 =\frac{\sqrt3}{\pi},\qquad
 \frac{\sqrt3}{\pi}\operatorname*{Res}_{Q=1} C_{\sigma\sigma\varepsilon}^2
 =\frac{1}{3R_\Gamma^2}=\kappa C_\circ .
\]
This comparison uses the generic-$Q$ Potts amplitude. The two calculations
in the proof use only the percolation fields at $Q=1$.

\section{Thermal insertion and the span of local fields}\label{sec:stable}
A possible state outside the span of local fields would survive no test at any fixed scaling dimension. The thermal field has a differential equation which allows us to track what happens to such a remainder after another insertion.

Let \(M\) be the closed span of the root vectors of \(H\), and \(q:X\to X/M\) the quotient with its usual distance norm. Every positive collar on the quotient has spectral radius zero: all its nonzero finite Riesz blocks lift to blocks on \(X\) and lie in \(M\). Equivalently, \eqref{eq:finite} implies
\begin{equation}\label{eq:flat}
       \|\widehat P_s\|_{X/M}\le C_A e^{-As}\qquad(s\ge1,\ A>0)
\end{equation}
by evaluating the remainder on representatives of nearly minimal norm. A hat denotes passage to the quotient. Its generator \(H_Q\) has empty spectrum, since the Laplace resolvent integral converges in norm at every complex parameter by \eqref{eq:flat} and continues the resolvent identity.

\begin{theorem}[Stability under a thermal insertion]\label{th:stable}
Every bounded separated insertion of \(\E\) maps \(M\) into \(M\).
\end{theorem}
\begin{proof}
The modes descend on collared quotient vectors. If \(y\in M\cap\mathcal D\), then \(P_u L_n y=e^{nu}L_n P_u y\) lies in \(M\) since \(L_n P_u\) is bounded and shifts a finite root block to another such block or zero. Let \(u\downarrow0\). We first take a root input \(v\) at the origin with chiral weights \((h_0,\bar h_0)\). Its orbit under nonnegative modes, including zero-mode partners, lies in a finite-dimensional space \(U\) by Proposition~\ref{prop:puncture}. For a vector \(u\) in bidegree \((a,b)\) below \(v\), write
\[
 F_u(z)=q[\E(z)u(0)],\qquad G_u(z)=z^{-a}\bar z^{-b}F_u(z).
\]
Here \(a,b\) count the losses in the two weights. The null equation reads
\begin{equation}\label{eq:quotnull}
 \tfrac23 (F_u)_{zz}=\sum_{m\ge1}z^{m-2} L_{-m}F_u
 -z^{-1}(F_u)_z+z^{-2}F_{L_0u}+\sum_{n\ge1}z^{-n-2}F_{L_nu}.
\end{equation}
It follows by expanding the exterior stress contour and shrinking one inner contour around \(u\). The inner sum terminates. The barred equation follows by reflection. Zero-mode covariance replaces \(z\partial_z\) on \(G\) by \(L_0-5/8-h_0\) and a finite matrix (the nilpotent input term, with the bidegree adjustment when acting on \(F\)). The factors \(z^{-n}F_{L_nu}\) have exactly the bidegree needed to remove their negative powers. Consequently each equation on the finite column \(G\) has the form
\[
 {\cal Q}_+(L_0)G=\sum_{m\ge1}z^mL_{-m}G,\qquad
 {\cal Q}_-(\bar L_0)G=\sum_{m\ge1}\bar z^m\bar L_{-m}G ,
\]
where \({\cal Q}_\pm\) are matrix polynomials with leading term \(2w^2I/3\). For example if \(A\) is the diagonal holomorphic degree matrix, \(N\) the input nilpotent acting on columns, and \((KG)_u=\sum_{n>0}G_{L_nu}\), then
\({\cal Q}_+(w)=\frac23(w-5/8-h_0-N+A)^2+
\frac13(w-5/8-h_0-N+A)-h_0I+A-N-K\).

For integers \(c\ge0\), the inverse of \({\cal Q}_\pm((H_Q+c)/2)\) is bounded by \(C_v/(1+c)^2\). At the finitely many small \(c\), use the adjugate polynomial and the resolvents of \(H_Q\) at the finitely many roots of its scalar determinant. The inverse rational matrix is strictly proper. For large \(c\), factor the leading square and use \(\|(H_Q+c)^{-1}\|\le1/c\) for the contraction semigroup. At output spin \(j\), use the holomorphic equation for \(j\ge0\) and the barred one for \(j<0\); the argument is \((H_Q+|j|)/2\). Iterate at a positive radius \(r\) where \(G(r)=\widehat P_\delta W(r)\) with a common spare collar \(\delta>0\), rescaling the input orbit as necessary. Each negative mode raises dimension by its positive index \(m\). Moving the inverses to its right therefore increases their shift by \(m\); this follows from the collar intertwining by Laplace transformation. After \(k\) substitutions the \(i\)-th inverse has shift at least \(k-i+1\). Their product has norm at most \(C_v^k/(k!)^2\). Allocate width \(\delta/k\) to each mode in \eqref{eq:mode}; for a word of total index \(m\) this costs at most \(C^k(k/\delta)^{2k}e^{\delta m}\) for \(0<\delta\le1\). The spin projection has norm at most one. Summing each positive index gives the bound
\begin{equation}\label{eq:iter}
 \|G_j(r)\|\le \|W(r)\|\frac{k^{2k}}{(k!)^2}
 \left[\frac{CC_v}{\delta^2}\frac{re^\delta}{1-re^\delta}\right]^k .
\end{equation}
Finite-depth substitutions are justified by this same absolutely summable majorant on spare collars. Since \(k!\ge(k/e)^k\), the right side tends to zero for all sufficiently small fixed \(r\). All spin projections vanish. The Fej\'er means of the rotation action converge strongly by continuity, so \(G=0\) on a punctured neighborhood.

To continue to other separated positions, work on a segment in a compact subdisk avoiding the origin. In \eqref{eq:quotnull} write \(F_{zz}=A(z)F+B(z)F_z\), where \(A\) contains one possible stress contour and bounded input matrices, and \(B\) is scalar; the barred equation has the conjugate form. For \(Y=(F,F_z,F_{\bar z},F_{z\bar z})\) the derivative along a line is a first-order system. Its terms with stress map grade \(g\) to \(g+1\), with respective grades \(0,1,1,2\); every other term lowers grade by at most one. This follows by differentiating the last component with the two null equations, using \(\partial_{\bar z} A=\partial_z\bar A=0\). Thus a term in a \(k\)-fold iteration contains at most \((k+2)/2\) stresses. Their positions stay separated from the cuts; summing the geometric mode weights on a slightly smaller disk and dividing a common collar among them costs at most \(C^{k+1}(k+2)^{k+2}\). All four components have uniformly bounded representatives behind that collar by the separated Ward derivative estimates in Theorem~\ref{th:ward}, applied on the fixed smaller cut before the bounded external sewing. The time-ordered simplex of a segment of length \(h\) has volume \(h^k/k!\). For sufficiently small \(h\) the resulting remainder tends to zero, so zero initial data imply zero throughout that segment. Finitely many such segments reach any separated position along a compact path. The result holds on every finite input block. Bounded separated insertion and closure now give it on \(M\).
\end{proof}

Neutral thermal operations between two protected cuts preserve \(M\) under the operator comparison in Proposition~\ref{prop:force}. Indeed each separated Taylor coefficient is an integral of successive insertions from Theorem~\ref{th:stable}, and the uniform bounds of Section~\ref{sec:thermal} give continuation and forcing before an arbitrary unit input is attached. For states with no odd blocks, start from the vacuum, force the colored bodies and apply the finite-bank approximation of Theorem~\ref{th:gen}. For states with one odd block, begin with the root state \(\Phi\) at the center of a chamber. Route a forced open branch from that chamber to the selected block, with closed guards; the other banks can be prepared as neutral bodies in the same exterior. Dividing by the chamber's positive one-arm factor and exhausting the windows gives the desired state. For any selected block draw the entire finite forest inside the hull. A homeomorphism of its interior fixed near the boundary can move an interior point of the selected tree to the center. Thicken and smooth the new forest within its positive disjointness margins, leaving a round critical chamber at the center. This constructs a new geometric preparation of the prescribed record and requires no transport of a state by that homeomorphism. The finite-net approximation then gives every collared preparation with at most one odd block in \(M\).

\section{Annular crossings and completeness}\label{sec:phase}
Consider an annulus with the same number of open arcs on each boundary. If all of them cross separately, the only possible matchings are cyclic shifts. Taking their finite Fourier transform lets us distinguish their contributions even when the probabilities enter with opposite signs.

Put \(N\ge2\) open banks alternating with \(N\) closed guards on each boundary of \(e^{-p}<|z|<1\); \(n=2N\) is the number of endpoints on each circle. Denote the two counterclockwise ordered lists of endpoint angles by \(\theta,\varphi\), taking a simultaneous full turn of either list modulo \(2\pi\). For a character \(\chi(k)=e^{2\pi i j k/N}\) of cyclic shifts \(k\), let
\[
 F_\chi(p;\theta,\varphi)=\sum_{k=0}^{N-1}\chi(k)
 \Prob(\text{all \(N\) banks cross distinctly with shift \(k\)}).
\]
We measure crossings before identifying banks already joined by the interior state. The probabilities are unconditioned, so \(|F_\chi|\le1\). Figure~\ref{fig:cyclic} gives two shifts when $N=4$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,scale=1.04]
\foreach \x/\d/\lab in {0/0/{shift \(0\)},4.2/1/{shift \(1\)}}{
 \begin{scope}[xshift=\x cm]
 \draw[gray!75] (0,0) circle (.53) (0,0) circle (1.14);
 \foreach \i in {0,1,2,3}{
  \pgfmathsetmacro{\angleA}{90*\i+20}
  \draw[teal!70!black,line width=1.9pt]
   plot[domain=0:1,samples=25,variable=\t] ({(.53+.61*\t)*cos(\angleA+\d*90*\t)},{(.53+.61*\t)*sin(\angleA+\d*90*\t)});
  \draw[teal!70!black,line width=2.8pt] (\angleA-6:.53) arc[start angle=\angleA-6,end angle=\angleA+6,radius=.53];
  \draw[teal!70!black,line width=2.8pt] (\angleA-6:1.14) arc[start angle=\angleA-6,end angle=\angleA+6,radius=1.14];
 }
 \node at (0,-1.46){\lab};
 \end{scope}
}
\end{tikzpicture}
\caption{Two possible cyclic matchings with four transmitting clusters. The signed average with character \(\chi(k)=(-1)^k\) assigns opposite signs to these two events. Inner and outer banks use the same angular labeling.} \label{fig:cyclic}
\end{figure}

A protected stop is taken while the component facing the opposite circle is still doubly connected. The opposite boundary has a buffer from the explored hull, and all passive marked ends remain accessible and distinct from each other and from the driving end. Each local assertion below is stopped on compact subsets of these configurations and then exhausted. In particular, swallowing a marked end ends the corresponding local evolution.

\begin{lemma}[Protected annular exploration]\label{lem:ann}
For critical site percolation on the triangular lattice, the finite vector of labeled annular partition probabilities exists and is continuous for \(p>0\) and separated marked ends. Explore from one end under the original product law. At a protected stop the conditional vector is the fresh annular vector for the remaining domain with its inherited boundary word, followed by restoration of the original labels. This holds from either boundary. In the simply connected chart obtained by filling the opposite boundary component, the local hull has the radial \(\mathrm{SLE}_6\) law in radial capacity. If \(f\) is the reflected change of angular coordinate from this chart to the annular chart, growth of radial capacity \(h\) at \(\xi\) costs \(h f'(\xi)^2+o(h)\) in modulus. The annular chart is taken in Zhan's standard rotation convention.
\end{lemma}
\begin{proof}
Write \(\Pi^a(D,\lambda)\) for the probability vector at mesh \(a\), where \(\lambda\) lists the two cyclic words with their individual bank identifiers. The coordinates specify the entire partition of the open banks. Any prescribed joins and bits can be read by a fixed map on these coordinates. In a round annulus with separated endpoints, the marked hole and the outer boundary are a geometric experiment of Theorem~\ref{th:core}. Its convergence and continuity apply to the whole finite list. We give the passage to the random domains used at a stop.

\emph{The remaining partition in a convergent domain.}
First grow from the outer boundary. Fill the inner body only to take the normalized disk coordinate of the component facing it. Consider a sequence of such marked lattice domains converging in this disk coordinate, with the active prime end included among the marks. Suppose the image of the inner body stays in a compact subdisk and its labeled boundary converges in regular charts. In our application the body is fixed in physical coordinates and the disk maps are univalent on a common neighborhood of it. Hence its chart boundaries and their marks converge there by interior convergence of the maps. The conformal radii are bounded above and away from zero on the protected families.

In the filled disk carry the word on the explored side to \(|z|=1-h\), leaving windows of radius \(u\) about the marked ends. For \(0<\zeta<1/3\), the error in the whole vector has mesh upper limit at most
\[
  2C_{u,\zeta}h^{1-\zeta}+2C_\zeta u^{1/3-\zeta}.
\]
Here the constants may depend on the protected family and the fixed number of marks. This is the tile comparison of Lemma~\ref{lem:chart}. Its application along the present sequence uses separated disk marks, a common protected interior body, and fresh cells on the unexplored side. Outside the windows a change of the labeled partition requires three sampled arms from one of \(O(h^{-1})\) tiles. In a window it requires one sampled arm to a fixed angular distance. The bounded quadrilaterals cut from the filled-disk chart in the proof of that lemma give the arm estimates along a marked Carath\'eodory sequence, including at the two sides of an explored slit. The comparison is made before any external identification. At fixed \(h,u\) the inverse maps converge with their derivatives on the trimmed subdisk. The resulting regular perforated domains, with the opposite banks still in place, have convergent partition probabilities by Theorem~\ref{th:core}. First decrease \(h\) at fixed \(u\), then decrease \(u\). This proves sequential convergence of the untrimmed residual vector and its conformal transport. Applied to a sequence violating uniform convergence on a protected compact family, the same argument on a convergent subsequence gives a contradiction.

\emph{The law of the prefix.}
At a lattice interface step query a cell only when its color is needed. Until an exit from a neighborhood of the chosen tip that meets just its two incident arcs and misses the opposite body, the queries and their answers coincide with those in a simply connected two-color exploration. Indeed one may fill the opposite body with independent cells and complete the two boundary colors to a Dobrushin boundary condition with its second endpoint outside the neighborhood. Couple all queried cells identically. The eventual connection of the starting bank has played no role in choosing a step. For this local exploration the disk driving convergence is the single-interface case of \cite[proof of Lemma 7.3, verification of K4]{I}, using \cite[proof of Proposition 6.2]{Karrila}. The equivalence of chordal and radial \(\mathrm{SLE}_6\) up to separation of their targets is \cite[Theorem 4.1]{LSWplane}. Take the radial target inside the filled opposite body. A local neighborhood may always be reduced so that the auxiliary boundary target and the radial target have not been separated. This gives the radial law of the prefix on that neighborhood.

We describe the marked convergence needed together with this driving convergence. In a chordal chart for the auxiliary two-color exploration the active prime end has coordinate equal to the driving function. On a compact subinterval before exit, the maps converge on compact interior sets by continuous dependence in the Loewner equation. The passive outer marks stay on boundary intervals away from the growing hull, so their images converge by reflection, or by the same equation at the unswallowed marks. One may use a local auxiliary domain sharing the two incident arcs: choose the artificial crosscut beyond a second, larger local neighborhood. A collar of that crosscut is then untouched. Gluing the fixed outside across this collar preserves kernel convergence of the component facing the opposite boundary, by the compact-path characterization of kernel convergence. In the two slit charts the comparison map extends by reflection across their common boundary interval at the driving end. On a smaller stopped interval the omitted crosscut stays away from that point. Interior convergence and reflection then give convergence of the comparison map there, including at the driving end. This proves marked convergence of the filled residual domains. The driving function specifies the active prime end even when the two boundary flanks have the same Euclidean landing point. The boundary arcs on its two sides keep their separate labels.

\emph{The stopped identity.}
Let \(Y^a\) be the basis vector of the final annular record. For a discrete prefix with query history \(\mathcal H^a\), let \(D^a_t,\lambda^a_t\) be its residual domain and word, and \(R^a_t\) the map restoring its labels. Independence of the unqueried cells gives the exact vector identity
\[
    \mathbb E\!\left[Y^a\mid\mathcal H^a_t\right]
       =R^a_t\Pi^a(D^a_t,\lambda^a_t).
\]
Along the open flank the revealed open cells are connected to the incident open bank. The other flank is closed. In a local step a pocket disconnected from the opposite circle contains no other marked end and can contact only that incident open bank. Filling it cannot join two distinct named banks. Thus the updated word carries the two flanks back to their incident arcs, and \(R^a_t\) on the named banks is just this fixed restoration. In particular it preserves the event of a specified shift until the local stop. Fixed exterior wirings may be applied afterward by Lemma~\ref{lem:sew}.

For passage to the limit, stop first inside a local neighborhood. Localize at exit levels of continuity for the running maximum of the displacement of the path and, if needed, of its driver; these levels exhaust the neighborhood from inside. At a fixed stopped capacity time stop at the first completed lattice step at or beyond that time. The discrepancy in capacity tends to zero: in the normalized disk the boundary cells have vanishing diameter by the cell estimate of \cite[proof of Lemma 7.1, cell estimate preceding (7.4)]{II}, and a hull increment of vanishing diameter at the driving end has vanishing capacity. The local driving and curve convergence just described gives convergence of the stopped histories for bounded continuous tests of the prefix. On a coupling realizing this convergence, the residual vector on the right converges by the marked-domain comparison above. Multiply the lattice identity by any such test of the past and take expectations. All coordinates are bounded by one, so this gives the continuum conditional identity. Equivalently, it identifies the joint law of the discrete final record and the limiting prefix along every subsequence: the record has a fixed finite range, and continuous tests of the prefix determine each of its coordinate measures. The monotone class theorem allows bounded measurable tests of the past. In the standard annular chart, taking the indicated linear combination of these coordinates gives the conditional matching amplitude \(F_\chi(p-s;\theta(s),\varphi(s))\), where \(s\) is loss of modulus and the transported angles carry their initial identifiers. The conditional vector has continuous paths on a protected chart by the domain comparison. Optional sampling of this bounded vector martingale gives the identity at protected stopping times. For a restart, the lattice query rule again gives a fresh two-color prefix in its local patch. The disk driving convergence holds along each convergent sequence of these marked starting domains. Testing a bounded continuous function of the next prefix and conditioning on the previous one therefore concatenates the local laws. On a compact stopped interval one can restart in neighborhoods of a common positive chart size. Uniform continuity of the driving path and the local Loewner hull bound in terms of its oscillation and the square root of elapsed capacity prevent these exits from accumulating there. Exhausting the compact intervals gives the assertion up to loss of protection.

\emph{Growth from the other boundary and the clock.}
For an inner start the two-color comparison can be made in a bounded simply connected patch on the original lattice, with the same incident arcs and an artificial crosscut away from the start. Use the preceding disk convergence there. For the residual-domain comparison use the filled exterior based at infinity as in the outward case of Lemma~\ref{lem:chart}. The grown inner hull contains a fixed disk and stays bounded locally. Consequently the boundary quadrilaterals in the chart, away from its reference point, are bounded quadrilaterals on the original lattice. The cell and window estimates in that lemma give the same trimming error. At fixed displacement the regular annular observations transport under \(z\mapsto e^{-p}/z\) by the restricted configuration theorem \cite[Theorem 9.5]{CCK} and the regular boundary comparison of Theorem~\ref{th:core}, as in the two-chart sewing in Theorem~\ref{th:ward}. The local path transports by conformal covariance of its two-color limit in the common patch. Thus the same test-of-the-past argument gives the stopped identity with the boundary components exchanged. Both cyclic orders are reversed by this holomorphic inversion. Carrying their identifiers with the endpoints gives the corresponding fixed permutation of the vector.

If the active side is changed after a protected prefix, first trim the previously explored side in its filled-disk chart. The next local neighborhood misses this boundary strip, so the same cells can be queried for the next prefix before and after trimming. For a bounded test of that prefix the error in the joint record is bounded by its supremum norm times the strip discrepancy probability in the unqueried filling. The window and tile bound above controls this probability before the prefix test is applied. At fixed trimming width the passive body has regular boundary. Removing the trimming after the one-step argument proves the same identity for such restarts.

Finally, apply \cite[Section 2, Lemma 2.1 and Proposition 2.1]{Zhan} to the radial hull increment and the change of coordinate regular by reflection at its driving point. Radial capacity \(h\) gives annulus capacity \(h f'(\xi)^2+o(h)\), which is loss of modulus in our normalization. The standard annulus Schwarz kernel of that paper gives the velocities in \eqref{eq:vel}. Its alternative gauge that fixes an inner point introduces a time-dependent rotation. We use the standard kernel for growth from either boundary.
\end{proof}
For the deterministic annular maps and capacity comparison we use Zhan's normalization \cite[Section 2, Proposition 2.1 and Lemma 2.1]{Zhan}. Chen, Fukushima and Suzuki explain the boundary regularity needed to apply It\^o's formula to a random chart \cite[Remark 2.9 and Section 6.1]{CFS}. We derive the law of the moving annular driving point, including its drift, since the time derivative at the boundary enters the phase equation.

\begin{lemma}[The stopped driving point]\label{lem:clock}
In the clock given by loss of modulus, the annular driving angle is Brownian with variance rate six up to each protected stop. For fixed aligned banks and guards the probability of the identity matching tends to one with error \(O(e^{-c/p})\) as \(p\downarrow0\).
\end{lemma}
\begin{proof}
Lemma~\ref{lem:ann} gives the stopped radial driving process. We derive its law in the annular clock of \cite[Theorem~1.1(i)]{Zhan}. Chen, Fukushima and Suzuki require local boundedness of the two spatial derivatives and the time derivative of the random chart for the generalized It\^o formula \cite[Remark~2.9]{CFS}. They point out that Zhan's proof does not justify time differentiability of the chart at the boundary \cite[Section~6.1]{CFS}. Write \(p_t\) for the remaining modulus and \(s(t)=p_0-p_t\). Uniformize the disk at time \(t\) by the radial Loewner map, in which the image of the protected inner body stays in \(|z|\le r<1\). Map the complement of that image to the round annulus in the stated rotation gauge. Let \(f_t(w)\) be a continuous real lift of its angle on the outer circle \(z=e^{iw}\). Then \(\eta_{s(t)}=f_t(\xi_t)\) is the lifted annular angle. Reflection across the unit circle extends the uniformizing maps to a common collar: on its inside their moduli are between \(e^{-p_0}\) and one and reflection bounds the outside by \(e^{p_0}\). Interior continuity and normal families give joint continuity there, including all spatial derivatives by Cauchy's formula. On compact stopped intervals \(A=f_t'(\xi_t)>0\) is bounded away from zero. The capacity comparison gives the continuous right derivative \(s'_+(t)=A^2\), hence \(s'(t)=A^2\) by subtracting the integral of this continuous function.

In an interior angular chart the chain rule for the radial and annular Loewner equations gives
\[
 \partial_t f_t(w)=R_t(w):=
 A^2 V_{p_t}\big(f_t(w)-f_t(\xi_t)\big)
       -f_t'(w)\cot((w-\xi_t)/2).
\]
The Fourier series in \eqref{eq:vel} has \(V_p(w)=2/w+O(w)\) near zero. Shrink the common strip to exclude all other annular poles apart from periodic translates. With \(\delta=w-\xi_t\) and \(B=f_t''(\xi_t)\), the singular expansions are \(2A/\delta-B+O(\delta)\) and \(2A/\delta+2B+O(\delta)\), respectively. The difference is jointly continuous on the reflected strip with \(R_t(\xi_t)=-3B\). For two fixed times the holomorphic function \(f_t-f_u-\int_u^tR_v\,dv\) vanishes on the interior half and therefore on the full strip. Differentiating this identity in time proves the boundary derivative needed in the stochastic formula. On each smaller stopped strip, reflection and Cauchy estimates bound $\partial_w f_t$ and $\partial_w^2 f_t$ locally uniformly, and the continuous extension of $R_t$ bounds $\partial_t f_t$. At fixed $w$ the adapted chart is absolutely continuous in time. These are the regularity conditions of \cite[Remark~2.9]{CFS}. Applying It\^o's formula with this time-dependent chart gives \(d\eta_{s(t)}=A\,d\xi_t+(-3+6/2)B\,dt\). The continuous local martingale has quadratic variation \(6s(t)\), proving the assertion by Brownian time change.

For each bank and each guard fix an interior angular interval of positive length. In a thin annulus it contains at least \(c/p\) disjoint boxes of both dimensions comparable to the annular width, each with a fixed positive chance of a radial crossing of the designated color. Failure of a crossing on that interval costs \(O(e^{-c'/p})\) by independence. On joint success the closed paths separate neighboring open paths and the fixed matching is forced. A finite union bound gives the assertion.
\end{proof}

\begin{lemma}[Decay of a cyclic matching]\label{lem:nonflat}
Each \(F_\chi\) has angular \(L^2(\mu)\) norm at least \(c_{N,\chi}e^{-C_{N,\chi}p}\) for large \(p\), with finite positive constants. The measure has density
\(\mu=\prod_{i<j}|e^{i\theta_i}-e^{i\theta_j}|^{2/3}|e^{i\varphi_i}-e^{i\varphi_j}|^{2/3}\) on the product of ordered chambers with respect to angular Lebesgue measure.
\end{lemma}
\begin{proof}
Growing an outer tip \(i\) differentiates its angle by Brownian motion and every other angle by the boundary velocity. The generator is
\begin{equation}\label{eq:vel}
 3\partial_{\theta_i}^2+
 \sum_{j\ne i}V_p(\theta_j-\theta_i)\partial_{\theta_j}
 +\sum_l W_p(\varphi_l-\theta_i)\partial_{\varphi_l},\qquad
 \begin{aligned}
 V_p(x)&=\cot(x/2)+4\sum_{m\ge1}\frac{\sin(mx)}{e^{2mp}-1},\\
 W_p(x)&=2\sum_{m\ge1}\frac{\sin(mx)}{\sinh(mp)} .
 \end{aligned}
\end{equation}
The inner generator exchanges the two lists, by inversion. Lemma~\ref{lem:ann} makes \(F_\chi(p-s;\theta(s),\varphi(s))\) a bounded local martingale for each choice of tip. Thus each displayed generator applied to \(F_\chi\) equals \(\partial_pF_\chi\) in distributions. Indeed, integrate the time-increment identity against a smooth test compactly supported in the separated chamber and in \(p>0\). Extend the coefficients smoothly outside a larger compact. For starts in the support the probability of exit by time \(h\) is \(o(h)\) by the Brownian maximal bound. Transferring the short-time operator to the test gives its formal adjoint to first order in \(h\) (the angular noise is additive and the localized drift is smooth). Division by \(h\) and passage to zero gives the asserted weak equation. Averaging the \(2n\) generators gives a locally uniformly parabolic equation and hence interior smoothness. The averaged generator is
\[
 c_n(\mu e^{R_p})^{-1}\operatorname{div}(\mu e^{R_p}\nabla),
 \qquad c_n=3/(2n),
\]
where
\[
 R_p=-\frac43\sum_{m\ge1}\frac{\sum_{i<j}[\cos m(\theta_i-\theta_j)+\cos m(\varphi_i-\varphi_j)]}{m(e^{2mp}-1)}
 -\frac23\sum_{m\ge1}\frac{\sum_{i,j}\cos m(\theta_i-\varphi_j)}{m\sinh(mp)} .
\]
This follows by differentiating each cosine. On \(p\ge p_{\min}>0\) each angular derivative of fixed order and the first time derivative of \(R_p\) are \(O_{N,p_{\min}}(e^{-p})\). At a simple collision let \(v\) be the length of the shrinking arc. Choose a local half-annulus whose fixed outer scale misses the other tips and the opposite circle. A full-rank matching from a shrinking open bank requires a sampled open arm from scale \(O(v)\) across this neighborhood. For a shrinking closed guard, the distinct open through-components from its two neighboring banks bound a sector. Duality in that sector supplies a closed arm from the guard, since an open crossing joining the sides would merge the two banks. In either case the arm probability in this smooth half-annulus is \(O(v^{1/3-\zeta})\) by the local arm bound in Lemma~\ref{lem:chart}. One can estimate this sampled event with free cells in the neighborhood before imposing the rest of the word. Thus the constant is uniform as this pair of endpoints coalesces on compact subsets of a simple face, giving zero boundary values.

Let \(A\) be the nonnegative self-adjoint operator associated to the closure of \(c_n\int|\nabla f|^2\mu\) for smooth functions supported away from collision faces and periodic in the common rotations (the Dirichlet or Friedrichs realization). Conjugating by \(e^{R_p/2}\) gives for \(f=e^{R_p/2}F_\chi\)
\[
 f'=-Af+D_p f,\qquad
 D_p=\tfrac12\partial_p R_p-\tfrac{c_n}{2}
 \bigl(\Delta R_p+\nabla\log\mu\cdot\nabla R_p\bigr)
 -\tfrac{c_n}{4}|\nabla R_p|^2 .
\]
For the fixed diffusion associated with \(A\), first collision occurs on a simple face almost surely. Here is the local calculation. Away from coincidences its generator is \(c_n(\Delta+\nabla\log\mu\cdot\nabla)\). Lift \(m\) angles approaching the same point of one circle to a short real interval, keep other angles at a fixed distance, and put \(S=\sum_i(x_i-\bar x)^2\) for those \(m\) angles. At leading order the drift of the \(i\)-th coordinate is \(c_n(2/3)\sum_{j\ne i}1/(x_i-x_j)\). The drift of \(S\) is \(2c_n(m-1)(1+m/3)+O(S)\): combine ordered pairs using \((x_i-x_j)/(x_i-x_j)=1\). The bounded smooth drift from other angles is common up to \(O(\sqrt S)\). The quadratic variation of \(S\) is \(8c_n S\,dt\). Thus in time \(2c_nt\) it is a squared Bessel diffusion of dimension \((m-1)(1+m/3)\) up to a locally bounded linear drift. For disjoint groups add their squared relative radii; their Brownian cross variations vanish and their dimensions add. For \(m\ge3\) the dimension is at least four, and for two distinct pairs it is \(10/3\); simultaneous collisions on opposite circles obey the same addition rule. Such a stratum is inaccessible: localize where the dimension is bounded below by \(2+\epsilon\) after the \(O(S)\) error and apply the stopped one-dimensional generator to \(S^{-\epsilon/4}\), a positive supermartingale there. The probability of hitting \(S=\delta\) before leaving that neighborhood tends to zero. A countable exhaustion over separation from other groups proves the assertion. A single pair has dimension \(5/3\) and its face carries the absorbing boundary value fixed by the one-arm estimate.

In the apparent singular term each cotangent multiplies a difference of two partial derivatives of \(R_p\). Symmetry makes this difference vanish linearly at coincidence. Thus \(\|D_p\|_\infty\le Ce^{-p}\), including near multiple collisions. To identify the evolution on the stated domain, stop the fixed killed diffusion on interior compacts, apply It\^o's formula with bounded weight \(\exp(\int_0^tD_{p-s}(X_s)\,ds)\), and exhaust. The boundary term vanishes at its almost surely simple first collision, and boundedness permits dominated convergence on compact time intervals. This gives the semigroup variation-of-constants formula for the Dirichlet operator. The bound \(\|A^{1/2}e^{-tA}\|\le C/\sqrt t\) gives finite form energy after positive time. Lemma~\ref{lem:clock} gives \(F_\chi\to1\) for aligned fixed banks. At some positive time \(p_1\), continuity therefore gives a nonzero norm and finite energy.

For a strong solution put \(E=\langle Af,f\rangle/\|f\|^2\) and \(Z=\|(A-E)f\|/\|f\|\). Differentiation gives \(E'\le-2Z^2+2Z\|D_p\|\le\|D_p\|^2\) and \((\log\|f\|)'\ge-E-\|D_p\|\). The first bound keeps \(E\) uniformly bounded, and the second yields \(\|f(p)\|\ge ce^{-Cp}\). For finite-energy initial data compress \(A,D_p\) to the spectral subspace of \(A\) below \(L\); initial energies are uniformly bounded and initial norms converge. Duhamel's formula and Gronwall's inequality give strong convergence on every finite time interval, so the same lower bound passes to the physical solution. The conjugating factor and its inverse are uniformly bounded for \(p\ge p_1\).
\end{proof}

\begin{theorem}[Completeness of puncture states]\label{th:complete}
For the geometric space of Definition~\ref{def:space}, the closed span \(M\) of the puncture states equals \(X\). In particular every bounded insertion of a separated density maps \(M\) into \(M\).
\end{theorem}
\begin{proof}
We use the planar generation, spectral decomposition and thermal stability of Theorems~\ref{th:gen}, \ref{th:spectral} and \ref{th:stable}, together with Proposition~\ref{prop:force}. We induct on the number \(N\) of banks of a finite planar preparation, including all partitions and parities. The zero- and one-bank cases were proved in Section~\ref{sec:stable}. In a filling from \(N\) input to \(N\) output banks let the rank be the number of connected annular blocks touching both cuts before adding any interior connections. At rank zero all output blocks are neutral; at rank one at most one output block can be odd. These outputs belong to \(M\) by Section~\ref{sec:stable}. For \(2\le r<N\) no open component can contain an essential circuit, since such a circuit would meet every through-component. Planar duality supplies a closed channel between the two boundaries. Cut along it to obtain a rectangle. The contacts of each through-block on either side are consecutive after deleting blocks confined to that side: an intervening through-block would be trapped by a connecting subarc. The two orders agree by planarity. Thus each through-block can be represented by a single middle strand with one tree of contacts at either end. Restore the closed seam, label the \(r\) strands by \(r\) intermediate banks, and sum bits on joining. The two resulting diagrams compose to the same partition and parities. The inner diagram after a positive collar belongs to \(M\) by induction. The outer diagram is a neutral forced planar routing with closed guards, so it preserves \(M\) by Section~\ref{sec:stable}. Insert arbitrarily thin critical buffers at the intermediate banks. For a fixed finite geometry all widths are positive; simultaneous short crossings and guards fail with probability \(O(e^{-c/\epsilon})\) for buffer width \(\epsilon\). Couple the rest identically; the variation error is at most twice this probability before the fixed outer collar. Removing the buffers proves membership for each lower-rank output.

In a regular rotationally symmetric \(N\)-bank geometry write \(G_\pi\) for a collared preparation of a specified decorated record, and \(R\) for rotation by \(2\pi/N\). Set \(v=N^{-1}\sum_{k=0}^{N-1}\chi(k)^{-1}R^kG_\pi\). On arbitrary separated inner banks \(\theta\) prepare the same average followed by a critical collar of width \(\epsilon\), calling the result \(u_\theta\). Its norm is at most one. At the output banks \(\varphi\) apply a critical collar of width \(\epsilon\) followed by a neutral forced routing to the symmetric geometry and its final fixed collar. Call this map \(D_\varphi\). It has norm at most one and preserves \(M\); here we use the comparison before attaching the input in Proposition~\ref{prop:force}(c).

Fill the intervening annulus of modulus \(p-2\epsilon\). In the quotient all terms of lower rank vanish by the preceding argument. Full-rank planar matchings are precisely cyclic shifts, and the shift \(k\) multiplies the average by \(\chi(k)\). Thus
\begin{equation}\label{eq:phaseidentity}
 qD_\varphi P_{p-2\epsilon}u_\theta
       = F_\chi(p;\theta,\varphi)\,qv .
\end{equation}
This is a finite joint-record identity before taking limiting bank preparations: at full rank no bank is available for a new outer block. Positive collars, the joint forcing comparison and the finite output list pass the identity to \(X\). If \(qv\ne0\), \eqref{eq:flat} bounds \(|F_\chi|\) by \(C_Ae^{-A(p-2\epsilon)}/\|qv\|\) uniformly in the separated angles, for every \(A>0\). The angular measure is finite. Choosing \(A>C_{N,\chi}\) contradicts Lemma~\ref{lem:nonflat}. All cyclic averages therefore lie in \(M\); Fourier inversion gives \(G_\pi\in M\). A neutral routing in cyclic order and the same thin-buffer limit give each fixed regular geometry with \(N\) banks. The induction is complete. The finite-net approximation in the proof of Theorem~\ref{th:gen} gives density of these preparations in \(X\), whence \(M=X\).
\end{proof}

\section{The energy--density operator product}\label{sec:mixed}
Completeness permits approximation by local fields without specifying their order. For an energy close to a density we can say more: the increasing-dimension sums themselves converge to the physical state. Take the output circle to have radius one, put the density at the origin, and write \(F(z)=[\E(z)\Phi(0)]\) for the corresponding boundary state. We use \(\N=\{0,1,\ldots\}\), and call a field obtained by applying negative modes to a leading field a descendant.
\begin{theorem}[Ordered energy--density expansion]\label{th:mixed} Put \(h=5/96\), \(h_E=5/8\), \(d=2h+2h_E=65/48\), \(u_0=h\), and \(u_1=77/96\). There are two scalar seed vectors \(v_0,v_1\) and a radius \(r_*>0\) such that for \(0<|z|<r_*\)
\begin{equation}\label{eq:series}
 F(z)=\sum_{\nu=0}^1 |z|^{2u_\nu-d}
       \sum_{a,b\in\N} z^a\bar z^b V^\nu_{a,b},\qquad V^\nu_{0,0}=v_\nu.
\end{equation}
Each \(V^\nu_{a,b}\) has chiral weights \((u_\nu+a,u_\nu+b)\) when nonzero. The series of norms converges locally uniformly on the punctured disk. If \(\Pi_{\le \Lambda}\) is the sum of all radial Riesz projections with \(\Real\Delta\le \Lambda\), then \(\Pi_{\le \Lambda}F(z)\) is precisely the partial sum with \(2u_\nu+a+b\le \Lambda\). For \(0<r=|z|<R<r_*\) and \(\Lambda\ge 2u_1\),
\begin{equation}\label{eq:tail}
 \norm{(I-\Pi_{\le \Lambda})F(z)}
 \le \sum_{\nu=0}^1 r^{2u_\nu-d} A_\nu(R)
       (r/R)^{\lfloor \Lambda-2u_\nu\rfloor+1},\qquad
 A_\nu(R)=\sum_{a,b}R^{a+b}\norm{V^\nu_{a,b}}<\infty .
\end{equation}
Bounded exterior sewing multiplies this estimate by the operator norm of the exterior operation. \end{theorem}

\subsection{The two leading fields} \label{subsec:leading-fields}
The null equation severely restricts what the pair can leave inside a surrounding circle. We first find those restrictions on each finite block.
The exterior stress contour around the pair, the null identity at \(z\), and the primary law at the origin give
\[
 \tfrac23 F_{zz}=\sum_{m\ge1}z^{m-2}L_{-m}F-z^{-1}F_z+z^{-2}hF .
\]
Indeed, expand \((w-z)^{-1}\) on the exterior contour. Subtracting the inner contour at \(0\) contributes \(z^{-1}\partial_0F+z^{-2}hF\). Translation covariance gives \(\partial_0F=L_{-1}F-\partial_zF\), accounting for the \(m=1\) term. With \(L_0 F=(z\partial_z+h+h_E)F\), this yields
\begin{equation}\label{eq:null}
 p(L_0)F=\sum_{m\ge1}z^mL_{-m}F,\qquad
 p(\bL_0)F=\sum_{m\ge1}\bar z^m\bL_{-m}F,
\end{equation}
where
\[
 p(w)=\tfrac23(w-h-h_E)^2+\tfrac13(w-h-h_E)-h
       =\tfrac23(w-u_0)(w-u_1).
\]
The protected contour expansion is a norm identity at separated cuts. Dilation and rotation give \(P_sF(z)=e^{-ds}F(e^{-s}z)\) and \(U_\theta F(r)=F(re^{i\theta})\).

Write \(\Pi_{\Delta,j}=\Pi_\Delta E_j\), with \(E_j\) the spin Fourier projection. A holomorphic negative mode of index \(-m\) takes \((\Delta,j)\) to \((\Delta+m,j+m)\), while a barred one takes it to \((\Delta+m,j-m)\). These shifts also hold on the input side of a projection. In fact \(B=L_{-m}P_\epsilon\) is bounded and \(P_s B=e^{-ms}BP_s\). Taking Laplace transforms and continuing the resolvents gives
\[
 (H-\zeta)^{-1}B=B(H+m-\zeta)^{-1},\qquad
 \Pi_\Delta B=B\Pi_{\Delta-m}.
\]
An absent spectral point has projection zero. The complement of the two discrete spectra is connected, which justifies the continuation. The same proof works for barred modes. Keeping a spare collar handles their domains.

At a nonzero component of \(F\), write \(l=(\Delta+j)/2\) and \(\bar l=(\Delta-j)/2\), where the bar labels chirality. If \(p(l)\ne0\), the left polynomial in \eqref{eq:null} is invertible on this finite block, even with its nilpotent part. Some term on the right must then come from a nonzero component at \((l-m,\bar l)\). Repeat. Each step lowers \(\Real\Delta\) by at least one, so the process terminates at a zero of \(p\). The barred equation gives the same statement independently for \(\bar l\). Hence
\[
 l\in\{u_0,u_1\}+\N,\qquad \bar l\in\{u_0,u_1\}+\N .
\]
Since \(l-\bar l\in\mathbb Z\) and \(u_1-u_0=3/4\), the two chiralities use the same seed.

Take the finite block \(\Pi_{\le2}X\). Its only possible nonzero components for this product are the two seeds and the \((1,0),(0,1)\) descendants of the first seed. At either seed both right sides vanish, and the simple polynomial roots remove the radial nilpotent on the actual vector. Scaling and rotation now give \(\Pi_{2u_\nu,0}F(z)=|z|^{2u_\nu-d}v_\nu\). At the two first descendants the shifted polynomial is invertible and \eqref{eq:null} fixes the coefficient uniquely. This determines the entire low projection of \(F\).

\subsection{Bounds for the descendants}
Each step of the null equation raises the dimension by a positive integer. The quadratic denominator at each step controls the repeated differentiations.
For either \(u=u_\nu\) start with the seed from the low projection. Suppressing \(\nu\), define the barred descendants at \(a=0\), followed by the holomorphic descendants for every \(b\):
\begin{align}
 V_{0,b}&=\frac1{p(u+b)}\sum_{m=1}^{b}\bL_{-m}V_{0,b-m}
       &&(b\ge1),\nonumber\\
 V_{a,b}&=\frac1{p(u+a)}\sum_{m=1}^{a}L_{-m}V_{a-m,b}
       &&(a\ge1).                                                \label{eq:rec}
\end{align}
The barred recursion then holds for all \(a\), by commutation. All the denominators are nonzero. Since the seeds are ordinary eigenvectors and negative modes raise the indicated weights, every coefficient is an ordinary joint eigenvector or zero. Every finite radial block consists of collared vectors, since any \(P_\delta\) is invertible on that block.

Fix \(0<\delta\le1\). Write \(v_\nu=P_\delta w_\nu\) with \(w_\nu=e^{2u_\nu\delta}v_\nu\). The single-mode estimate from the annular contour is \(\|L_{-m}P_s\|\le C s^{-2}e^{ms/2}\) for \(0<s\le1\), and likewise for barred modes. Splitting the collar into \(j\) pieces and using radial covariance gives, for either chirality at each step and \(M=\sum_i m_i\),
\begin{equation}\label{eq:word}
 \|L_{-m_1}^{\sigma_1}\cdots L_{-m_j}^{\sigma_j}P_\delta\|
       \le C^j(j/\delta)^{2j}e^{\delta M},\qquad
       L^-_{-m}=\bL_{-m},\quad L^+_{-m}=L_{-m}.
\end{equation}
In either tower \(|p(u+n)|\ge n^2/6\) for \(n\ge1\). In an ordered composition of \(a\) with \(k\) parts, the successive accumulated levels are at least \(1,\ldots,k\). Thus the product of inverse denominators is bounded by \(6^k/(k!)^2\). For a composition of \(b\) with \(t\) parts there is a further factor \(6^t/(t!)^2\).

Put \(j=k+t\). Using \(\binom{j}{k}\le2^j\) and \(j^j/j!\le e^j\), the factor \(j^{2j}/(k!t!)^2\) is at most \((4e^2)^j\). Summing \(q^{m}\) over each positive part gives \(q/(1-q)\), with \(q=R\exp(\delta)\). Consequently, for a fixed numerical \(K\) that includes the one-mode constant,
\[
 \sum_{a,b}R^{a+b}\|V^\nu_{a,b}\|
 \ \le\ \|w_\nu\|\sum_{j\ge0}(j+1)
       \left[\frac{K}{\delta^2}\frac{q}{1-q}\right]^j .
\]
Choose \(R_0>0\) so \(q<1\) and the bracket is less than one at \(R=R_0\). This gives the normally convergent candidate \(S(z)\). Its eigenvector coefficients give \(P_s S(z)=e^{-ds}S(e^{-s}z)\) wherever both sides are defined. In particular \(S(z)=e^{ds}P_s S(e^s z)\) on any smaller disk allowing this extra collar. Termwise null identities follow from \eqref{eq:rec}: finite zero-mode derivatives introduce only powers of the level, absorbed by a strict radius decrease. For the right sides use the spare collar, the one-mode estimate, and \(\sum_m (|z|e^{s/2})^m<\infty\). Thus the identities hold in \(X\) for the sum, at all sufficiently small radii.

\subsection{Identification with the percolation state}
The convergent candidate and the physical product have the same low-dimensional terms. We show that their difference vanishes by working on the complement of one fixed finite block.
Put \(\mathcal R(z)=F(z)-S(z)\). The preceding low-block calculation and \eqref{eq:rec} give \(\Pi_{\le2}\mathcal R=0\) throughout a punctured neighborhood. Let \(Y=\ker\Pi_{\le2}\) with its inherited norm and \(H_Y\) the restricted radial generator. The collars are contractions on \(Y\), and \(\sigma(H_Y)\subset\{\Real\Delta>2\}\) by the finite spectral splitting. Protected negative modes preserve \(Y\) on its collared domain by the projection identity above. In particular we can use both null equations for \(\mathcal R\) there.

For nonnegative integers \(c\), let \(\Xi(c)=p((H_Y+c)/2)^{-1}\). Both factors of the polynomial are invertible because \(2u_\nu-c<2\). The large-\(c\) contraction resolvent bound for the two factors and boundedness at the remaining finitely many integers give
\begin{equation}\label{eq:res}
 \norm{\Xi(c)}\le C_Y/(1+c)^2 .
\end{equation}

Fix \(r>0\) sufficiently small that \(e^\delta r\) lies in the common disk above. Then \(\mathcal R(r)=P_\delta W(r)\) with \(W(r)=e^{d\delta}\mathcal R(e^\delta r)\in Y\). Write \(\mathcal R_j=E_j\mathcal R(r)\). On spin \(j\), use the holomorphic equation for \(j\ge0\) and the barred one for \(j<0\). In both cases the left side is \(p((H_Y+|j|)/2)\mathcal R_j\). Each term sends the iteration to an input spin \(j'=j-m\) or \(j'=j+m\), respectively; it contributes \(r^m\), a negative mode, and \(\Xi(|j|)\) on its left.

After \(n\) steps write \(m_i\ge1\) for the choices, \(j_0=j\) for the initial spin, and \(M_i=\sum_{k=i}^n m_k\). Slide each inverse to the right using \(\Xi(c)L^\sigma_{-m}=L^\sigma_{-m}\Xi(c+m)\) on a spare collar. The identity follows by the same resolvent intertwining as in Section~\ref{subsec:leading-fields}. The \(i\)-th inverse has norm at most \(C_Y/(1+|j_{i-1}|+M_i)^2\). Since \(M_i\ge n-i+1\), their product is bounded by \(C_Y^n/(n!)^2\). All inverses and the final spin projection commute with \(P_\delta\). Apply \eqref{eq:word} to what remains. Summing the positive indices gives
\[
 \norm{\mathcal R_j}\le \norm{W(r)}
 \frac{n^{2n}}{(n!)^2}
 \left[\frac{CC_Y}{\delta^2}
       \frac{r e^\delta}{1-r e^\delta}\right]^n .
\]
All substitutions can first be made with spare collars and finite truncations. At each fixed depth the word bound times the summable geometric weights dominates the multiple series, permitting removal of the truncations. At a small fixed \(r\), the right side tends to zero since \(n!\ge(n/\exp(1))^n\). This proves \(\mathcal R_j=0\) for every \(j\). Strong Fej\'er reconstruction for the isometric circle action gives \(\mathcal R(r)=0\). Rotation gives the identity at every angle. Choose \(r_*\) below this threshold and the preceding convergence radii.

Finally each individual radial Riesz projection is bounded and acts on the eigenvectors in the absolutely convergent series by selecting its own dimension. The finite sum \(\Pi_{\le \Lambda}\) therefore selects exactly the indicated terms, including the whole spin multiplicity. Summing the remaining positive norm majorant at \(R>r\) proves \eqref{eq:tail}.

\subsection{Normalization of the first coefficients}
The two leading vectors can be identified by averaging the direction of the separation.
In the normalization of the strong leading mixed fusion, \(v_0=\C\Phi\) with \(\C>0\). The angular average, denoted by \(\operatorname{av}\), gives the intrinsic normalization of the upper seed:
\[
 v_1=\lim_{r\downarrow0} r^{-3/2}
     \left(r^{5/4}\operatorname{av}_{\theta} F(re^{i\theta})-v_0\right)
 \quad\hbox{in }X .
\]
Indeed only \(a=b\) survives, and the first correction in the lower tower is quadratic. This seed gives the field \(\Psi\) on the tests of \cite[Theorems~4.10--4.11]{II}. To compare centers, write \(\E(0)\Phi(z)\) as the expansion centered at \(z\) with displacement \(-z\). Taylor expansion through first order at the new center leaves an \(O(r^2)\) averaged difference in the lower tower and an \(o(r^{3/2})\) change in the upper one after leading normalization. The fixed-order translations and uniformity in the center follow by bounded protected insertion into a slightly larger disk and the protected Ward derivatives. Thus wherever the earlier extraction is defined in \(X\) it identifies the same state. The plane three-point function in \cite[Theorem~4.10]{II} is nonzero, so the seed is nonzero.

The holomorphic coefficients of \(L_{-1}v_\nu\) at level one are \(6\) and \(6/7\). The barred coefficients are identical. In particular the \(z\bar z\) coefficient in the lower tower centered at \(\Phi\) is \(36 L_{-1}\bL_{-1}v_0\). Re-centering at \(\E\) gives \((1-6)^2=25\), the coefficient multiplying \(\C\partial\bar\partial\Phi\) in \cite[Theorem~4.10]{II}.

The series contains infinitely many nonzero levels. The global Ward identity
\(L_1 F=(z^2\partial_z+2h_E z)F\) gives
\[
 L_1 V^\nu_{a+1,0}=(u_\nu-h+h_E+a)V^\nu_{a,0}.
\]
One may compare coefficients on a spare collar, where \(L_1P_s\) is bounded. The two towers have disjoint pairs of exponents. The multiplier is positive for each \(a\ge0\), so already \(v_0\ne0\) forces every \(V^0_{a,0}\ne0\).

\section{The planar construction and the density-pair question}\label{sec:conclusion}
Two different orders of approximation occur in a correlation. We can fix finitely many dimensions and let the observing circle move far away, or we can fix the geometry and include successively higher dimensions. The following theorem gives the planar construction with the order of approximation specified.

\begin{theorem}[Planar percolation construction]\label{th:main}
Consider critical site percolation on the triangular lattice with independent fair cluster signs and the protecting-circle prescription of Definition~\ref{def:space}. The following statements hold in this model.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item The fields \(\Phi,\E,L_\ell,\Psi,T,\bar T,t,\bar t\) are states in the complete-record norm. The planar stress Ward action has \(c=0\), \(\E\) has a level-two null relation in both chiralities, and the scalar and stress logarithmic cells have \(\kappa>0\) and \(b=-5\).
\item The planar disk space \(X\) has norming finite observations. Its positive collars are nuclear contractions in a strongly continuous semigroup, and separated planar sewing is bounded and associative.
\item Finite density words have dense span in \(X\).
\item The positive-collar domain carries two commuting Virasoro actions with \(H=L_0+\bar L_0\) and \(J=L_0-\bar L_0\).
\item Finite scaling dimensions are isolated with finite-dimensional generalized eigenspaces. Every root vector defines a faithful local puncture insertion, covariant under changes of local coordinate.
\item The span of these local fields is dense in \(X\).
\item Every protected product has the finite-order norm expansion \eqref{eq:finite}. The product \(\E(z)\Phi(0)\) converges in increasing dimension in the norm of \(X\) at sufficiently small separation, with the tail \eqref{eq:tail}.
\end{enumerate}
\end{theorem}
\begin{proof}
The density and stress constructions are \cite[Theorems 9.1, 10.1 and 17.1, Lemma 11.1]{I}. The thermal field and its calibration are \cite[Theorems 4.3--4.5]{II}, and the logarithmic finite part and strong mixed extraction are \cite[Theorems 5.1 and 18.1]{III}. These are the local limits at the separated cuts of Definition~\ref{def:space}. The round one-arm ratio used in generation is \cite[(11.3)]{I}. The protected pair estimate \eqref{eq:pair} is \cite[Theorem 5.1]{III}. For signed propagation and the positivity of the charged coefficient we use \cite[Theorem 5.6, (5.81)]{III}; the square calibration in \cite[Theorem 5.14]{III} identifies the microscopic sign pair when that observable is used. Our single-site calibration is Proposition~\ref{prop:alignment}. Proposition~\ref{prop:norm} embeds the protected local rows in the common boundary space; Theorem~\ref{th:ward} and Propositions~\ref{prop:strongnull} and \ref{prop:stress} give the remaining assertions of (i). Lemma~\ref{lem:sew}, Proposition~\ref{prop:norm} and Theorem~\ref{th:nuclear} prove (ii), and Theorem~\ref{th:gen} proves (iii) using Proposition~\ref{prop:force}. Theorem~\ref{th:vir} gives (iv). Theorem~\ref{th:spectral} and Proposition~\ref{prop:puncture} give (v), and Theorem~\ref{th:complete} gives (vi), using the stopped exploration of Lemma~\ref{lem:ann} and the matching estimate of Lemma~\ref{lem:nonflat}. For (vii), apply Theorem~\ref{th:spectral} to the boundary state of the separated product before dilating. Its bound acquires the norm of this state and the explicit external scaling factors of its fields. The last assertion is Theorem~\ref{th:mixed}. The identifications for the three individual stress products are proved separately in Lemmas~\ref{lem:tt}, \ref{lem:tmixed} and \ref{lem:tenergy}.
\end{proof}

\subsection{An estimate inside larger correlations}
An expansion used inside another correlation has to control the entire row on the intermediate circle. There is a choice of local coordinates on states in which this can be done simultaneously at every separated seam, at the cost of mixing dimensions in an individual term.

For each \(n\ge1\), use nuclearity to write \(P_{1/n}x=\sum_k b_{nk}f_{nk}(x)y_{nk}\) with \(b_{nk}\ge0,\ B_n=\sum_k b_{nk}<\infty\), and all functional and vector norms at most one. We may take \(B_n>0\) since the vacuum survives. The quadratic norm
\[
 h(x)^2=\sum_{n\ge1}2^{-n}B_n^{-1}\sum_k b_{nk}|f_{nk}(x)|^2
\]
obeys \(h(x)\le\|x\|\) and \(\|P_{1/n}x\|\le2^{n/2}B_n h(x)\) by Cauchy--Schwarz. Thus \(\|P_sx\|\le C_s h(x)\) for every \(s>0\). Strong continuity at zero makes \(h\) definite. In its Hilbert completion write \(A\) for the inclusion from \(X\), and extend \(P_s=B_sA\) by continuity. Since \(B_s=P_{s/2}B_{s/2}\), \(B_s\) is nuclear. Order the finite root spaces by increasing real dimension and extend an orthonormal basis at each successive finite span of their images under \(A\). By Theorem~\ref{th:complete} this gives a complete orthonormal basis \(e_j=Aw_j\). Each \(w_j\) is a finite sum of puncture fields. Hilbert expansion gives
\[
 P_sx=\sum_j\langle Ax,e_j\rangle P_sw_j,\qquad
 \sum_{j>m}|\langle Ax,e_j\rangle|\,\|P_sw_j\|
 \le\|x\|\left(\sum_{j>m}\|P_{s_0}w_j\|^2\right)^{1/2}
 \quad(s\ge s_0>0).
\]
The right tail tends to zero: for any nuclear presentation of \(B_{s_0}\), Parseval on each functional and Minkowski's inequality bound \((\sum_j\|B_{s_0}e_j\|^2)^{1/2}\) by the nuclear budget. At a finite tree of bounded multilinear sewing operations apply this estimate at the first discarded edge, and its full-sum version at every other edge. Summing absolute values from a vertex toward its inputs bounds the omitted sum by the sum over edges of their tails times the full bounds on the other edges, times the product of vertex and external norms. Thus convergence is uniform on a fixed protected family with positive lower collar widths. Orthogonalization preserves the nested finite-dimensional spans, but its coefficients are generally different from the Riesz components.

\subsection{The first cutoffs of the symmetric density pair}
For \(v=[\Phi(-1/2)\Phi(1/2)]\) on the unit cut, \eqref{eq:pair} at \(d=1\), the scalar Jordan law, and density covariance give
\[
 \|P_s(v-\id-L_{\ell=1})\|\le C(1+s)e^{-(5/4+\eta)s}.
\]
Here \(L_{\ell=1}\) is the scalar logarithmic field at unit reference length. Apply a fixed \(\Pi_\Delta\) with \(\Real\Delta<5/4+\eta\). Multiplication by \(e^{s\Delta}\) leaves a vector polynomial on the left and a quantity tending to zero on the right. The polynomial vanishes identically. Thus
\[
 \Pi_{\le \Lambda}v=
 \begin{cases}
 \id,&0\le \Lambda<5/4,\\
 \id+L_{\ell=1},&5/4\le \Lambda<5/4+\eta .
 \end{cases}
\]

\subsection{Dimensions detected by neutral separators}\label{sec:separator}
When two odd clusters touch opposite arcs of a circle, a third cluster can pass between them. Each further separating cluster requires more arms across the intervening annulus. The cost of those arms gives a way to locate a spectral dimension using an observable of one sign.

Let \(v_{\rm av}\) be the rotation average of the symmetric unit-cut pair \(v\). For \(k\ge1\), prescribe open terminal arcs in cyclic order \(A,C_1,\ldots,C_k,B,C_k,\ldots,C_1\), separated by closed guards. Let \(\ell_k\) require distinct odd blocks at \(A,B\), and a different neutral block for each \(C_i\) joining its two contacts. Neutral blocks not incident on these terminals are unrestricted. Choose all endpoint arcs and their buffers with positive widths. A separator means a neutral connected set giving a crosscut between the two odd arcs. For \(k=1\) one may use four congruent arcs (Figure~\ref{fig:separator}).

We specify the critical arm input for arbitrarily large fixed arm counts. If \(m\) is even, let \(a_m(t)\) denote the continuum probability for \(m\) disjoint alternating open and closed arms in the annulus of modulus \(t\), without specifying the landing endpoints. We use scale invariance of this event, separated landing at a fixed number of prescribed gates with fences at fixed-factor ends at a cost bounded independently of \(t\), and the planar alternating-arm exponent
\[
                  \lim_{t\to\infty}t^{-1}\log a_m(t)=-(m^2-1)/12 .
\]
A fence is an extra crossing in a fixed-aspect-ratio end rectangle that lets an arm be extended into a prescribed neighboring corridor. The planar exponent is due to Smirnov and Werner \cite[Theorem 4]{SW}. For the comparison with arms landing at prescribed separated gates, see Nolin \cite[Section 4]{Nolin}. Du, Gao, Li and Zhuang give sharp lattice arm estimates and, in particular, two-sided power bounds for each fixed admissible arm count \cite[Theorem 1.2 and (1.6)]{DGLZ}. The comparisons of the marked separator test with these arm events are proved below. For the smaller arm counts used earlier in this series, see \cite[Section 8]{I} and \cite[Sections 8--9]{II}.

\begin{lemma}[Cost of \(k\) separators]\label{lem:seprate}
For suitable fixed terminal arcs and constants \(0<c_k<C_k<\infty\),
\[
 c_ke^{-d_ks}\le\ell_k(P_sv_{\rm av})\le C_ke^{-d_ks},
 \qquad d_k=\frac{(4k+4)^2-1}{12}
\]
for all sufficiently large \(s\). The upper bound also holds in absolute value with a source-dependent constant for a fixed finite \(\mathcal F_2\) preparation and after a fixed finite planar neutral terminal routing of bounded variation.
\end{lemma}
\begin{proof}
The two odd blocks have ancestors at the input disk. In each neutral \(C_i\) take a simple path joining its terminal arcs, making use of the individual wired arcs if necessary. It separates the two odd arcs. If this crosscut missed the input disk, that connected disk would be on one side, while two disjoint odd paths approach it from opposite sides without touching the crosscut. Thus the crosscut enters the input disk. The portions from the two ends to their first visits to the disk cannot join anywhere in the fresh annulus: such a join would give a crosscut missing the disk. Paths belonging to different required blocks cannot join either. This gives \(2k+2\) distinct open crossing components counting the odd arms. In each intervening sector an open transverse connection would merge two components, so planar duality gives a closed radial path. Choose the sector boundaries along consecutive extremal open crossings; their interiors are disjoint. We have obtained \(4k+4\) alternating arms on fresh cells, allowing fixed end collars. A planar neutral terminal routing can be included in the same argument by taking the first and last contacts with the fresh annulus. For the density pair, reserve disjoint private disks at the two roots. Their necessary arm probabilities absorb \(\pi_a^{-2}\) on the rescaled input disk. For a bounded prescribed row simply multiply by its variation.

For the reverse bound draw \(k\) disjoint parallel open paths between the two source points in a fixed-ratio inner buffer, with their ends at the paired landing gates. Give each point a private open connection to its own gate, and put closed guards between successive lanes. All requests away from the private disks cost a positive constant depending on \(k\). The private connections have a positive normalized cost by separated one-arm extension. In the middle annulus require fenced alternating arms. Their cyclic matching of the landing windows may wind. Condition on that matching before uncovering the last end buffer; choose corridors implementing its inverse shift there. There are finitely many shifts, and a fixed positive lower bound on their extension probabilities follows by overlapping rectangle crossings. Closed guards keep the open components separate. The construction works throughout a fixed interval of directions of the pair; hence rotation averaging preserves a positive lower constant.

Finally, for \(s,t\) above a fixed threshold, independence gives the upper product bound for \(a_m(s+t)\) by restricting the event to the two subannuli. For a lower bound leave a fixed-ratio buffer about the common circle, land the arms from either side at separated gates, and join their alternating colors through the buffer. Landing and extension cost only fixed factors; replacing either modulus by a boundedly different one also costs a constant by the same end extension. Thus for some \(C_m\ge1\),
\[
 C_m^{-1}a_m(s)a_m(t)\le a_m(s+t)\le C_m a_m(s)a_m(t).
\]
Native independence and the fenced comparisons pass to the fixed-annulus limits before varying \(s,t\). Iterate at \(s=t_0\) fixed to obtain
\(\big|\log a_m(nt_0)-n\log a_m(t_0)\big|\le(n-1)\log C_m\).
Divide by \(n\) and use the stated exponent. This gives \(|\log a_m(t_0)+t_0(m^2-1)/12|\le\log C_m\), uniformly in \(t_0\) above threshold. Combining this with the two geometric comparisons proves the claim.
\end{proof}
\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=.86,thick]
\foreach \shift/\angle/\name in {0/0/A,5/90/B}{
  \begin{scope}[xshift=\shift cm]
    \draw[gray!65] (0,0) circle (1.12);
    \foreach \a/\n in {90/1,0/2,-90/3,180/4}{
      \draw[line width=2.4pt] (\a-10:1.12) arc (\a-10:\a+10:1.12);
      \node at (\a:1.4) {\small \n};}
    \begin{scope}[rotate=\angle]
      \draw[blue!55!black,line width=2pt] (0,1.11)--(0,-1.11);
      \foreach \x in {-1,1}{\draw (\x*1.11,0)--(\x*.49,0);
                            \fill (\x*.49,0) circle (2.2pt);}
    \end{scope}
    \node at (0,-1.84) {\(\name\)};
  \end{scope}
}
\end{tikzpicture}
\caption{The two four-bank records. Dots mark the odd clusters. The crosscut joins the two banks of the neutral block.}
\label{fig:separator}\end{figure}
\begin{corollary}[Radial fields seen by separators]\label{cor:seproot}
The state \(w_k=\Pi_{d_k}v_{\rm av}\) has spin zero and \(\ell_k(w_k)>0\). All finite tests requiring strictly more than \(k\) separating clusters annihilate \(w_k\). In the quotient of \(\mathcal F_2\) by the common kernel of the \(k\)-separator tests and their neutral planar pullbacks, \(w_k\) is a highest-weight vector of weights \((d_k/2,d_k/2)\).
\end{corollary}
\begin{proof}
Consider \(\int_0^\infty e^{zs}\ell_k(P_sv_{\rm av})\,ds\). Equation~\eqref{eq:finite} with cutoff \(\Lambda>d_k\) continues the transform meromorphically through \(d_k\). Each exponential times a polynomial contributes a rational function. Along the real axis \(z\uparrow d_k\), Lemma~\ref{lem:seprate} bounds the transform times \(d_k-z\) above and away from zero. Its real pole is simple, with coefficient \(\ell_k(\Pi_{d_k}v_{\rm av})>0\) in front of \((d_k-z)^{-1}\). Nonreal spectral parameters have no pole at this point. The transform of a deeper test is regular at \(d_k\) by the stronger upper bound. Rotation commutes with propagation and its spectral projections, so \(w_k\) has spin zero.

For a finite input \(v'\in\mathcal F_2\) and any test in the asserted family, its transform is regular on \(\Real z<d_k\) and grows at most as \((d_k-z)^{-1}\) on the real approach. Its polar coefficients therefore kill every smaller-real-part block and every strictly positive power of \((H-d_k)\Pi_{d_k}\) for that test and input. These bounded projection identities pass to \(\mathcal F_2\) by density and to limits of bounded tests. The projections preserve \(\mathcal F_2\): one can form the nonzero collar spectral projections by contour integration on the restriction, or equivalently by the same resolvent on the invariant subspace, continued from large parameter past isolated eigenvalues. The common kernel is preserved by neutral operations on the collared domain because one may compose them with the tests. This includes regulated stress contours and their strong limits on that domain. Positive modes send the \(d_k\)-block to smaller real dimensions, where all these tests vanish. The nilpotent part also vanishes in the quotient. The spin identity now gives the two weights.
\end{proof}

The first two dimensions are \(21/4\) and \(143/12\). The first gives a state independent of \(\bar DDL_\ell\), although their radial dimensions coincide. Indeed a two-odd template in which the two odd trees share a complementary face admits a connecting path inside the original cut that avoids every neutral tree. In a neutral continuation with two surviving distinct odd blocks this path still avoids the neutral blocks: a new neutral component meeting an original odd tree would join its odd block, and a previously neutral tree can only join another cluster or remain neutral. A witness can be chosen inside the original forest disk, whose interior is never resampled. In particular a separator test vanishes after every neutral continuation of such a source. For the actual logarithmic source at a fixed cut, apply the upper eight-arm argument of Lemma~\ref{lem:seprate} to the set of all separating records, before any terminal routing. A separator supplies two extra open branches to the pair scale and their dual guards; no choice of a particular bank is needed for the upper bound. At separation \(r\) the norm in these positive coordinates of \(r^{2x-y}\Phi(-r/2)\Phi(r/2)\) is \(O_d(r^{21/4-y})\) by the private-disk and middle-annulus estimates. The vacuum and \(\E\) have no charged coordinate. Equation~\eqref{eq:pair} and the contraction for each finite test show that every such test, including a fixed neutral continuation, kills \(L_\ell\). A regulated stress contour is a signed sum of neutral continuations; pass to the collared stress limits to see that the test also kills \(\bar DDL_\ell\). Its positive value on \(w_1\) proves independence.

\subsection{Sharp cutoffs at fixed geometry}
For a fixed positive collar, convergence of \(\Pi_{\le \Lambda}P_sx\) to \(P_sx\) for every \(x\in X\) is equivalent, under completeness, to \(\sup_\Lambda\|\Pi_{\le \Lambda}P_s\|<\infty\). Necessity is uniform boundedness. For sufficiency first take a finite root sum, on which equality eventually holds, then approximate \(x\) using the uniform bound. For the single state \(v\), a bound on its own tail suffices. In the four-density function with points \(0,z,1,\infty\), choose the two cuts enclosing \(0,z\) and \(z,1\), respectively. On a sufficiently small compact neighborhood of \(z=1/2\) each cut can be kept a positive distance from the opposite sources. The exterior sewing functionals then have uniformly bounded norms. If that tail tends to zero uniformly on the geometries of two overlapping channels, bounded sewing identifies each series with the common physical correlation, and hence with the other series.

To see the distinction in the operator estimates, consider the space of sequences tending to zero of pairs of complex numbers, with the supremum norm. On the \(n\)-th pair take
\[
 H_n=\begin{pmatrix}n&-n\\0&n+\delta_n\end{pmatrix},\qquad
 \delta_n=e^{-n^2},\quad n\ge1.
\]
The exponential \(e^{-sH_n}\) is positive with upper-right entry \(ne^{-ns}(1-e^{-s\delta_n})/\delta_n\). Its row sums are bounded by \(e^{-ns}(1+ns)\le1\), giving a strongly continuous contraction semigroup on the sequence space. It is nuclear for every \(s>0\) by summing the matrix entries, and finite sequences are spanned by eigenvectors. Yet the spectral projection retaining \(n\) alone in that block has upper-right entry \(n/\delta_n\). At the cutoff \(\Lambda=n\), the norm of \(\Pi_{\le \Lambda}e^{-sH}\) is at least \(e^{-sn}n/\delta_n\), unbounded for every fixed \(s>0\). This example explains why a dense span and nuclear collars do not settle dimension-ordered convergence. For percolation, the outstanding question is to control these partial sums for the physical density pair near overlapping four-point channels. It is distinct from the one-circle completeness assertion of Theorem~\ref{th:main}. Neither higher-genus sewing nor the variation of a modulus on a surface with several outgoing circles is part of that assertion.
\appendix
\section{Use of generative AI}
The author conceived the research program before using generative AI. ChatGPT 6 (OpenAI) assisted extensively with proof strategies, mathematical arguments, calculations, and the drafting and revision of the manuscript. The author used Claude Fable 5.2 Max (Anthropic) for partial checks of selected arguments and calculations. The author takes responsibility for the manuscript.

\end{document}